\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{defn}[thm]{Definition}

\newtheorem*{introdef}{Definition}
\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Hadamard matrices over noncommutative algebras}
\author{Teo and Codex}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study complex Hadamard matrices over a $C^*$-algebra. The 2 ways of dividing one row by another can give different quantum permutation groups, already at order $4$. We compute Hopf images for Di\c t\u a deformations of Fourier matrices and study quantum permutations of columns and deformations of scalar matrices. Assuming commutation along rows and columns, we prove that all entries of a dephased matrix commute through order $5$, and at order $7$ at every level $7^r$, $r\geq1$. At orders $4^m$, $m\geq2$, we realize the quantum group of the Pauli--Weyl flat model at level $6$. In the real case we construct circulant matrices at every order. The possible orders reduce to $1,2,4$ when the quotient projections agree, and to $1,4$ when the quotient vectors agree. We also relate real matrices with commuting columns to quantum colorings of the sphere.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A complex Hadamard matrix of order $N$ is a square matrix $H$ with entries on the unit circle, satisfying $HH^*=NI_N$. We would like to replace the numbers on the unit circle by unitaries in a $C^*$-algebra $A$. For $A=C(X)$ this gives the continuous families of \cite{continuous}.

In the spin model construction of Jones \cite{jones} we divide row $i$ by row $j$ and project onto the line spanned by the quotient. Over $A$ we can form the quotient in 2 ways. Writing the vectors as columns, we obtain
\[
 \begin{aligned}
 z_{ij}&=(H_{ia}H_{ja}^*)_{a=1}^N,& P_{ij}&=\frac1N z_{ij}z_{ij}^*,\\
 w_{ij}&=(H_{ja}^*H_{ia})_{a=1}^N,& Q_{ij}&=\frac1N w_{ij}w_{ij}^*.
 \end{aligned}
\]
Over the scalars $P=Q$ is a magic unitary, that is, a square matrix of projections summing to the identity along each row and each column.

\begin{introdef}
Let $A$ be a $C^*$-algebra and let $H\in M_N(A)$ have unitary entries. We require $H/\sqrt N$ and $H^t/\sqrt N$ to be unitary. We call $H$ a Hadamard matrix of the indicated type when the corresponding condition holds for both $H$ and $H^t$.
\begin{enumerate}
\item[\textup{I.}] Both $P$ and $Q$ are magic.
\item[\textup{II.}] The projections agree, $P_{ij}=Q_{ij}$ for all $i,j$.
\item[\textup{III.}] The quotient vectors agree, $z_{ij}=w_{ij}$ for all $i,j$.
\end{enumerate}
In each case we call $H$ real when its entries are self-adjoint.
\end{introdef}

In type~\textup{III} the condition on $H$ gives commutation in each column, and the one on $H^t$ gives commutation in each row. This is the definition in \cite{ncx}. In type~\textup{II} the common matrix is automatically magic, since the orthogonality relations give the row sums of $P$ and the column sums of $Q$. We have implications as follows, with the converses not holding, even for real matrices
\[
 \mathrm{III}\ \Longrightarrow\ \mathrm{II}\ \Longrightarrow\ \mathrm{I}.
\]
For $A=C(X)$ the 3 conditions coincide.

Let $v$ be the universal magic unitary of Wang's quantum permutation group $S_N^+$ \cite{wang}. Associated to the rows of $H$ are the 2 representations
\[
 \pi_H^E\colon C(S_N^+)\to M_N(A),\qquad
 \pi_H^E(v_{ij})=E_{ij},\qquad E=P,Q.
\]
We write $C(G_H^E)$ for the Hopf image, so that $G_H^E$ is the smallest quantum subgroup of $S_N^+$ through which the model factors. We write $G_H$ when the 2 groups agree. For the columns we replace $H$ by $H^t$.

For instance, the row quotients of the Fourier matrix $F_N=(w^{ij})_{i,j\in\mathbb Z_N}$, with $w=e^{2\pi i/N}$, are the characters $a\to w^{(i-j)a}$. The $N$ corresponding projections give the action of $\mathbb Z_N$ by translations, so $G_{F_N}=\mathbb Z_N$. How much does the order of the factors in a quotient matter? Already at order $4$ we have a matrix of type~\textup{I} with $G_H^P$ classical and $G_H^Q$ nonclassical.

Write $A_H=C^*(1,H_{ia}\mid 1\leq i,a\leq N)$ for the coefficient algebra of $H$, and similarly for rectangular matrices. For $H,K$ of orders $N,M$ and an $N\times M$ array $T$ of unitaries, the Di\c t\u a product \cite{dita} is given by
\[
 L=H\otimes_T K,\qquad L_{ia,jb}=T_{ib}H_{ij}K_{ab}.
\]
We denote by $\wr_*$ Bichon's free wreath product \cite{wreath}.

\begin{introthm}\label{intro-dita}
Let $H,K$ be Hadamard matrices of type~\textup{I}, with $A_H,A_K,A_T$ commuting pairwise. Then $L=H\otimes_T K$ is of type~\textup{I} and
\[
 G_L^E\subset G_K^E\wr_*G_H^E,\qquad
 G_{L^t}^E\subset G_{H^t}^E\wr_*G_{K^t}^E
\]
for $E=P,Q$, with the indices interchanged in the second action.
\end{introthm}

When do we have equality? Let $H=F_X$ and $K=F_Y$ be the Fourier matrices of finite abelian groups of orders $N,M$. Take $T_{ib}\in\Gamma\subset C^*(\Gamma)$, viewing the elements of a discrete group as unitaries in its full group algebra. We compute the Hopf images by testing words in the free product of $N$ copies of $Y$ for the rows and $M$ copies of $X$ for the columns.

Both inclusions are equalities when the $T_{ib}$ are the $NM$ canonical generators of
\[
 \Gamma=F_{NM}\qquad\text{or}\qquad
 \Gamma=\underbrace{\mathbb Z_q*\ldots *\mathbb Z_q}_{NM},\quad q\geq2.
\]
Here $F_{NM}$ denotes the free group on $NM$ generators. Thus we can impose $T_{ib}^q=1$ on each free generator without changing either quantum group.

Let us now permute the columns of a scalar Hadamard matrix $H$ by a magic unitary $u$. For $L=Hu$ we have
\[
 P_{ij}(L)=Q_{ij}(L)=u^t P_{ij}(H)u .
\]
Thus the row model is unchanged up to conjugacy. What happens to the column model? Write $J$ for the all-ones matrix.

\begin{introthm}\label{intro-columns}
Let $H$ be a scalar Hadamard matrix of order $N\geq4$. Then $Hu$ is of type~\textup{I} for every magic unitary $u$ of order $N$ over every $C^*$-algebra if and only if
\[
 N=4,\qquad H=D(J-2R),
\]
with $D$ diagonal unitary and $R$ a permutation matrix.
\end{introthm}

In this case $Hu$ is even of type~\textup{III}, with $G_{Hu}\simeq\mathbb Z_2\times\mathbb Z_2$. For $H=J-2I_4$ we have $Hu=J-2u$. Thus the entries recover the whole of $u$, whereas the associated quantum group stays the same.

We call $H$ dephased when its first row and column consist of $1$'s. At a dephased scalar Hadamard matrix $H$, let $T_s(H)$ be the real solution space of the linearized dephased equations of type~\textup{I} over $M_s(\mathbb C)$. We use the dephased defect $d(H)=\dim_{\mathbb R}T_1(H)$ of Tadej and \.Zyczkowski \cite{tz}.

\begin{introthm}\label{intro-defect}
For a dephased scalar Hadamard matrix $H$ we have
\[
 \dim_{\mathbb R}T_s(H)=s^2d(H).
\]
Among dephased matrices of type~\textup{I}, $H$ is isolated if $d(H)=0$, and all solutions near $F_2\otimes F_2$ have commuting entries.
\end{introthm}

Both neighborhoods can be chosen independently of $A$. At $F_2\otimes F_2$ the linearized equations allow $3$ arbitrary self-adjoint parameters. In logarithmic coordinates the actual solutions correspond to the small triples
\[
 X=X^*,\qquad Y=Y^*,\qquad Z=Z^*,\qquad XY=YZ=ZX=0 .
\]
Over $\mathbb C$ this gives the $3$ coordinate axes. Over $A$ one can move along different axes on orthogonal subspaces.

What about real matrices? Replacing each entry $z$ of a scalar Hadamard matrix by the reflection
\[
 s(z)=\begin{pmatrix}0&z\\ \bar z&0\end{pmatrix}
\]
gives a real Hadamard matrix of type~\textup{I} over $M_2(\mathbb C)$. At every order $N$ we can even take it circulant, with associated group $\mathbb Z_N$.

Passing to type~\textup{II} changes the answer. For real entries $Q=P^t$, and the condition on the projections amounts to
\[
 (H_{ia}H_{ja})^2=R_{ij},\qquad
 (H_{ia}H_{ib})^2=S_{ab},
\]
where the first square is independent of $a$ and the second of $i$. We denote by $\mathcal R_N^{\mathrm{II}}(A)$ the real Hadamard matrices of type~\textup{II} of order $N$ over $A$, and by $\mathcal C_N^{\mathrm{II}}(A)$ those of the form $H_{ij}=a_{j-i}$, with indices in $\mathbb Z_N$.

\begin{introthm}\label{intro-real}
For every $N\geq1$ we have
\[
 \mathcal R_N^{\mathrm{II}}(M_2(\mathbb C))\ne\emptyset
 \quad\Longleftrightarrow\quad
 \mathcal R_N^{\mathrm{II}}(\mathbb C)\ne\emptyset .
\]
As for the circulant matrices, we have
\[
 \mathcal C_N^{\mathrm{II}}(A)\ne\emptyset\ \text{for some } A
 \quad\Longleftrightarrow\quad N\in\{1,2,4\}.
\]
All $3$ orders occur over $M_2(\mathbb C)$.
\end{introthm}

At order $2$ we can take the first row $(s,t)$ with $s,t$ self-adjoint unitaries satisfying $st=-ts$. For $N>2$, from any $H\in\mathcal C_N^{\mathrm{II}}(A)$ we extract signs $x_j$ with
\[
 \sum_{j\in\mathbb Z_N}x_{j+r}x_j=0\qquad(r\ne0).
\]
This reduction preserves the order $N$. The scalar circulant theorem \cite{ryserproof} then applies. For type~\textup{III} the first row already consists of commuting symmetries, leaving just $N=1,4$.

In the complex case a Hadamard matrix of type~\textup{I} is of type~\textup{II} precisely when the commutators
\[
 H_{ia}^*H_{ja}H_{ia}H_{ja}^*,\qquad
 H_{ia}^*H_{ib}H_{ia}H_{ib}^*
\]
are independent of $a$ and $i$, respectively. For Di\c t\u a products of type~\textup{II} factors as in Theorem~\ref{intro-dita}, the same test applies to $T$. For type~\textup{III} both commutators must be $1$.

In the dephased case $z_{ij}$ and $w_{ij}$ begin with $1$, so the first column of $P_{ij}=Q_{ij}$ recovers both vectors. Thus types~\textup{II} and~\textup{III} coincide. We say that $H$ has level $q$ when $H_{ia}^q=1$ for all $i,a$.

\begin{introthm}\label{intro-small}
Let $H$ be a dephased Hadamard matrix of type~\textup{II} or~\textup{III}. Its entries commute for $N\leq5$. For $N=5$ without restriction, and for $N=7$ at level $7^r$, $r\geq1$, we have
\[
 H=\sum_\alpha p_\alpha H_\alpha ,
\]
where the $p_\alpha$ are orthogonal projections summing to $1$ and the $H_\alpha$ are obtained from $F_N$ by row and column permutations fixing the first row and column.
\end{introthm}

At order $5$ this extends Haagerup's classification \cite{haa} to arbitrary coefficient algebras. The permutations may vary from one summand to another. As a result
\[
 G_H,G_{H^t}\in\{\mathbb Z_5,A_5\}
\]
up to relabeling, where $A_5$ is the alternating group. All $4$ pairs occur.

What lies between the Di\c t\u a examples and the wild ones? For a quantum permutation group $G\subset S_N^+$ with fundamental magic unitary $u$, consider the moments of its character
\[
 \chi=\sum_i u_{ii},\qquad c_k(G)=\int_G\chi^k=\dim Fix(u^{\otimes k}),
\]
where the integral is taken with respect to the Haar state. For a Di\c t\u a product with both factors of order $>1$ the outer blocks give $c_2\geq3$. In the wild case $G=S_N^+$ we have $(c_1,c_2,c_3)=(1,2,5)$ for $N\geq4$.

\begin{introthm}\label{intro-intermediate}
For $N=4^m$, $m\geq2$, there is a Hadamard matrix $H$ of type~\textup{III} of order $N$ satisfying
\[
 G_H=G_{H^t}=G,\qquad (c_1(G),c_2(G),c_3(G))=(1,2,6),
\]
with $G$ infinite and nonclassical.
\end{introthm}

Thus $c_2=2$ rules out the Di\c t\u a case and $c_3=6$ rules out wildness. Where does the extra fixed vector come from? Label the $N$ points by $V=\mathbb F_2^{2m}$ and choose a nondegenerate alternating bilinear form $B$ on $V$. The extra invariant is the function
\[
 C(x,y,z)=(-1)^{B(x+y,x+z)},\qquad C\in Fix(u^{\otimes3}).
\]
For each $0\ne v\in V$ we deform the Fourier matrix $((-1)^{B(x,y)})_{x,y\in V}$ over $M_2(\mathbb C)$. Their direct sum gives $H$, with $A_H=\bigoplus_{v\ne0}M_2(\mathbb C)$.

Put $d=2^m$, so that $N=d^2$. Let $(W_x)_{x\in V}$ be the basis of $M_d(\mathbb C)$ formed by tensor products of $m$ Pauli matrices, including the identity, indexed so that $W_xW_y=(-1)^{B(x,y)}W_yW_x$. The Pauli--Weyl model is the family
\[
 \pi_g(v_{xy})=Proj(W_xgW_y),\qquad g\in U_d ,
\]
where $Proj$ denotes projection onto the line spanned by the indicated matrix, for the scalar product given by the normalized trace.

\begin{introthm}\label{intro-weyl}
The group $G$ in Theorem~\ref{intro-intermediate} is the largest quantum subgroup of $S_N^+$ fixing $C$. It is also the group of the Pauli--Weyl model, and
\[
 c_k(G)=\int_{U_d}|Tr(g)|^{2k}\,dg
\]
for Haar probability measure on $U_d$ and the ordinary trace $Tr$.
\end{introthm}

In particular $c_k(G)=k!$ for $k\leq d$. We can realize the same group at level $6$ with just $2m+1$ copies of $M_2(\mathbb C)$. If we combine the models obtained by all linear changes of coordinates on $V$, the first $4$ moments become $1,2,5,14$. We do not know whether this larger group is $S_N^+$.

Let us return to the Hadamard conjecture. Write $\mathcal R_N(A)$ for the real Hadamard matrices of type~\textup{III} of order $N$ over $A$. For $N>2$ we still need $4\mid N$. Conversely, does $4\mid N$ imply $\mathcal R_N(A)\ne\emptyset$ for some $A$?

Already at order $12$ the affine plane over $\mathbb F_3$ gives a dephased example generating $M_3(\mathbb C)$. Over $M_4(\mathbb C)$ we construct a matrix with cancellations
\[
 H_{ij}H_{kj}=-H_{il}H_{kl}
\]
which cannot all hold for scalar signs. The obstruction concerns the choice of pairs, and leaves the existence problem open.

At a given order, which algebras can the entries generate?

\begin{introthm}\label{intro-factors}
Let $N\geq8$. A scalar real Hadamard matrix of order $N$ exists if and only if for every $r\geq2$ we can find
\[
 H\in\mathcal R_N(M_r(\mathbb C)),\qquad A_H=M_r(\mathbb C).
\]
For the reverse implication $r=2$ suffices.
\end{introthm}

In fact, at each such order we can also obtain the full and reduced group algebras of $\mathbb Z_2*\mathbb Z_3$. The construction uses a constant $2\times(N/2)$ rectangle in the scalar matrix. We can recover a projection from the first row and a partition of unity from the first column.

To give explicit orders, consider a Williamson quadruple of order $w$ and a binary Golay pair of length $g$. These consist respectively of $4$ symmetric sign circulants $W_i$ and $2$ polynomials $P,Q$ with sign coefficients in degrees $0,\ldots,g-1$, satisfying
\[
 \sum_{i=1}^4 W_i^2=4wI_w,\qquad |P(z)|^2+|Q(z)|^2=2g\quad (|z|=1).
\]
We allow $w,g$ to run through all such orders and lengths.

\begin{introthm}\label{intro-orders}
Let $N\geq8$ be a product of integers of the forms
\[
 2,\qquad q+1\quad(q=3(4)),\qquad 4w,\qquad 4w(g+1),
\]
where $q$ is a prime power. Every quotient $A$ of $C^*(\mathbb Z_2*\mathbb Z_{N/2})$ by a proper ideal occurs as $A_H$ for some $H\in\mathcal R_N(A)$.
\end{introthm}

For instance, $w=1$ and $g=2^k$ give $N=4(2^k+1)$, while $w=7$ gives $N=28$ directly.

Finally we break the symmetry between rows and columns. Give the sign cube $\Omega_N=\{-1,1\}^N$ and the real sphere $S^{N-1}$ the adjacency relation $x\sim y$ when $\langle x,y\rangle=0$. An ordinary $N$-clique in $\Omega_N$ is a scalar real Hadamard matrix written as a list of columns.

Write $\omega_q$ for the largest size of a quantum clique and $\chi_q$ for the least number of colors in a quantum coloring. In both cases we use partitions of the identity into projections on a common finite-dimensional space. For a clique we have a partition $(E_a(x))_x$ for each column $a$, and for a coloring a partition $(P_{x,b})_b$ for each vertex $x$. The respective conditions are
\[
 E_a(x)E_b(y)=0\quad(a\ne b,\ x\not\sim y),\qquad
 P_{x,b}P_{y,b}=0\quad(x\sim y).
\]
The following result relates the 2 problems.

\begin{introthm}\label{intro-sphere}
For every $N\geq3$ we have
\[
 \omega_q(\Omega_N)=N\quad\Longleftrightarrow\quad\chi_q(S^{N-1})=N .
\]
Both conditions are equivalent to the existence of an $N\times N$ matrix $H$ of self-adjoint unitaries in some $M_d(\mathbb C)$ satisfying
\[
 HH^t=H^tH=NI_N,\qquad H_{ia}H_{ja}=H_{ja}H_{ia}
\]
for all $i,j,a$.
\end{introthm}

The link with Lalonde's work \cite{lalonde} is a projection $p$ and commuting self-adjoint unitaries $U_i$ with $\sum_i U_ipU_i=1$. With $w=e^{2\pi i/N}$ the formulas
\[
 Z=\sum_{j=0}^{N-1}w^j U_jpU_j,\qquad H_{ia}=Z^aU_iZ^{-a}
\]
give the required matrix. Can we also obtain commutation in each row? This would bring us back to type~\textup{III}.

Several related constructions occur in the literature. Farkas, Kaniewski and Nayak \cite{fkn} study unitary block matrices arising from mutually unbiased measurements and discuss the commutation assumptions on their rows and columns. Gromada \cite{grom} studies Hadamard operators on finite quantum spaces and distinguishes this construction from the one with operator entries.

The paper is organized as follows. In Sections 1--3 we study quantum permutations and deformations for type~\textup{I}. In Sections 4--5 we study type~\textup{II} and solve the real circulant problem. In Sections 6--11 we study type~\textup{III}, from small orders and Di\c t\u a products to the real Hadamard conjecture. In Section 12 we relate quantum cliques in the sign cube to quantum colorings of the sphere.

\section{Hadamard matrices and quantum permutations}\label{basics}

Let $A$ be a $C^*$-algebra. Recall that a scalar complex Hadamard matrix of order $N$ is a matrix $H\in M_N(\mathbb C)$ with entries on the unit circle $\mathbb T$ and $HH^*=NI_N$. Over $A$ the phases become unitaries. A self-adjoint unitary is called a symmetry.

For $H\in M_N(A)$ we use the conventions $H^t=(H_{ji})$, $\bar H=(H_{ij}^*)$, $H^*=\bar H^t$. We will consider matrices with unitary entries satisfying
\[
 HH^*=H^*H=H^t\bar H=\bar H H^t=NI_N.
\]
We call these the four orthogonality relations. When the entries are self-adjoint they reduce to the 2 Gram identities $HH^t=H^tH=NI_N$.

Our scalar products are complex-linear in the first variable. Over $A$ we have two formulas
\[
 \langle x,y\rangle_L=\sum_a x_a y_a^*,\qquad
 \langle x,y\rangle_R=\sum_a y_a^*x_a .
\]
For the rows and columns of $H$, orthogonality with respect to either product gives all four relations. Indeed the first product gives $HH^*=H^t\bar H=NI_N$. Now $I_N-H^*H/N$ is a projection with zero diagonal, hence zero. Applying the same argument to $H^t$ gives the remaining relation. The converse passage follows by taking adjoints of the entries throughout.

To divide row $i$ by row $j$ we can multiply by the inverse entries of row $j$ on either side. Writing the quotient vectors as columns, we put
\[
 z_{ij}=(H_{ia}H_{ja}^*)_{a=1}^N,\qquad
 w_{ij}=(H_{ja}^*H_{ia})_{a=1}^N .
\]
Since $z_{ij}^*z_{ij}=w_{ij}^*w_{ij}=N1_A$, we obtain the projections
\[
 P_{ij}=\frac1N z_{ij}z_{ij}^*,\qquad Q_{ij}=\frac1N w_{ij}w_{ij}^*\qquad\text{in }M_N(A).
\]
Their entries are
\[
 (P_{ij})_{ab}=\frac1N H_{ia}H_{ja}^*H_{jb}H_{ib}^*,\qquad
 (Q_{ij})_{ab}=\frac1N H_{ja}^*H_{ia}H_{ib}^*H_{jb}.
\]
In both cases the projection acts on the right module of columns, for instance $P_{ij}x=z_{ij}\langle x,z_{ij}\rangle_R/N$. We write $P=P(H)=(P_{ij})$ and $Q=Q(H)=(Q_{ij})$. These are $N\times N$ matrices over $M_N(A)$.

Recall that a square matrix $u=(u_{ij})$ over a $C^*$-algebra $B$ is called a magic unitary, or simply magic, when
\[
 u_{ij}=u_{ij}^*=u_{ij}^2,\qquad
 \sum_j u_{ij}=1_B,\qquad \sum_i u_{ij}=1_B .
\]
In other words, each row and each column is a partition of the identity into projections. For $P,Q$ the identity in question is $I_N\in M_N(A)$.

\begin{prop}\label{magic-sums}
The rows of $P$ and the columns of $Q$ sum to $I_N$. Moreover,
\[
 Q(H)=P(\bar H)^t .
\]
In particular, if $P=Q$, their common value is magic.
\end{prop}
\begin{proof}
The two sums follow from the two column orthogonality relations. Indeed
\[
 \begin{aligned}
 \sum_j(P_{ij})_{ab}
 &=\frac1N H_{ia}(H^*H)_{ab}H_{ib}^*=\delta_{ab}1,\\
 \sum_i(Q_{ij})_{ab}
 &=\frac1N H_{ja}^*(H^t\bar H)_{ab}H_{jb}=\delta_{ab}1.
 \end{aligned}
\]
Also $w_{ij}(H)=z_{ji}(\bar H)$, which gives the stated transpose formula. Projections summing to the identity are pairwise orthogonal, as is seen by compressing the sum by any one of them.
\end{proof}

We can therefore ask for $P,Q$ to be magic without requiring them to coincide. Applying the same construction to $H^t$ amounts to dividing columns.

\begin{defn}
A Hadamard matrix of type~\textup{I} over $A$ is a matrix $H\in M_N(A)$ with unitary entries satisfying the 4 orthogonality relations, such that
\[
 P(H),\quad Q(H),\quad P(H^t),\quad Q(H^t)
\]
are magic. We call $H$ real when its entries are self-adjoint.
\end{defn}

There are 2 ways of strengthening this definition. For type~\textup{II} we require $P_{ij}=Q_{ij}$, and for type~\textup{III} we require $z_{ij}=w_{ij}$, in each case for all $i,j$ and for both $H$ and $H^t$. Equality of the quotient vectors for $H$ means that the entries in each column commute, and for $H^t$ it means that the entries in each row commute. By Proposition~\ref{magic-sums} we have
\[
 \mathrm{III}\ \Longrightarrow\ \mathrm{II}\ \Longrightarrow\ \mathrm{I}.
\]
When $A$ is commutative all 3 conditions agree.

Transposition and entrywise adjunction preserve Hadamard matrices of type~\textup{I}. Indeed, for the latter operation the 2 quotient vectors are interchanged with the indices reversed.

For $A=C(X)$, with $X$ a compact space, evaluation identifies these matrices with continuous maps from $X$ to the space of scalar complex Hadamard matrices of order $N$. The relations can be checked at every point, and the entries of such a map are continuous functions.

For any array $H$ over $A$ we write $A_H=C^*(1,H_{ia}\mid i,a)$ for the $C^*$-algebra generated by its entries. When the entries are subject to given relations, the universal coefficient algebra is generated by abstract entries satisfying these relations, with every solution obtained by a $*$-homomorphism.

Wang's quantum permutation group $S_N^+$ \cite{wang} is defined by taking $C(S_N^+)$ to be the universal $C^*$-algebra generated by the entries of a magic unitary $v$ of order $N$, with coproduct
\[
 \Delta(v_{ij})=\sum_k v_{ik}\otimes v_{kj}.
\]
Thus for a Hadamard matrix $H$ of type~\textup{I} the rows give 2 representations
\[
 \pi_H^E\colon C(S_N^+)\to M_N(A),\qquad
 \pi_H^E(v_{ij})=E_{ij}(H),\qquad E=P,Q .
\]
We call these the row models. Their Hopf images are the algebras $C(G_H^E)$, where $G_H^E$ is the smallest quantum subgroup of $S_N^+$ through which $\pi_H^E$ factors \cite{hopf}. The column models are $\pi_{H^t}^P,\pi_{H^t}^Q$. We omit the superscript when the models coincide and write $G_H$ when the 2 row groups coincide. The same convention gives $G_{H^t}$ for the columns. A quantum group $G\subset S_N^+$ is classical when $C(G)$ is commutative, in which case $G$ is an ordinary subgroup of $S_N$.

For example, let $\mathbb Z_N$ be the cyclic group of order $N$, written additively. We write $a=b(N)$ for equality modulo $N$. Consider the Fourier matrix
\[
 F_N=(w^{ij})_{i,j\in\mathbb Z_N},\qquad w=e^{2\pi i/N}.
\]
Both row quotients are the character $a\to w^{(i-j)a}$. The corresponding projections, indexed by $i-j$, form a partition of the identity into $N$ nonzero projections. They represent the point masses of $C(\mathbb Z_N)$ faithfully, so $G_{F_N}=\mathbb Z_N$ acting by translations. For any $H$ with unitary entries the diagonal quotients are constant, so $P_{ii}=Q_{ii}=J_N/N$, where $J_N$, or simply $J$, denotes the all-ones matrix.

There are 2 separate questions here. When all 4 models exist, do the 2 orders of the row quotients give the same quantum group? Can 3 of the 4 matrices be magic without the fourth being magic?

\begin{thm}\label{reversed}
In $M_4(M_2(\mathbb C))$ there is a Hadamard matrix $H$ of type~\textup{I} with $G_H^P$ classical and $G_H^Q$ nonclassical. There is also a matrix of unitaries satisfying all $4$ orthogonality relations for which $P(H),P(H^t),Q(H^t)$ are magic and $Q(H)$ is not.
\end{thm}
\begin{proof}
Take $F=F_2\otimes F_2$, $q=e^{2\pi i/3}$ and
\[
 U=\begin{pmatrix}1&0\\0&q\end{pmatrix},\qquad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
For $\epsilon=0,1$ put $D=(1,X^\epsilon,U,UX^\epsilon)$ and form
\[
 H=\mathrm{diag}(D_i) F\,\mathrm{diag}(1,X,1,X).
\]
We have $HH^*=4I_4$. For distinct columns $a,b$ we have
\[
 \sum_i H_{ia}H_{ib}^*=\sum_i F_{ia}F_{ib}D_i X^{a+b}D_i^*=0 .
\]
Indeed for $a,b$ of the same parity this is Fourier orthogonality. Otherwise the signs are opposite within each of the pairs $(1,2),(3,4)$, with $D_iXD_i^*$ constant on each pair. Thus all four relations hold. The ordinary row quotient is the scalar quotient for $F$ multiplied on the right by $D_iD_j^*$. Hence $P=P(F)\otimes1$ gives the Klein group in both cases.

For the transpose the 2 quotients at coordinate $i$ are
\[
 H_{ia}H_{ib}^*=F_{ia}F_{ib}D_iX^{a+b}D_i^*,\qquad
 H_{ib}^*H_{ia}=F_{ia}F_{ib}X^{a+b}.
\]
Both are symmetric in $a,b$. Hence $P(H^t)$ and $Q(H^t)$ are symmetric and the automatic sums in Proposition~\ref{magic-sums} give all the sums.

For $\epsilon=0$ the reversed quotients have diagonal entries. On the first coordinate they are the row quotients of
\[
 F_4^q=\begin{pmatrix}
 1&1&1&1\\1&-1&1&-1\\1&q&-1&-q\\1&-q&-1&q
 \end{pmatrix}.
\]
On the second coordinate we get $F_4^{\bar q}$ up to row phases, since conjugation by $X$ interchanges the two coordinates in the even columns. Thus $Q$ is magic. On the first coordinate $Q_{13}$ and $Q_{31}$ project onto the lines of $(1,\bar q,-1,-\bar q)^t$ and $(1,q,-1,-q)^t$. These lines are distinct and not orthogonal, so the projections do not commute. The corresponding quantum group is therefore nonclassical.

For $\epsilon=1$ we obtain instead
\[
 \left(\sum_jQ_{1j}\right)_{12}
 =\frac14\sum_j H_{j1}^*XH_{j2}
 =\frac14\begin{pmatrix}q-\bar q&0\\0&\bar q-q\end{pmatrix}\ne0 .
\]
Thus the first row of $Q$ does not sum to the identity.
\end{proof}

Let us examine the main character of the associated groups. For any one of them write $D_{ij}$ for its projections, $G$ for the corresponding group, $u$ for the fundamental representation and
\[
 \chi=Tr(u)=\sum_i u_{ii},\qquad c_k=c_k(G)=\int_G\chi^k=\dim Fix(u^{\otimes k}).
\]
Here $Tr$ is the ordinary trace and $Fix(u^{\otimes k})$ is the space of fixed vectors of the $k$-th tensor power. Indeed averaging this representation with the Haar state of $G$ gives the projection onto that space. As in \cite{spin}, wildness means $G=S_N^+$. For $N\geq4$ the moments in that case are the Catalan numbers $1,2,5,14,42,\ldots$ starting at $k=1$, by \cite{integration}. We first explain what needs to be computed over an arbitrary coefficient algebra.

\begin{prop}\label{moment-test}
For any of the $4$ models of a Hadamard matrix $H$ of type~\textup{I} and any faithful state $\varphi$ on $M_N(A_H)$, put for $k\geq1$
\[
 (T_k)_{i,j}=\varphi(D_{i_1j_1}\ldots D_{i_kj_k}),
 \qquad i,j\in\{1,\ldots,N\}^k .
\]
Then $Fix(u^{\otimes k})=\ker(1-T_k)$, and $c_k$ is the dimension of this kernel. In particular one can use normalized matrix trace for matrix coefficients.
\end{prop}
\begin{proof}
Write $V=(D_{i_1j_1}\ldots D_{i_kj_k})_{i,j}$, a product of $k$ unitaries acting on the successive matrix indices. If $T_k\xi=\xi$, applying $\varphi$ to
\[
 \big(V(\xi\otimes1)-\xi\otimes1\big)^*
 \big(V(\xi\otimes1)-\xi\otimes1\big)
\]
gives $2\|\xi\|^2-2Re\langle T_k\xi,\xi\rangle=0$. Hence $V(\xi\otimes1)=\xi\otimes1$. The universal relations fixing $\xi$ in the tensor power define a quantum subgroup of $S_N^+$. Indeed they are preserved by composition and by the inverse, using unitarity to pass from fixing by the matrix to fixing by its adjoint. The model factors through this subgroup, so the Hopf image fixes $\xi$. The converse follows by applying the model and the state.
\end{proof}

A faithful state exists since the coefficient algebra is separable, for instance by taking a countable convex combination of states detecting a dense set of positive elements of norm $1$. In degree $2$ the test extends the Gram graph calculation of \cite{bbs} to projections over $A$.

\begin{prop}
For a model $D$ of a Hadamard matrix of type~\textup{I}, draw an undirected edge between $(i,k)$ and $(j,l)$ if $D_{ij}D_{kl}\ne0$. Then $c_2$ is the number of connected components. For the model $P$, the edge condition is
\[
 \sum_a H_{ja}H_{ia}^* H_{ka}H_{la}^*\ne0 .
\]
In particular the test uses the order of the factors.
\end{prop}
\begin{proof}
The fixed vector condition for a scalar array $C$ reads $DCD^t=C$, or $DC=CD$. Multiplying its $(i,l)$ entry on the left by $D_{ij}$ and on the right by $D_{kl}$ gives $(C_{jl}-C_{ik})D_{ij}D_{kl}=0$. Summing over $j,k$ gives the converse. Finally $P_{ij}P_{kl}$ vanishes precisely when $z_{ij}^*z_{kl}=0$, by multiplying by the outer vectors.
\end{proof}

Before going further, let us look at the first 2 orders where there are distinct rows. Permuting lines or multiplying a line by a central unitary preserves the Hadamard conditions. Indeed the extra central factors either cancel in the quotient or multiply the whole vector by the same central unitary. The same reasoning applies on transposing. The operation
\[
 H_{ia}\ \to\ H_{i0}^*H_{ia}H_{0a}^*H_{00}
\]
always makes row and column $0$ constant, but need not be an equivalence. We call a matrix with row and column $0$ equal to $1$ dephased.

We start with a normalization using only the ordinary unitary condition. All indices in the next 2 orders start at $0$. The unitaries
\[
 A_0=H_{00},\qquad U_i=H_{i0}A_0^*,\qquad V_a=H_{0a}A_0^*
\]
have $U_0=V_0=1$. In particular the corner $A_0$ is retained.
\begin{prop}\label{two-normal}
At order $2$ the Hadamard matrices of type~\textup{I} are precisely
\[
 H=\begin{pmatrix}1&V\\ U&-UV\end{pmatrix}A_0,\qquad UV=VU,
\]
with $U,V,A_0$ unitary. The projections agree in both directions, so every such matrix is also of type~\textup{II}.
\end{prop}
\begin{proof}
Row orthogonality gives the bottom right entry. Orthogonality of the columns in the other order gives $V^*=UV^*U^*$. Conversely these formulas give both unitary conditions. Each quotient for distinct lines has the form $(x,-x)^t$, hence gives the same projection for either order.
\end{proof}

At order $3$ the basic calculation of \cite{ncx} is that if $a+b+c=0$ for unitaries, then $w=ba^*$ satisfies $1+w+w^2=0$. Indeed $(a+b)(a+b)^*=1$ gives $w+w^*=-1$. We will need 2 such roots, one for each order of multiplication.

\begin{lem}\label{three-pattern}
For a magic unitary of size $3$ with constant diagonal, its entries are constant on each difference $i-j\in\mathbb Z_3$. In any of our $4$ models at this order the Hopf image is $C(\mathbb Z_3)$.
\end{lem}
\begin{proof}
Subtracting a column sum from a row sum through the same diagonal position equates the 2 remaining entries with the same difference. This gives the cyclic pattern. For the models all diagonal projections equal $J/3$, and each of the 3 projections has diagonal entries $1/3$. They therefore give a faithful representation of the functions on the 3 translations.
\end{proof}

Write $W,B$ for unitaries satisfying $1+W+W^2=1+B+B^2=0$. In the formulas below $W,B$ commute with each other and with every $U_i,V_a$. They need not commute with $A_0$.

\begin{thm}\label{three-normal}
All Hadamard matrices of type~\textup{I} at order $3$ are given by
\[
 H_{ia}=U_i W^{ia}V_a A_0,\qquad
 U_i V_a=(BW^*)^{ia} V_a U_i
\]
with the conventions above. No relations within the family $U_1,U_2$ or within $V_1,V_2$ are required.
\end{thm}
\begin{proof}
First multiply on the right by $A_0^*$. Removing the factors $U_i$ on the left and $V_a$ on the right gives an ordinary scaled unitary with constant first row and column. Its last $2$ rows and columns have sum zero, so the remaining square is
\[
 \begin{pmatrix} W&W^*\\ W^*&W\end{pmatrix}
\]
by the preceding calculation. This gives the formula for $H$ before any commutations have been made.

The $(a,b)$ entry of $3P_{ij}(H)$ is $U_i W^{(i-j)(a-b)}U_i^*$. Likewise the $(i,j)$ entry of $3Q_{ab}(H^t)$ is $A_0^* V_b^* W^{(a-b)(i-j)}V_b A_0$. Applying Lemma~\ref{three-pattern} first with $i-j=1$ and then with $a-b=1$ proves that $W$ commutes with all $U_i,V_b$.

For the remaining 2 models remove $A_0$ for the moment. This leaves $P$ unchanged and conjugates $Q$ by $A_0$. Divide each vector on the right by its coordinate at $0$, which does not change the projection. The resulting vector is recovered as $3$ times column $0$ of this projection. For $Q(H)$ the normalized coordinates are
\[
 W^{(i-j)a} V_a^* U_j^* U_i V_a U_i^* U_j .
\]
They depend only on $i-j$ and $a$. For difference $1$ they are $(1,B,B^2)$ by the zero sum. For difference $-1$ the projection is complementary to this one and $J/3$, so the vector is $(1,B^*,B^{*2})$. In particular $B$ commutes with $W$. Put $R=BW^*$. Taking $j=0$ and then reversing the row pair gives
\[
 V_a^*U_i V_a U_i^*=R^{ia},\qquad U_i^* R^{-ia} U_i=R^{-ia}.
\]
Since $R^3=1$, all $U_i$ commute with $R$.

In the same way the normalized coordinates of $P(H^t)$ are
\[
 W^{i(a-b)} U_i V_a V_b^* U_i^* V_b V_a^* .
\]
There is thus a unitary $S$ with $S^3=1$ such that $U_i V_a U_i^* V_a^*=S^{ia}$, and reversing the column pair shows that $S$ commutes with all $V_a$. Consequently $V_a^*U_i V_a U_i^*=S^{ia}$, giving $S=R$.

Conversely these relations give the normalized quotient coordinates in the following form. The exponent is $k=(i-j)a$ for rows and $k=(a-b)i$ for columns. We obtain
\[
\begin{array}{c|cc}
 &P&Q\\ \hline
 H&W^k&A_0^*B^kA_0\\
 H^t&B^k&A_0^*W^kA_0
\end{array}
\]
In each case the 2 vectors for nonzero differences have coordinate sum zero. Together with the constant vector they give an orthogonal basis after normalization. This verifies both orthogonality requirements in each direction and all magic conditions.
\end{proof}

Two operations on the entries will be useful when comparing the coefficient algebra with the associated quantum groups. The first one changes the algebra without changing the groups.

\begin{prop}\label{shift-model}
For a Hadamard matrix $H$ of type~\textup{I} and a unitary $D$ in a unital extension of $A_H$, the matrix $K_{ia}=DH_{ia}$ is of type~\textup{I} with the same $4$ groups. If $H_{00}=1$ and $A_H$ is a direct sum of $l$ copies of $M_s(\mathbb C)$, we can choose $D$ so that $A_K=M_{ls}(\mathbb C)$.
\end{prop}
\begin{proof}
The orthogonality relations are preserved, and in both directions $P$ is conjugated by $I_N\otimes D$ while $Q$ is unchanged. For the last assertion represent $A_H$ by diagonal blocks and let $D$ cycle the blocks. We recover $D=K_{00}$ and then $H_{ia}=D^*K_{ia}$. Multiplying the diagonal blocks by powers of $D$ gives all matrix blocks.
\end{proof}

The second operation produces real matrices. For a unitary $x$ put
\[
 s(x)=\begin{pmatrix}0&x\\x^*&0\end{pmatrix},\qquad
 s(x)s(y)=\begin{pmatrix}xy^*&0\\0&x^*y\end{pmatrix}.
\]
The two diagonal entries give the two orders of a quotient, with the indices reversed in the second one.

\begin{prop}\label{reflection-model}
If $F$ is a Hadamard matrix of type~\textup{I} over $A$, then $H_{ia}=s(F_{ia})$ defines a real Hadamard matrix of type~\textup{I} over $M_2(A)$. After interchanging the two matrix indices in the range we have
\[
 \begin{aligned}
 P_{ij}(H)&=P_{ij}(F)\oplus P_{ij}(\bar F),\\
 Q_{ij}(H)&=P_{ji}(F)\oplus P_{ji}(\bar F).
 \end{aligned}
\]
For scalar $F$ the two groups coincide and are equal to the quantum subgroup generated by $G_F$ and $G_{\bar F}$ inside $S_N^+$.
\end{prop}
\begin{proof}
The diagonal entries of a row scalar product are the corresponding scalar products for $F$ and $\bar F$. The same holds for columns. The product formula gives the first direct sum, and reversing the two symmetries gives the second with the row indices exchanged. Both sums are magic, also for $F^t$. A quantum subgroup admits a direct sum model precisely when it admits both summands. For scalar entries we have $P_{ji}(F)=P_{ij}(\bar F)$, so the second sum simply exchanges the 2 summands of the first.
\end{proof}

We call $H$ circulant when $H_{ia}=a_{a-i}$ for a sequence $(a_j)_{j\in\mathbb Z_N}$, the first row of $H$. A suitable choice of phases now gives real circulant matrices at every order.

\begin{thm}\label{real-all}
For every $N\geq1$ there is a real circulant Hadamard matrix of type~\textup{I} over $M_2(\mathbb C)$ with associated group $\mathbb Z_N$. For $N>2$ its entries generate $M_2(\mathbb C)$ and $P\ne Q$.
\end{thm}
\begin{proof}
Take $\epsilon=0$ for $N$ even and $\epsilon=1$ for $N$ odd. For $k\in\mathbb Z$ put
\[
 z_k=e^{\pi i k(k+\epsilon)/N},\qquad F_{ia}=z_{a-i},\qquad H_{ia}=s(z_{a-i}).
\]
We have $z_{k+N}/z_k=(-1)^{N+\epsilon}=1$. With $w=e^{2\pi i/N}$ the row quotient is
\[
 z_{a-i}\bar z_{a-j}
 =e^{\pi i(i^2-j^2-\epsilon(i-j))/N}\,w^{(j-i)a}.
\]
This is a scalar multiple of a character. Summing over $a$ proves row orthogonality for $F$. Its projections are the Fourier projections indexed by $j-i$, and those of $\bar F$ are indexed by $i-j$. Each model is faithful on the functions on the cyclic translation group. Proposition~\ref{reflection-model} gives the desired group for $H$.
For $N>2$, $z_0=1$ and $z_1$ is not real. Every column contains the two noncommuting symmetries $s(1),s(z_1)$. Their product has distinct diagonal entries and $s(1)$ interchanges the two coordinates. They generate the whole matrix algebra. For $j-i=1$ the characters indexed by $1,-1$ are distinct. The two projections in the first block of $P_{ij}$ and $Q_{ij}$ are therefore different.
\end{proof}

At $N=3$ the first row of $F$ is $(1,w,1)$ with $w=e^{2\pi i/3}$. Its reflected version is
\[
 H=\begin{pmatrix}
 s(1)&s(w)&s(1)\\
 s(1)&s(1)&s(w)\\
 s(w)&s(1)&s(1)
 \end{pmatrix}.
\]
Here $P_{12}$ and $P_{21}$ are different. Thus even for real entries the magic unitary need not be symmetric.

For a circulant matrix with first row $(a_j)$ let $X_j=a_j a_0^*$. Right multiplication by a common unitary preserves type~\textup{I}, by applying Proposition~\ref{shift-model} to the entrywise adjoint. Thus we can put $X_0=1$ at the outset. In the real example of Theorem~\ref{real-all} these normalized entries are diagonal. Let us see what would be needed to obtain noncommuting normalized entries at prime order.

\begin{prop}\label{small-projective}
Let $H$ be a circulant Hadamard matrix of type~\textup{I} of prime order $p\leq7$. At $p=2,3$ the normalized entries $X_j$ commute. At $p=5,7$ they commute provided they commute up to scalar factors.
\end{prop}
\begin{proof}
At order $2$ there is only one generator besides $X_0=1$. At order $3$ the normal form of Theorem~\ref{three-normal} gives
\[
 U_i=X_{-i},\qquad V_a=X_a,\qquad U_i V_a=(BW^*)^{ia}V_a U_i .
\]
Since $U_1=V_2$, we have $(BW^*)^2=1$. Also $(BW^*)^3=1$, so $B=W$. Taking $i=a=1$ now gives $X_2X_1=X_1X_2$.

For $p=5,7$ assume commutation up to scalars and work in an irreducible representation of the algebra generated by the $X_j$. The group they generate modulo scalar unitaries is abelian, written additively. Its commutation factors define an alternating bicharacter $\chi$, with $UV=\chi(u,v)VU$ for representatives of $u,v$. The bicharacter is nondegenerate by irreducibility. Representatives of distinct classes are linearly independent, being eigenvectors with different characters under conjugation.

Let $v_j$ be the class of $X_j$ and put $d_j=v_{j+1}-v_j$ on the circle of indices. The $d_j$ generate the group and sum to zero. By orthogonality,
\[
 \sum_j X_jX_{j+1}^*=0 .
\]
Thus every difference occurs at least twice. A single difference generates a cyclic group. For $2$ distinct differences $a,b$ occurring $m,n$ times, $ma+nb=0$ gives $\chi(a,b)^m=\chi(a,b)^n=1$, and $\gcd(m,n)=1$. This settles all cases through $5$.

At $7$ there remains the case of differences $a,b,c$ occurring $2,2,3$ times. Here we use the magic condition. The off-diagonal entry for consecutive columns in a column sum of $P$ gives, for each $s$,
\[
 0=\sum_j X_jX_s^*X_{s+1}X_{j+1}^*
   =X_s^*X_{s+1}\sum_j\chi(v_j,d_s)X_jX_{j+1}^* .
\]
For a difference occurring just twice, at $i,j$, the corresponding $2$ terms in the original unweighted sum cancel. Hence $\chi(v_i-v_j,d_s)=1$ for every $s$, giving $v_i=v_j$. Thus the $2$ steps $a$ start at the same vertex, and likewise for $b$.

In this closed walk the $3$ edges of step $c$ alone have even undirected degree at each vertex, since the other edges are doubled. If $c\ne0$ they must form a triangle, there being no loops. As all are steps by $c$, this forces $3c=0$ and the triangle is directed. In either case the $c$ steps balance separately. Hence the $a,b$ steps also balance, forcing $b=-a$ since they are distinct. If $c=0$ the group is cyclic.

Otherwise the $3$ starting vertices for $c$ are $v,v+c,v+2c$. If $\chi(c,a)\ne1$, its order is $3$. Extract the terms of class $-c$ in the weighted sum and cancel the common factor $\chi(v,d_s)$. For $d_s=c,a,b$ we obtain the $3$ Fourier equations on $\mathbb Z_3$ for the $3$ unitaries $X_jX_{j+1}^*$ of this class, forcing them all to vanish. This is impossible, hence $\chi(c,a)=1$. All the generators commute in every irreducible representation, as claimed.
\end{proof}

We do not know if the normalized entries of a circulant Hadamard matrix of type~\textup{I} must commute at every prime order. At $5,7$ a counterexample would already have to leave the class of unitaries commuting up to phases. The distinction between the entries and their successive quotients is important here. It is the cancellation between the latter that can be tested by the magic equations.

\section{Di\c t\u a products and Hopf images}\label{fourier}

For scalar Hadamard matrices $H,K$ of orders $N,M$, Di\c t\u a's construction \cite{dita} allows us to introduce $NM$ phases in the tensor product. Over $A$ we will assume that the coefficient algebras of $H,K$ and the parameter matrix $T$ commute pairwise. In particular we can always work in a tensor product of three algebras. We keep this assumption throughout the section.

\begin{thm}\label{deformation}
Let $H\in M_N(A)$ and $K\in M_M(A)$ be Hadamard matrices of type~\textup{I} and let $T$ be an $N\times M$ matrix of unitaries. If the $3$ coefficient algebras commute with one another, then
\[
 L=H\otimes_T K,\qquad L_{ia,jb}=T_{ib}H_{ij}K_{ab}
\]
is a Hadamard matrix of type~\textup{I} in $M_{NM}(A)$.
\end{thm}
\begin{proof}
All entries are unitaries. Write $D_T$ for the diagonal matrix with entries $T_{ib}$. Direct multiplication gives
\[
 L=(I_N\otimes K)D_T(H\otimes I_M),\qquad
 L^t=(H^t\otimes I_M)D_T(I_N\otimes K^t).
\]
Both matrices become unitary after division by $\sqrt{NM}$. For the second equality we used commutation between the three coefficient algebras.

We have two diagonal matrices for each pair $i,j$, namely
\[
 D_{ij}^P=\mathrm{diag}_c(T_{ic}T_{jc}^*),\qquad
 D_{ij}^Q=\mathrm{diag}_c(T_{jc}^*T_{ic}).
\]
In the first row quotient of $L$ at coordinate $(k,c)$ the factors are $H_{ik}H_{jk}^*$, $K_{ac}K_{bc}^*$ and $T_{ic}T_{jc}^*$. Multiplying by the adjoint at $(l,d)$ gives
\[
 (P_{ia,jb}(L))_{kc,ld}
 =(P_{ij}(H))_{kl}\,T_{ic}T_{jc}^*(P_{ab}(K))_{cd}T_{jd}T_{id}^* .
\]
Reversing the factors in each quotient gives the second formula below. With the two matrix indices separated we obtain
\[
 \begin{aligned}
 P_{ia,jb}(L)&=P_{ij}(H)\otimes D_{ij}^P P_{ab}(K)(D_{ij}^P)^*,\\
 Q_{ia,jb}(L)&=Q_{ij}(H)\otimes D_{ij}^Q Q_{ab}(K)(D_{ij}^Q)^* .
 \end{aligned}
\]
The tensor notation means that the matrices act on different matrix indices, with their commuting coefficients multiplied in $A$. In either formula summing over $b$, or over $a$, replaces the conjugated factor by $I_M$. The remaining sums over $j$ and over $i$ give the identity.

For the transpose, interchange the indices in each pair. We obtain
\[
 (L^t)_{jb,ia}=T_{ib}K_{ab}H_{ij}=(K^t\otimes_{T^t}H^t)_{bj,ai}.
\]
Thus the same calculation gives both magic unitaries for $L^t$, finishing the proof.
\end{proof}

We next apply the two projection formulas to the quantum groups. Fix $E=P$ or $E=Q$. Let $v$ be the fundamental magic unitary of $G_H^E$ and let $u^{(1)},\ldots,u^{(N)}$ be $N$ copies of the fundamental magic unitary of $G_K^E$. Bichon's free wreath product $G_K^E\wr_*G_H^E$ \cite{wreath} is described by the relations
\[
 [u^{(i)}_{ab},v_{ij}]=0,\qquad w_{ia,jb}=u^{(i)}_{ab}v_{ij},
\]
where $[x,y]=xy-yx$ and $w$ is the fundamental magic unitary of the product. Apart from these commutations, one imposes only the relations of the given quantum groups. We use universal function algebras for the presentations.

We can now prove Theorem~A from the Introduction.

\begin{thm}\label{wreath-theorem}
Let $H,K$ be Hadamard matrices of type~\textup{I} of orders $N,M$, and let $T$ be an $N\times M$ array of unitaries. If $A_H,A_K,A_T$ commute pairwise, then $L=H\otimes_T K$ is of type~\textup{I} and
\[
 G_L^E\subset G_K^E\wr_*G_H^E,\qquad
 G_{L^t}^E\subset G_{H^t}^E\wr_*G_{K^t}^E
\]
for $E=P,Q$. The second inclusion uses the ordering $(b,j)$ of the transposed indices.
\end{thm}
\begin{proof}
Theorem~\ref{deformation} gives the first assertion. We factor the 2 row models through the function algebra of the first free wreath product. Write $R_{ij}=E_{ij}(H)$, $S_{ab}=E_{ab}(K)$ and $D_{ij}=D_{ij}^E$. Set
\[
 V_{ij}=R_{ij}\otimes I_M,\qquad
 U^{(i)}_{ab}=\sum_j R_{ij}\otimes D_{ij}S_{ab}D_{ij}^*.
\]
The first formula represents $C(G_H^E)$. For fixed $i$, the second represents $C(G_K^E)$. Indeed, if $\rho_K$ denotes the representation induced by $\pi_K^E$ on its Hopf image, the map on the whole algebra is
\[
 x\ \longrightarrow\ \sum_j R_{ij}\otimes D_{ij}\rho_K(x)D_{ij}^* .
\]
It is unital and multiplicative by the orthogonality of the $R_{ij}$ for fixed $i$ and by the commutation of their entries with the other coefficients. It preserves adjoints for the same reason. Finally,
\[
 U^{(i)}_{ab}V_{ij}=V_{ij}U^{(i)}_{ab}
 =R_{ij}\otimes D_{ij}S_{ab}D_{ij}^*=E_{ia,jb}(L).
\]
Thus the images of the generators satisfy the defining relations, and the representation obtained on $w$ is exactly $\pi_L^E$. The first inclusion follows by the definition of the Hopf image. Interchanging $H,K$ and transposing all 3 matrices gives the second one.
\end{proof}

For scalar matrices the free wreath product bound is due to \cite{bbs}, with the Fourier case studied further in \cite{walk}. The calculation shows where commutation is used in passing to operators. A diagonal $D_{ij}$ acts by conjugation on the whole model of $K$. No two entries of this diagonal have to be interchanged.

Let $X,Y$ be finite abelian groups of orders $N,M$, written additively. Choose symmetric nondegenerate bicharacters identifying each group with its dual, and denote both pairings by $\langle\ ,\ \rangle$. Thus $F_X=(\langle i,j\rangle)_{i,j\in X}$, and similarly for $F_Y$. For $T=(t_{ic})$ we have
\[
 L_{ia,jb}=\langle i,j\rangle\langle a,b\rangle t_{ib},
 \qquad L_{i0,0b}=t_{ib}.
\]
The coefficients of $L$ therefore generate precisely the algebra generated by the parameters.

The quantum groups of $F_X,F_Y$ are $X,Y$ acting by translations. Indeed, the quotient of two rows of $F_X$ is the character indexed by their difference. The corresponding projections $R_{ij}=R_{i-j}$ form a partition into $N$ nonzero projections, giving a faithful model of $C(X)$. The calculation for $Y$ is identical.

Write $e_r$ for the point masses of $C(X)$. In the free wreath presentation $v_{ij}=e_{i-j}$, so each $e_r$ commutes with every copy of $C(Y)$. Identifying $C(Y)$ with the group algebra of its dual, we thus have, as a $*$-algebra,
\[
 \mathrm{Pol}(Y\wr_*X)=\mathbb C[*_{i\in X}Y]\otimes C(X).
\]
Here $\mathrm{Pol}$ denotes the algebra of representative functions. This description of the algebra does not assert that the coproduct is a tensor product.

We now allow relations between the parameters. Let $\Gamma$ be a discrete group and take $t_{ic}\in\Gamma$, viewed as unitaries in its full group $C^*$-algebra $C^*(\Gamma)$. In particular they have a simultaneous specialization to $1$. This hypothesis will be used to move between the different summands of the model. No linear independence of the parameters themselves is required.

Consider the representation constructed earlier in this section for $E=P$ on the summand $e_r$. The first matrix index is restricted to the range of $R_r$, of dimension $1$. On the remaining index the element $y$ in copy $i$ acts as
\[
 D_{i,r}\lambda_yD_{i,r}^*,\qquad \lambda_y e_c'=e_{c+y}',\qquad
 D_{i,r}=\mathrm{diag}_c(d_{i,c}),\qquad d_{i,c}=t_{ic}t_{i-r,c}^{-1},
\]
where $e_c'$ denotes a coordinate vector of $\mathbb C^Y$. Indeed the Fourier projections $S_{a0}$ are the spectral projections of the translations, with $\lambda_y=\sum_a\overline{\langle y,a\rangle}S_{a0}$. We use this Fourier identification of the group generators.

Put $\Lambda=*_{i\in X}Y$, write $y^{(i)}$ for $y$ in copy $i$, and let $\alpha_s$ add $s$ to all copy indices. The matrices above define representations
\[
 \rho_r\colon\Lambda\to U_{|Y|}(C^*(\Gamma)),\qquad
 \rho_r(y^{(i)})=D_{i,r}\lambda_yD_{i,r}^*.
\]
These are monomial matrices with entries from $\Gamma$ at their nonzero positions. Let
\[
 K=\bigcap_{r,s\in X}\ker(\rho_r\circ\alpha_s).
\]
The kernels in this formula are group kernels. They can be tested by a word calculation in $\Gamma$ together with addition in $Y$.

\begin{thm}\label{words}
For the row model $P$ of the Hadamard matrix $L=F_X\otimes_T F_Y$ of type~\textup{I} with group parameters we have
\[
 \mathrm{Pol}(G_L^P)=\mathbb C[\Lambda/K]\otimes C(X),\qquad
 \Delta(g)=\sum_{r\in X}g e_r\otimes\alpha_{-r}(g)
\]
for $g\in\Lambda/K$, with $\Delta(e_s)=\sum_{a+b=s}e_a\otimes e_b$. For $Q$ the formula holds with $d_{i,c}=t_{i-r,c}^{-1}t_{ic}$. Transposing the parameter array and exchanging $X,Y$ gives the other $2$ answers.
\end{thm}
\begin{proof}
The coproduct formula before quotienting follows from the free wreath product by summing its matrix coproduct against the characters of $Y$. Indeed on the summand $e_r$ the intermediate outer index starting from $i$ must be $i-r$. Since $K$ is normal and translation invariant, imposing $g=1$ for $g\in K$ defines a Hopf quotient, with the antipode given on $g$ by $\sum_r e_r\alpha_{-r}(g^{-1})$. The model factors through it by the formula for $\rho_r$ above. Changing the order of the quotients gives exactly the other $d_{i,c}$.

To see why there are no further linear relations, first specialize the parameters to $1$. The resulting translations give characters $\epsilon_s$ of the Hopf image with $\epsilon_s(e_t)=\delta_{st}$ and $\epsilon_s(g)=1$. If we convolve $\epsilon_{-s}$, the representation on summand $r$, and $\epsilon_{s-r}$ in this order, we obtain a representation supported on $e_0$ acting by $\rho_r\circ\alpha_s$. Here convolution of representations means composing the coproduct with their tensor product.

Take the direct sum of all these representations on $e_0$, adding the character $\epsilon_0$. Use a faithful state on the generated algebra with positive weight on every summand. Its value $\phi(g)$ on a group element equals $1$ for $g\in K$ and has $|\phi(g)|<1$ otherwise. Indeed some unitary is then different from $1$, and the scalar summand has value $1$. Convolution powers on $e_0$ give the pointwise powers $\phi(g)^l$. They converge on the group algebra to the canonical trace of $\Lambda/K$.

Thus the Hopf image kernel on $e_0$ is zero in the proposed quotient. If $x$ belonged to it, the trace just obtained would vanish on $x^*x$, whose trace is the sum of the squared absolute values of the coefficients in the group basis. Translation by $\epsilon_s$ gives the other summands. This proves the theorem on representative functions.
\end{proof}

The formula determines the compact quantum group, independently of any choice of completion for its representative functions. It also gives a counting problem. Write $\chi$ for the sum of the diagonal coefficients of the action on $X\times Y$.

\begin{cor}\label{wordmom}
For the Hadamard matrix $L$ of type~\textup{I} in Theorem~\ref{words} and $k\geq1$, the moments are
\[
 \int_{G_L^P}\chi^k=
 \frac{1}{|X|}\#\{(i_1,y_1,\ldots,i_k,y_k)\in(X\times Y)^k:
                  y_1^{(i_1)}\ldots y_k^{(i_k)}\in K\}.
\]
The same rule applies to the other models with their corresponding kernels.
\end{cor}
\begin{proof}
The product of the group trace and the uniform state on $X$ is left and right invariant by the coproduct formula, since the automorphisms preserve the identity. Fourier inversion on $Y$ gives $\chi=e_0\sum_{i,y} y^{(i)}$. Taking powers proves the result.
\end{proof}

In particular the question of obtaining the entire free wreath product is a question about reduced words. We record a criterion which will also work when the parameters satisfy commutation relations.

\begin{lem}\label{free-test}
For the Hadamard matrix $L$ of type~\textup{I} in Theorem~\ref{words}, suppose that for some $r\ne0$ the differences $d_{i,c}$ in each column $c$ are distinct nonidentity elements of a subgroup $B_c\subset\Gamma$. If the $B_c$ generate their free product then $G_L^P=Y\wr_*X$. The same test with the reversed differences applies to $Q$.
\end{lem}
\begin{proof}
Take a nonempty reduced word $y_1^{(i_1)}\ldots y_l^{(i_l)}$, where $y_k\ne0$ and neighboring copies differ. Starting at $c_l$, put $c_{k-1}=c_k+y_k$ for $k=l,\ldots,1$. The only nonzero coefficient in that column of the word under $\rho_r$ is at $c_0$ and equals
\[
 d_{i_1,c_0}
 \left(\prod_{k=1}^{l-1}d_{i_k,c_k}^{-1}d_{i_{k+1},c_k}\right)
 d_{i_l,c_l}^{-1}.
\]
Every factor, counting each inner pair as one factor, is nontrivial in its column subgroup. Consecutive column indices differ, so this coefficient is a nonidentity group element. Thus $\rho_r$ is injective and Theorem~\ref{words} gives the assertion.
\end{proof}

By universal parameters we mean the canonical generators of $C^*(F_{NM})$, where $F_{NM}$ here denotes the free group on $X\times Y$. An array has level $q$ if each entry has $q$-th power $1$. Here we can impose a finite level $q\geq2$ on the parameters by requiring $t_{ic}^q=1$ at every cell. The group is then the free product of $NM$ copies of $\mathbb Z_q$. The level of the resulting matrix divides the least common multiple of $q$ and the exponents of $X,Y$.

\begin{thm}\label{universal-wreath}
For the Hadamard matrix $L=F_X\otimes_T F_Y$ with universal parameters for type~\textup{I}, unrestricted or of any finite level $q\geq2$, we have
\[
 G_L^P=G_L^Q=Y\wr_*X,\qquad
 G_{L^t}^P=G_{L^t}^Q=X\wr_*Y
\]
in the natural actions on $X\times Y$ and $Y\times X$, respectively.
\end{thm}
\begin{proof}
Suppose first that both sizes are at least $2$. Choose any $r\ne0$. The subgroups generated by the individual columns generate their free product. In each column the differences
\[
 t_{ic}t_{i-r,c}^{-1},\qquad t_{i-r,c}^{-1}t_{ic}
\]
are reduced words of length $2$. In either list the words are distinct as $i$ varies, even when the generators are involutions. Lemma~\ref{free-test} applies in both orders, and transposition interchanges the groups. If one factor has order $1$, the parameters multiply individual lines of a scalar Fourier matrix. In either order of the quotient they cancel or give a constant unitary on the right of a scalar vector, leaving the usual Fourier projections.
\end{proof}

For comparison, one can take $T$ to consist entirely of $1$'s. Then the group is $X\times Y$ and the kernel in Theorem~\ref{words} identifies all the copies of $Y$. The calculation of intermediate quotients will depend on which differences can still be distinguished.

\section{Quantum permutations and deformations}

For a scalar Hadamard matrix $H$ and a magic unitary $u$, the entries of $L=Hu$ are unitaries because each column of $u$ is a partition of unity. Within a column of $L$ they commute for the same reason. Both $L/\sqrt N$ and $L^t/\sqrt N=u^tH^t/\sqrt N$ are unitary. This suffices for the row models, and gives the following formula independently of the conditions on the transpose.

\begin{prop}\label{permuted}
Let $H$ be a scalar Hadamard matrix and $u$ a magic unitary over $A$. Put $L=Hu$. Then
\[
 P_{ij}(L)=Q_{ij}(L)=u^t P_{ij}(H)u
\]
for all $i,j$, with scalar matrices on the right viewed in $M_N(A)$. In particular the Hopf image of either row model is $C(G_H)$.
\end{prop}
\begin{proof}
By orthogonality of the projections in column $a$ of $u$, we have
\[
 L_{ia}L_{ja}^*=\sum_k H_{ik}\bar H_{jk}u_{ka}.
\]
Thus $z_{ij}(L)=u^t z_{ij}(H)$, giving the stated conjugacy. The scalar inclusion into $M_N(A)$ is faithful and the conjugating unitary is the same for every $i,j$. Hence the defining representations have the same kernel and the same Hopf image.
\end{proof}

The difficulty is on transposing. One way to ensure that the two remaining matrices are magic is to have commuting entries in each row of $Hu$. We first examine what this would require of a single row.

\begin{lem}
Let $N\geq4$ and $z\in\mathbb C^N$. The entries of the row $zu$ commute for every magic unitary $u$ of order $N$ over every $C^*$-algebra if and only if at least $N-1$ coordinates of $z$ agree.
\end{lem}
\begin{proof}
If all coordinates equal $a$ except possibly $z_r=b$, the entries of $zu$ are $a+(b-a)u_{rj}$, which commute. For the converse take disjoint pairs of positions $(r,s)$ and $(t,v)$. On these pairs place respectively the two blocks
\[
 \begin{pmatrix}p&1-p\\1-p&p\end{pmatrix},
 \qquad \begin{pmatrix}q&1-q\\1-q&q\end{pmatrix}
\]
of a magic unitary, with the identity elsewhere. Here $p,q\in M_2(\mathbb C)$ are noncommuting projections. The commutator of coordinates $r,t$ of $zu$ is $(z_r-z_s)(z_t-z_v)[p,q]$.

It follows that there cannot be two disjoint unequal pairs. Choose one unequal pair, if there is one. All remaining coordinates are equal to a common $c$, since they cannot contain an unequal pair. At least two positions remain. If neither member of the chosen pair equals $c$, matching each with a different remaining position gives a contradiction.
\end{proof}

We apply the lemma to each row separately. In the following statement row phases are ordinary scalar phases.

\begin{prop}\label{perm-strong}
Let $H$ be a scalar Hadamard matrix of order $N\geq4$. The entries in each row of $Hu$ commute for every magic unitary $u$ of order $N$ over every $C^*$-algebra precisely when $N=4$ and $H$ is obtained from $J-2I_4$ by row phases and permutations of rows and columns.
\end{prop}
\begin{proof}
After dividing each row by its repeated value, every row is all $1$ with at most one exception. A constant row cannot be orthogonal to a second row of this form, and two rows with their exceptions at the same place cannot be orthogonal either. In both cases the scalar product would contain at least $N-1$ copies of $1$ and at most one other term of modulus $1$.

The exceptional positions are therefore all different. For two rows with exceptional entries $s_i,s_k\in\mathbb T$, orthogonality reads
\[
 N-2+s_i+\bar s_k=0 .
\]
This forces $N=4$, and equality in the triangle inequality forces $s_i=s_k=-1$. Conversely for $K=J-2I_4$ we have $Ku=J-2u$, whose rows commute internally since the projections in each row of $u$ are orthogonal. Row phases and permutations of the rows preserve the conclusion, and a permutation of the columns of $K$ can be absorbed into the magic unitary multiplying $K$ on the right.
\end{proof}

We now require only that $P(L^t)$ be magic for every $u$ over every $C^*$-algebra. For $i\ne j$, the sum down column $b$ gives
\[
 \sum_a L_{ia}L_{ib}^* L_{jb}L_{ja}^*=0.
\]
Here the 2 middle factors are fixed as $a$ varies. We can use the 2 blocks of the preceding test to determine how they interact with the outside factors.

\begin{lem}\label{perm-test}
Suppose $P((Hu)^t)$ is magic for every magic unitary $u$ of the same order. For $i\ne j$ we have
\[
 (H_{ir}-H_{is})(\bar H_{jr}-\bar H_{js})
 (\bar H_{it}H_{jt}-\bar H_{iv}H_{jv})=0
\]
whenever $r,s,t,v$ are distinct.
\end{lem}
\begin{proof}
Use the 2 blocks with noncommuting projections $p,q$ on the pairs $(r,s),(t,v)$, respectively. Set $b=t$ and put
\[
 B=L_{it}^*L_{jt}=\bar H_{it}H_{jt}q+\bar H_{iv}H_{jv}(1-q).
\]
Outside the pair $r,s$ all entries commute with $B$. If we move $B$ to the left throughout the sum we obtain zero by row orthogonality. The difference between the original sum and this zero is
\[
 -(H_{ir}-H_{is})(\bar H_{jr}-\bar H_{js})
 \big(pB(1-p)+(1-p)Bp\big).
\]
Indeed these are the 2 off-diagonal terms relative to $p,1-p$ in the expansion at $r,s$. Substituting $B$ gives the last scalar factor in the statement, multiplied by $pq(1-p)+(1-p)qp$. This matrix is nonzero since $p,q$ do not commute.
\end{proof}

The test leaves 2 possibilities at order $4$. To distinguish them we use a magic unitary constructed from quaternions as in \cite{pauli}.

We can now prove Theorem~B from the Introduction, together with 2 other equivalent conditions.

\begin{thm}\label{perm-all}
For a scalar Hadamard matrix $H$ of order $N\geq4$ the following are equivalent.
\begin{enumerate}
\item $Hu$ is a Hadamard matrix of type~\textup{I} for every magic unitary $u$ of order $N$ over every $C^*$-algebra.
\item $P((Hu)^t)$ is magic for every such $u$.
\item The entries in each row of $Hu$ commute for every such $u$, so that $Hu$ is a Hadamard matrix of type~\textup{III}.
\item $N=4$ and $H=D(J-2R)$, with $D$ diagonal unitary and $R$ a permutation matrix.
\end{enumerate}
\end{thm}
\begin{proof}
We have $(1)\Rightarrow(2)$ by definition and $(3)\Leftrightarrow(4)$ by Proposition~\ref{perm-strong}. Indeed, permuting the rows and columns of $J-2I_4$ leaves $J$ fixed and replaces $I_4$ by a permutation matrix. For $(3)\Rightarrow(1)$, Proposition~\ref{permuted} gives both row models. Commutation in each row gives equality of the quotient vectors for the transpose, so Proposition~\ref{magic-sums} gives the other 2 magic unitaries.

It remains to prove $(2)\Rightarrow(4)$. Fix 2 columns $r,s$. At least 2 rows differ at these positions, by orthogonality of the columns. For any 2 such rows $i,j$, Lemma~\ref{perm-test} says that $\bar H_{it}H_{jt}$ has a common value $\lambda$ for all $t$ outside $r,s$. Hence
\[
 (N-2)\lambda+\bar H_{ir}H_{jr}+\bar H_{is}H_{js}=0.
\]
Since $|\lambda|=1$, we have $N=4$, and the last 2 terms are both $-\lambda$. Thus the quotient $H_{ir}/H_{is}$ has the same value at all rows where it differs from $1$. Orthogonality of the columns forces that value to be $-1$, occurring twice.

Applying this to every pair of columns, we can make $H$ real by row phases. Such phases do not change the test, since on the transpose they are column phases and cancel in both quotients. Permutations of rows and columns also preserve the hypothesis. All rows of the sign matrix have the same parity of minus signs, since 2 orthogonal sign rows of length $4$ differ twice. For odd parity each row can be made to have a single minus sign. Their positions are distinct, giving $J-2I_4$ up to permutations.

For even parity, up to sign there is one constant row and there are exactly $3$ balanced rows. Thus we need only exclude
\[
 H=F_2\otimes F_2=
 \begin{pmatrix}1&1&1&1\\1&-1&1&-1\\1&1&-1&-1\\1&-1&-1&1\end{pmatrix}.
\]
In the quaternion basis $e=(1,\mathbf i,\mathbf j,\mathbf k)$ set $v=\mathbf i+\mathbf j+\mathbf k$ and take $u_{ka}$ to be the projection onto $e_k v e_a$ in the complexified space. This gives a magic unitary since multiplication by a unit quaternion is orthogonal on either side.

Here is the calculation with indices $1,\ldots,4$. Write $T_a$ for right multiplication by $e_a$ and set $A=3L_{21}$ and $B=3L_{31}$, where $L=Hu$. Using $u_{k1}=(e_kv)(e_kv)^t/3$ in real coordinates gives
\[
 A=\begin{pmatrix}-1&-2&0&2\\-2&1&2&0\\0&2&-1&2\\2&0&2&1\end{pmatrix},\qquad
 B=\begin{pmatrix}-1&0&2&-2\\0&-1&2&2\\2&2&1&0\\-2&2&0&1\end{pmatrix}.
\]
Since $3L_{2a}=T_a A T_a^t$ and $3L_{3a}=T_a B T_a^t$, the $(1,2)$ coefficient of the $(2,3)$ block of the first column sum of $P(L^t)$ is
\[
 \frac{1}{4\cdot3^4}\sum_{a=1}^4
 \big(T_a A T_a^t A B T_a B T_a^t\big)_{12}
 =\frac{0-48-60+12}{324}=-\frac{8}{27}.
\]
This contradicts the magic condition and excludes the even case.
\end{proof}

For $K=J-2I_4$ the diagonal row quotients are all the constant vector. For $i\ne j$ the quotient has minus signs exactly at $i,j$. Complementary pairs give opposite vectors and therefore the same projection. Indexing the four rows by $\mathbb Z_2^2$, the projection depends only on $i+j$, and the four resulting nonzero projections are mutually orthogonal. This is the faithful function algebra model of the regular Klein group. Row phases cancel in its projections, and row and column permutations only relabel or conjugate the model.

The algebra $A_L$ and the quantum group $G_L$ record different information. For $L=J-2u$, the coefficients recover every entry of $u$, whereas the model defining $G_L$ is unitarily conjugate to the one for the scalar matrix $J-2I_4$.

Dephasing gives a quite different answer at this order. We start with real entries, where the proof uses only the sums along the lines.

\begin{prop}\label{real-dephased}
At order $4$ every dephased real Hadamard matrix of type~\textup{I} has commuting entries. In particular it is a family of scalar dephased matrices over the spectrum of $A_H$.
\end{prop}
\begin{proof}
For $2\leq i,j\leq4$ put $p_{ij}=(1+H_{ij})/2$. Orthogonality to the constant row and column gives $\sum_j p_{ij}=\sum_i p_{ij}=1$ in this $3\times3$ square. The projections in each such sum are pairwise orthogonal.

Take $a=p_{ij}$ and $b=p_{kl}$ in different rows and columns, and write $c=p_{mn}$ for the entry in the remaining row and column. Expanding row $k$ and then column $n$ gives
\[
 ab=a(1-p_{kj}-p_{kn})=a(1-p_{kn})=ac.
\]
The same identity with $a,b,c$ permuted gives $ba=bc$ and $cb=ca$. Taking adjoints as well, we get $ab=cb=ca=ba$. Hence all the $p_{ij}$ commute, and so do the entries of $H$.
\end{proof}

We can apply the permutation test to another class of matrices by writing the entries as powers of unitaries.

We use the master Hadamard matrices of Avan, Fonseca, Frappat, Kulish, Ragoucy and Rollet \cite{master}. Fix distinct integer exponents $n_0=0,n_1,\ldots,n_{N-1}$ and put
\[
 H_{ia}=U_i^{n_a},\qquad U_0=1,\qquad f(z)=\sum_a z^{n_a}.
\]
The constant row makes the spectral test finite.

\begin{prop}\label{mastertest}
The $4$ orthogonality relations for this array hold exactly when $f(U_i)=0$ for $i\ne0$ and the spectral projections $p_{it}$ of $U_i$, with $p_{0,1}=1$, satisfy
\[
 p_{it}p_{js}=0\qquad(i\ne j,\ f(t\bar s)\ne0).
\]
These conditions concern orthogonality alone. The magic conditions must still be checked.
\end{prop}
\begin{proof}
Comparison with the constant row gives $f(U_i)=0$ for $i\ne0$. Its spectrum therefore lies among the finitely many circle zeros of the Laurent polynomial $f$. Spectral compression now gives exactly the second condition. Conversely that condition gives row orthogonality with either order of adjunction since $f(\bar z)=\overline{f(z)}$. The relations $HH^*=\bar H H^t=NI_N$ give the other 2 by the zero diagonal projection argument of Section~\ref{basics}.
\end{proof}

For $n_a=a$ this has a particularly simple interpretation. Write $U_i=\sum_k w^k p_{ik}$, $w=e^{2\pi i/N}$. The second condition makes the projections orthogonal down each column. Their column sums are at most $1$ and add to $N$, so $p$ is magic. Moreover $p_{00}=1$, and
\[
 H=pF_N,\qquad p=1\oplus v .
\]
Conversely any magic unitary $v$ of size $N-1$ gives the orthogonality relations. Thus the algebra of the generators before the magic tests on the quotients is $C(S_{N-1}^+)$.

\begin{prop}
For the consecutive exponents and every $N\ge5$, the universal array $pF_N$ above fails to be a Hadamard matrix of type~\textup{I}. For $N\le4$ its entries commute and it is even of type~\textup{III}.
\end{prop}
\begin{proof}
The second assertion follows from commutativity of magic unitaries of size at most $3$. For the first one transpose and use the 2 disjoint blocks of Lemma~\ref{perm-test} on $r,s,t,v=1,2,3,4$, leaving $0$ fixed. The proof of that lemma uses only this particular test matrix for these indices. Taking Fourier rows $1,2$, all 3 differences in the test are nonzero. This proves the assertion.
\end{proof}

We now turn to deformations. At a scalar matrix $H$ we can ask for the infinitesimal solutions of the equations over $A$ or for derivatives of actual paths. These give different answers already at order $4$.

For a dephased scalar Hadamard matrix $H$ let $D(H)$ be the space of real arrays $X$ with zero first row and column satisfying
\[
 \sum_a H_{ia}\bar H_{ja}(X_{ia}-X_{ja})=0\qquad(i\ne j).
\]
Its dimension $d(H)$ is the dephased defect in the convention of Tadej and \.Zyczkowski \cite{tz}. Write $A_{sa}$ for the real space of self-adjoint elements. We use the maximum of the entry norms for arrays. Denote by $T_s(H)$ the space of solutions of the linearized dephased equations of type~\textup{I} over $M_s(\mathbb C)$, considered as a real vector space.

\begin{thm}\label{defect-linear}
At a scalar dephased $H$ the linearization of the dephased Hadamard equations of type~\textup{I}, in the coordinates $L_{ia}=H_{ia}\exp(iX_{ia})$, has kernel
\[
 D(H)\otimes_{\mathbb R} A_{sa}.
\]
If $d(H)=0$ there is an $\epsilon_H>0$, independent of $A$, such that every dephased Hadamard matrix of type~\textup{I} within $\epsilon_H$ of $H$ equals $H$.
\end{thm}
\begin{proof}
Differentiating row orthogonality gives the displayed system. Taking real and imaginary scalar parts is valid since the unknowns are self-adjoint. Column orthogonality follows to first order by differentiating the inverse identity at the scalar unitary $H/\sqrt N$. The other adjunction order gives conjugated scalar equations. Commutators vanish to first order at scalars. Thus the derivatives of $z$ and $w$ agree and Proposition~\ref{magic-sums} gives the linearized magic conditions. Real row reduction proves the kernel formula over any real vector space.

For the last assertion let $M$ be the real system with the zero coordinates removed. Choose a scalar real left inverse. Its maximum absolute row sum bounds its norm with coefficients in every $A_{sa}$. Within a fixed neighborhood the principal logarithms exist, and the exponential series gives
\[
 \|MX\|\leq C_N\|X\|^2
\]
for a solution, by bounding the terms of total degree at least $2$ in the ordered products. The constant depends only on $N$ for $\|X\|\leq1$. Thus $\|X\|\leq C_H\|X\|^2$. The logarithm series near $1$ gives the required uniform neighborhood.
\end{proof}

For clarity, at a cyclic Fourier matrix put $\widehat X_i(k)=\sum_a w^{ka}X_{ia}$. Before dephasing the equations read
\[
 \widehat X_i(k)=\widehat X_{i-k}(k).
\]
For each frequency the number of cosets is $\gcd(k,N)$, including $N$ for $k=0$. Pairing opposite frequencies by conjugation gives this count over the reals after summing, with the self-inverse frequencies already real. Removing the $2N-1$ row and column phase directions gives the formula of Tadej and \.Zyczkowski \cite{tz}
\[
 d(F_N)=\sum_{k=0}^{N-1}\gcd(k,N)-2N+1 .
\]
At a prime this is zero. In particular every dephased scalar point at order $5$ is isolated uniformly over the coefficient algebras, by Haagerup's classification \cite{haa}. This argument uses only the scalar rank of the equations, and gives no global classification over $A$ by itself.

There is also a uniform statement along the ordinary Fourier curve of order $4$. We use the notation
\[
 F(q)=\begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&q&-q\\1&-1&-q&q
 \end{pmatrix},\qquad q\in\mathbb T.
\]
Up to permutations of the last $3$ rows and columns these are all the dephased scalar matrices of order $4$. Indeed, if $1+u+v+w=0$ with $u,v,w\in\mathbb T$, then
\[
 (1+u)(1+v)(1+w)=1+u+v+w+uvw(1+\bar u+\bar v+\bar w)=0.
\]
Thus every row after the first contains $-1$. In the real case the position of the second $1$ distinguishes the $3$ rows, giving $F(1)$ up to permutations.

Otherwise arrange a nonreal row as $(1,-1,q,-q)$. The other $2$ nonconstant rows begin with $(1,t)$ and $(1,-t)$, so we can choose one with $t\ne-1$. Its last $2$ entries are $-1,-t$ in some order. Orthogonality to the chosen row gives $(1-\bar t)(1\pm q)=0$, hence $t=1$. The column sums now determine the last row.

Replacing $q$ by a unitary $U$ gives a Hadamard matrix over the commutative algebra $C^*(1,U)$.

\begin{prop}\label{four-near}
Let $q\in\mathbb T$ with $q\ne\pm1$. In a neighborhood of $F(q)$ independent of $A$, every dephased Hadamard matrix of type~\textup{I} equals $F(U)$ for a unique unitary $U$ near $q$. In particular all its entries commute.
\end{prop}
\begin{proof}
Write $L$ for the linearization and $X_{ia}$ for the 9 unknowns with $1\leq i,a\leq3$. The comparison of rows $2,3$ with row $0$ gives $X_{21}=X_{31}=0$, $X_{22}=X_{23}$ and $X_{32}=X_{33}$, since $q$ is nonreal. Column comparison similarly gives $X_{12}=X_{13}=0$ and identifies the 4 remaining bottom entries. Row $1$ now gives $X_{11}=0$. Fixing $X_{22}$ therefore makes the system injective.

Given a solution in logarithm coordinates take $U=qe^{iX_{22}}$ and let $Y$ be the logarithm array for $F(U)$. This is a solution, by direct multiplication, with the same coordinate $22$. Subtract the 2 systems. Telescoping the difference of each ordered monomial of degree at least $2$ gives
\[
 \|L(X-Y)\|\leq C\max(\|X\|,\|Y\|)\|X-Y\|
\]
in a fixed small ball. Use the scalar left inverse on the subspace of differences with zero coordinate $22$. For small enough radius this forces $X=Y$, and $U$ is the entry at $22$.
\end{proof}

The meeting point of the scalar curves is more delicate. Write $K=F_2\otimes F_2$ with columns reordered so that the lower $3\times3$ square has $1$ on its diagonal and $-1$ off the diagonal. We use this ordering in the next theorem.

\begin{thm}\label{walshcone}
At $K$ the dephased linearized directions for type~\textup{I} have lower square
\[
 X=\begin{pmatrix}
 B+C&C&B\\ C&A'+C&A'\\ B&A'&A'+B
 \end{pmatrix},\qquad A',B,C\in A_{sa}.
\]
A direction is the derivative in exponential coordinates of a differentiable path of dephased Hadamard matrices of type~\textup{I} if and only if
\[
 A'B=BC=CA'=0 .
\]
All such directions are realized by analytic paths with commuting entries.
\end{thm}
\begin{proof}
The linear equations against line $0$ give the diagonal entries as the sums of the other 2 in the same row, and similarly in the same column. For distinct nonzero $a,b$ let $c$ be the remaining index. Comparing rows $a,b$ gives
\[
 -X_{aa}+X_{ba}-X_{ab}+X_{bb}+X_{ac}-X_{bc}=0 .
\]
Using the diagonal equations yields $2(X_{ba}-X_{ab})=0$. This gives the displayed square and conversely all the equations hold.

Write the logarithm array along the path as $tX+o(t)$. Take the self-adjoint part of the row sum equations. Since $\cos Z=1-Z^2/2+O(\|Z\|^4)$, row $1$ gives $(B+C)^2=B^2+C^2$. Thus $BC+CB=0$, and we have all 3 anticommutators by symmetry.

We use next the column sum of $P$ with fixed second index $j$. For $a\ne b$ subtract the zero sum obtained by moving the 2 middle factors to the left. This gives
\[
 \sum_i [H_{ia}, H_{ja}^*H_{jb}]\,H_{ib}^*=0 .
\]
The constant terms are scalar, so division by $t^2$ and passage to the limit gives
\[
 \left[\sum_i K_{ia}K_{ib}X_{ia},\,X_{jb}-X_{ja}\right]=0 .
\]
For $a=1,b=2$ the sum is $-2C$. Taking $j=1,2$ gives $[C,B]=[C,A']=0$. Permuting the indices gives the remaining commutator. Together the 2 sets of equations give exactly the vanishing products in the statement.

Conversely these products and their adjoints vanish. In the commutative algebra generated by $A',B,C$ at most one of their values at each character is nonzero. The entrywise formula $K_{ia}\exp(itX_{ia})$ is then at each point a permutation of the deformed Fourier matrix, since one varies just the $2\times2$ square complementary to the fixed nonzero index. This proves the assertion.
\end{proof}

In particular over $M_s(\mathbb C)$ the linear dimension is $3s^2$, whereas an actual first derivative requires 3 mutually orthogonal support spaces. Already over $M_2(\mathbb C)$ one can move on 2 different scalar curves at the same time. Over a general $A$ the equations on the products avoid any assumption that the support projections belong to $A$.

We can in fact go from the tangent calculation to a whole neighborhood of $K$. The point is that a remainder of order $3$ in the norm of the parameters is too large for this purpose. We must also keep a factor measuring the products of distinct parameters.

\begin{thm}\label{walsh-near}
There exists $\epsilon>0$, independent of $A$, with the following property. Every dephased Hadamard matrix $H$ of type~\textup{I} with $\max_{i,a}\|H_{ia}-K_{ia}\|<\epsilon$ is of the form
\[
 H_{ia}=K_{ia}\exp(iX_{ia}),\qquad
 (X_{ia})_{i,a=1}^3=
 \begin{pmatrix}B+C&C&B\\ C&A'+C&A'\\ B&A'&A'+B\end{pmatrix},
\]
with $A',B,C$ self-adjoint and $A'B=BC=CA'=0$. In particular all the entries commute.
\end{thm}
\begin{proof}
Write $H_{ia}=K_{ia}\exp(iY_{ia})$ with $Y_{ia}$ small and self-adjoint, using the principal logarithm. Put $A'=Y_{23}, B=Y_{13}, C=Y_{12}$ and form the array $X$ in the statement, with first row and column zero. Write
\[
 t=\max_{i,a}\|Y_{ia}\|,\qquad
 d=\max(\|A'B\|,\|BC\|,\|CA'\|).
\]
The reverse products have the same norms. Any word of length $n$ involving at least $2$ letters has norm at most $dt^{n-2}$, since somewhere in the word consecutive letters differ.

Write the dephased equations as $\Phi(Y)=0$, taking real and imaginary parts, and let $L$ be their linearization. We use the orthogonality equations and the magic equations, including the commutator equations in the proof of Theorem~\ref{walshcone}. The array $X$ belongs to $\ker L$, and $L$ has a scalar left inverse on arrays vanishing at $23,13,12$, by the description of the kernel. As in Theorem~\ref{defect-linear} we have, with constants independent of $A$,
\[
 \|\Phi(Y)-\Phi(X)-L(Y-X)\|\leq C_1 t\|Y-X\|.
\]
Indeed both arrays have norm at most $2t$, and we can telescope the ordered products in the exponential series.

In the series for $\Phi(X)$ the terms involving a single letter vanish in each degree. Setting the other $2$ letters to zero gives an exact solution on a scalar Fourier curve by functional calculus. Thus the word estimate gives $\|\Phi(X)\|\leq C_2 d$. Here and below the scalar majorants converge, by expanding the finitely many products of exponential series with absolute values of the coefficients. Applying the left inverse to $Y-X$ and absorbing the term in $t\|Y-X\|$ gives
\[
 \|Y-X\|\leq C_3d .
\]
Now take just the self-adjoint parts of the row sums and the commutator equations used in Theorem~\ref{walshcone}. Denote this system by $\Psi$, and its quadratic part by $\Psi_2$. Its linear part is zero. Hence
\[
 \|\Psi(X)-\Psi(Y)\|\leq C_4t\|X-Y\|,\qquad
 \|\Psi(X)-\Psi_2(X)\|\leq C_5td .
\]
The second estimate uses the same word bound starting in degree $3$. As $\Psi(Y)=0$, we get $\|\Psi_2(X)\|\leq C_6td$.

The quadratic terms computed in Theorem~\ref{walshcone} give, up to nonzero scalar factors, the $3$ anticommutators and the $3$ commutators of the parameters. Adding and subtracting gives $d\leq C_7td$. For small $t$ we conclude that $d=0$, hence $Y=X$. The logarithm series gives a uniform choice of $\epsilon$. Conversely the indicated arrays give solutions by the last part of Theorem~\ref{walshcone}.
\end{proof}

We can now prove Theorem~C from the Introduction, with a uniform neighborhood of the whole dephased scalar family at order $4$.

\begin{thm}\label{defect-complete}
For every dephased scalar Hadamard matrix $H$ we have
\[
 \dim_{\mathbb R}T_s(H)=s^2d(H).
\]
Among dephased Hadamard matrices of type~\textup{I}, $H$ is isolated if $d(H)=0$. At order $4$ all such matrices sufficiently close to the dephased scalar locus have commuting entries. In particular this holds near $F_2\otimes F_2$. The neighborhoods can be chosen independently of the coefficient algebra.
\end{thm}
\begin{proof}
By Theorem~\ref{defect-linear} we have $T_s(H)=D(H)\otimes_{\mathbb R}M_s(\mathbb C)_{sa}$. The second factor has real dimension $s^2$, giving the formula. The same theorem gives uniform isolation when $d(H)=0$.

At order $4$ every dephased scalar matrix is a permutation of some $F(q)$. For $q\ne\pm1$ use Proposition~\ref{four-near}. At $q=\pm1$ we obtain $K$ up to permutations and can apply Theorem~\ref{walsh-near}. In either case the radius is independent of $A$. Cover the compact scalar locus by finitely many balls of half these radii. The minimum of the half radii then works for the entire locus.
\end{proof}

There is a distinction here between choosing one scalar curve and having commuting entries. The choice of curve can vary from point to point in the spectrum of the coefficient algebra.

\section{Constant commutators and Fourier deformations}\label{relations}

Let us now ask when the 2 quotient vectors span the same line.

\begin{defn}
A Hadamard matrix of type~\textup{II} is a matrix of unitaries satisfying the 4 orthogonality relations and
\[
 P(H)=Q(H),\qquad P(H^t)=Q(H^t).
\]
We write $G_H,G_{H^t}$ for the associated quantum groups.
\end{defn}

The common matrices are magic by Proposition~\ref{magic-sums}, so the preceding constructions of the models and their Hopf images apply. For a rectangular matrix $B$ of unitaries we put
\[
 c_{ij}^B(a)=B_{ia}^*B_{ja}B_{ia}B_{ja}^* .
\]
These are group commutators of the entries and their inverses. In particular $c_{ij}^B(a)=1$ if and only if $B_{ia}$ and $B_{ja}$ commute.

\begin{prop}\label{constant-commutators}
Let $H$ have unitary entries and satisfy the 4 orthogonality relations. Then $H$ is a Hadamard matrix of type~\textup{II} if and only if
\[
 c_{ij}^H(a)=c_{ij}^H(b),\qquad
 c_{ab}^{H^t}(i)=c_{ab}^{H^t}(j)
\]
for every $i,j,a,b$. The matrix is of type~\textup{III} precisely when these commutators are all $1$.
\end{prop}
\begin{proof}
Fix $i,j$ and write $z=z_{ij}$ and $w=w_{ij}$. For each pair $a,b$ we have
\[
 z_a z_b^*=w_a w_b^*
 \quad\Longleftrightarrow\quad
 w_a^*z_a=w_b^*z_b .
\]
The left side expresses equality of the corresponding entries of $P_{ij}$ and $Q_{ij}$. On the right we have $w_a^*z_a=c_{ij}^H(a)$. Thus $P_{ij}=Q_{ij}$ precisely when $z=wu$ for a single unitary $u$ independent of $a$. Repeating the argument for $H^t$ proves the first assertion. The second follows by requiring $u=1$ in both calculations.
\end{proof}

In type~\textup{II} a scalar column forces commutation in every column. A scalar row has the analogous effect on the rows. Thus every dephased Hadamard matrix of type~\textup{II} is of type~\textup{III}.

To see the freedom left by these equations, take a scalar Hadamard matrix $F$ and arbitrary unitaries $d_i$, and put
\[
 H_{ia}=d_i F_{ia}.
\]
The 4 orthogonality relations follow from those of $F$. The 2 quotient vectors for $H$ are the scalar row quotient multiplied on the right by $d_id_j^*$ and $d_j^*d_i$, respectively. For $H^t$ the vectors agree since the entries in each row of $H$ commute. Thus $H$ is a Hadamard matrix, even if some $d_i,d_j$ do not commute. This works in the real case with $F=F_2$ and 2 noncommuting symmetries.

The normal form at order $2$ in Proposition~\ref{two-normal} is unchanged. At order $3$ the table in the proof of Theorem~\ref{three-normal} gives the following test.

\begin{cor}\label{corner-test}
At order $3$ the Hadamard matrices of type~\textup{II} are given by the normal form of Theorem~\ref{three-normal} with the 2 additional relations
\[
 A_0 W A_0^*=B,\qquad A_0 B A_0^*=W .
\]
In particular $A_0$ conjugates $R=BW^*$ to $R^{-1}$.
\end{cor}
\begin{proof}
For a vector with first coordinate $1$, the first column of its projection gives back the vector after multiplication by $3$. Thus in the table we must equate the entries of the 2 columns for $k=1$, which also gives equality for all $k$. The last assertion follows by multiplication.
\end{proof}

These equations need not give $R=1$. Put $w=e^{2\pi i/3}$ and take $X,Z\in M_3(\mathbb C)$ with $XZ=wZX$, given by the backward shift and the diagonal $(1,w,w^2)$. Set
\[
 W=\mathrm{diag}(wI_3,w^2I_3),\quad B=W^*,\quad
 U_i=\mathrm{diag}(X^i,X^i),\quad V_a=\mathrm{diag}(Z^a,Z^{-a}).
\]
Then $R=W$. Exchanging the 2 summands by $A_0$ gives a Hadamard matrix with noncommuting $U_1,V_1$. Taking $A_0=1$ leaves all the quantum groups unchanged but destroys equality of the projections.

Let us now return to Di\c t\u a products. As in Section~\ref{fourier}, the 3 coefficient algebras commute with one another.

\begin{thm}\label{constant-product}
Let $H,K$ be Hadamard matrices of type~\textup{II} and $T$ an array of unitaries, with the $3$ coefficient algebras commuting pairwise. Then $L=H\otimes_T K$ is a Hadamard matrix of type~\textup{II} if and only if $c^T_{ij}(a)$ is independent of $a$ for all $i,j$ and $c^{T^t}_{ab}(i)$ is independent of $i$ for all $a,b$.
\end{thm}
\begin{proof}
The factorization in Theorem~\ref{deformation} gives the orthogonality relations. For the remaining conditions we have
\[
 c^L_{ia,jb}(k,c)=c^H_{ij}(k)c^K_{ab}(c)c^T_{ij}(c).
\]
Indeed we can collect the factors belonging to each of the 3 algebras without changing their order within that algebra. The first 2 terms are constant in $(k,c)$ by Proposition~\ref{constant-commutators}. Cancelling them gives the column condition on $T$. Applying the same argument to the transposed product gives the row condition.
\end{proof}

For $F_X,F_Y$ as in Section~\ref{fourier}, denote the generators of the parameter algebra by $t_{ia}$, and put
\[
 c_{ij}(a)=t_{ia}^{-1}t_{ja}t_{ia}t_{ja}^{-1},\qquad
 d_{ab}(i)=t_{ia}^{-1}t_{ib}t_{ia}t_{ib}^{-1}.
\]
The parameter algebra is therefore $C^*(\Gamma)$ for the group
\[
 \Gamma=\langle t_{ia}\mid c_{ij}(a)=c_{ij}(b),\ d_{ab}(i)=d_{ab}(j)\rangle .
\]
At level $q\geq2$ we add $t_{ia}^q=1$. To compute the Hopf image we will use a quotient of this presentation, obtained by setting all $c_{ij}(a),d_{ab}(i)$ equal to $1$. This gives the graph product of cyclic groups with edges joining cells on a common row or column. The vertex groups are infinite cyclic in the unrestricted case and of order $q$ at finite level.

\begin{lem}\label{finite-columns}
In this graph product the subgroups of exponent sum zero in the individual columns generate their free product. At level $q$ the exponent sums are taken modulo $q$.
\end{lem}
\begin{proof}
Expand a reduced word in the column subgroups into its nonzero powers of individual generators, once per occupied cell in each column factor. Every such factor occupies at least $2$ rows. Between successive appearances of the same cell there is an intervening different column with at least $2$ occupied rows, hence a syllable which does not commute with the cell. Thus no 2 syllables from the same vertex group can be brought together by interchanging commuting neighbors. The normal form theorem for graph products of Green \cite{green} gives the assertion.
\end{proof}

In particular the issue at level $2$ is whether the differences in a column remember their orientation. For $r\ne0$ of order $2$ define the folding homomorphism
\[
 \beta_r:*_{i\in X}Y\ \longrightarrow\ *_{i\in X/\langle r\rangle}Y,
 \qquad y^{(i)}\to y^{(i+\langle r\rangle)} .
\]
It identifies precisely the indicated copies at the level of the free product presentation.

\begin{thm}\label{torsion}
Suppose $|X|,|Y|\geq2$. For $L=F_X\otimes_T F_Y$ with universal parameters for type~\textup{II} we have $G_L=Y\wr_*X$. The same holds at level $q\geq2$ if $q>2$ or $X$ has an element of order greater than $2$. For $q=2$ and $X$ elementary abelian of exponent $2$, the kernel in Theorem~\ref{words} is
\[
 K=\bigcap_{r\ne0}\ker\beta_r .
\]
This intersection is nontrivial. All conclusions hold also for the graph product quotient. The column assertions follow by exchanging the groups.
\end{thm}
\begin{proof}
In the graph product the difference $d_{i,c}$ of Section~\ref{fourier} has exponent vector $e_i-e_{i-r}$ in column $c$, taken modulo $q$ at finite level. These vectors are nonzero and distinct for fixed $r\ne0$ unless $q=2$ and $2r=0$. In the nonexceptional cases we can choose $r$ giving distinct differences. Lemmas~\ref{free-test} and \ref{finite-columns} give the full free wreath product, hence also the same conclusion before taking the quotient.

In the exceptional case the graph product identifies exactly the differences indexed by $i,i+r$ for fixed $r\ne0$. Thus $\rho_r$ factors through $\beta_r$. On the folded free product the surviving differences are again distinct and nonzero, so the reduced word calculation proves injectivity there. Each folding kernel is stable under the $\alpha_s$. The representation at $0$ just adds the letters in $Y$, so its kernel contains every $\ker\beta_r$. This proves the intersection formula in the graph product.

Before passing to the graph product, $(t_{ic}t_{i-r,c})^2$ is independent of $c$ by the defining relations, since the parameters are involutions. Denote this square by $R$. We have
\[
 D_{i+r,r}=D_{i,r}^{-1}=D_{i,r}(I\otimes R^{-1}) .
\]
The last factor commutes with the translations on $Y$, so the 2 conjugated translations agree. Thus the intersection acts trivially in Theorem~\ref{words} and the graph product calculation gives the reverse inclusion.

Write $X=\mathbb Z_2^b$. For $b=1$ the folding identifies the 2 copies of $Y$. For $b\ge2$ choose $y\ne0$ and order the nonzero elements $a_1,\ldots,a_l$ of $X$. With $u_i=y^{(i)}$, put $h_i=u_0u_i^{-1}$ and form
\[
 g_1=h_{a_1},\qquad g_{j+1}=[g_j,h_{a_{j+1}}].
\]
Here the brackets in the group denote $[g,h]=ghg^{-1}h^{-1}$. Every folding kills one of the $h_{a_j}$, hence kills $g_l$. At each step the 2 syllables of the new copy in the commutator are separated by the nontrivial word $g_j^{-1}$, and the other terms belong to the old free product. By reduction $g_l\ne1$, as desired.
\end{proof}

For $|X|=2$ the folded quotient gives just $X\times Y$ acting by translations. For $|X|\geq4$ the quotient maps onto a free product of at least $2$ copies of $Y$ by choosing any one folding. Thus the resulting quantum group is proper and infinite.

For a circulant matrix $H_{ia}=a_{a-i}$, dephasing the first row is too restrictive. We can instead keep track of its diagonal entry by writing
\[
 X_j=a_j a_0^*,\qquad D=a_0,\qquad a_j=X_jD .
\]
Right multiplication by $D$ leaves $P$ fixed and conjugates $Q$ by $I_N\otimes D^*$, in either direction. At $D=1$ all the entries of a circulant Hadamard matrix commute. Indeed for each pair of rows there is a column in which one of the 2 entries is $1$, so the common commutator is $1$.

For a prime $p$ let $\mathcal C_p^{\,u}$ be the set of normalized sequences of phases giving scalar circulant Hadamard matrices, with $x_0=1$. Put $h_p=|\mathcal C_p^{\,u}|$. The ratios $z_j=x_{j+1}/x_j$ satisfy
\[
 \sum_j z_j z_{j+1}\ldots z_{j+k-1}=0\quad(1\leq k<p),
 \qquad \prod_j z_j=1 .
\]
Conversely a solution on the torus gives such a sequence by taking successive products. Haagerup \cite{cyclic} counts all complex cyclic $p$-roots with multiplicity, obtaining $\binom{2p-2}{p-1}$. In particular
\[
 h_p\leq \binom{2p-2}{p-1}.
\]
The distinction between this bound and the actual number of points on the torus is relevant to the coefficient algebra.

\begin{thm}\label{circalg}
At prime order $p$, for circulant Hadamard matrices of type~\textup{II} with commuting normalized entries $X_j$, the universal coefficient algebra is
\[
 \bigoplus_{1\leq l\leq h_p/p} C^*(\mathbb Z_p*\mathbb Z).
\]
At $D=1$ it reduces to $\mathbb C^{h_p}$. The hypothesis on the normalized entries is automatic at orders $2,3$.
\end{thm}
\begin{proof}
The commuting normalized coefficients have joint spectrum in $\mathcal C_p^{\,u}$. Conversely the coordinate functions on this set give a scalar family. Before imposing equality of the projections, $D$ is an arbitrary unitary, since the common right multiplication preserves the 4 magic conditions. The starting algebra is therefore the unital free product $\mathbb C^{h_p}*C(\mathbb T)$.

For equality we must commute $D$ with the entries of the quotient projections of the normalized matrix in both directions. Two points $x,y$ give the same projections precisely when $x_j/y_j$ is a character. Indeed equality of the projections for rows $0,1$ implies that $x_j\bar x_{j-1}$ and $y_j\bar y_{j-1}$ differ by a constant phase. Iteration and the normalization prove necessity. Conversely a character contributes just a row and a column phase. Thus the algebra of the projection entries is the algebra of functions on the orbits of this free action of $\mathbb Z_p$. The orbit projections commute with $D$, and within each orbit we have a free unitary and a partition into $p$ projections. This gives one copy of $C^*(\mathbb Z_p*\mathbb Z)$ per orbit. At $D=1$ we retain the full algebra of functions on the normalized sequences.

For $p=2,3$ the normalized entries commute by Proposition~\ref{small-projective}, since every matrix of type~\textup{II} is of type~\textup{I}.
\end{proof}

In particular at order $3$ we can write $X_j=T^j W^{-j(j-1)/2}$, with $T^3=1$, $1+W+W^2=0$ and $TW=WT$. Indeed $X_2=W^{-1}X_1^2$ by taking $i=-1,a=1$, and $X_2X_1=W^{-1}$ by taking $i=a=1$. Conversely these formulas give scalar Fourier matrices up to phases and permutations at every spectral point. Equality of the projections says exactly $[D,W]=0$.

We write $\mathbb F_q$ for the field with $q$ elements and $\mathbb F_q^*$ for its multiplicative group. For $q$ prime we identify the additive group with $\mathbb Z_q$.

\begin{prop}
We have $h_2=2,h_3=6,h_5=20$. At order $5$ the $20$ points are
\[
 x_j=w^{aj^2+bj},\qquad a\in\mathbb F_5^*,\quad b\in\mathbb F_5,
\]
where $w=e^{2\pi i/5}$. The bound from the complex count at this order is $70$.
\end{prop}
\begin{proof}
At $2$ we get $(1,\pm i)$, and the formula at $3$ gives $6$. At order $5$ Haagerup's classification \cite{haa} says that the quotients of successive rows consist of a phase times all the fifth roots of unity. Their product is $1$ by circulancy, so the phase itself has fifth power $1$. Write $x_{j+1}/x_j=w^{d_j}$. Both $d_j$ and $d_j+d_{j+1}$ list the field by the comparisons at distances $1,2$. Translate and scale $d$ to begin with $0,1$. The $6$ possible endings are
\[
 234,\quad 243,\quad 324,\quad 342,\quad 423,\quad 432 .
\]
Only the first has distinct cyclic adjacent sums, by direct addition. Hence $d_j$ is affine with nonzero slope. Summation gives the stated list, and each sequence works since every nonzero difference of its exponent is a nonconstant affine function of $j$.
\end{proof}

There are already many noncommuting examples in the algebra of Theorem~\ref{circalg}. For any odd prime $p$ take $a\ne0(p)$, $w=e^{2\pi i/p}$ and
\[
 a_j=w^{aj^2}T^jD,\qquad T^p=1 .
\]
The choices for $T$ give a single character orbit. With $T$ diagonal with all $p$-th roots on the diagonal and $D$ the cyclic shift we generate $M_p(\mathbb C)$, since $D=a_0$ and $T=w^{-a}a_1D^*$. All entries have $p$-th power $1$, by multiplying the $p$ successive phases along the shift. Each of the models has cyclic group of order $p$, as the quotients are Fourier characters times constant factors.

At prime order we can dispense with the commutation hypothesis on the normalized entries in a particular case. Here the assumption concerns the original entries, before dividing by $a_0$.

\begin{prop}\label{prime-comm}
Let $H$ be a circulant Hadamard matrix of type~\textup{II} of prime order $p$. If the multiplicative commutators of the $a_j$ are central in $A_H$, the normalized entries $X_j$ commute.
\end{prop}
\begin{proof}
In an irreducible representation the commutation factors are scalars. By Proposition~\ref{constant-commutators} they depend only on the difference of the indices. Write
\[
 a_i a_j=\lambda_{j-i}a_j a_i .
\]
The $p$ terms $a_j^*a_{j+1}$ have sum zero. Under conjugation by each $a_i$ they have eigenvalues $\bar\lambda_{j-i}\lambda_{j+1-i}$. The lists of eigenvalues are the cyclic translates of a single list. If all translates were distinct, the terms would be linearly independent. Thus the list has a nonzero period, and by primality is constant. Since $\lambda_0=1$, we have $\lambda_j=\lambda_1^j$. Commuting $a_j a_0^*$ past $a_k a_0^*$ now gives the factor $\lambda_{k-j}\lambda_j\bar\lambda_k=1$. This holds in every irreducible representation.
\end{proof}

It would be interesting to know if the $X_j$ always commute at prime order in type~\textup{II}. The preceding proof uses that the commutators along each diagonal are scalar in an irreducible representation. The definition only gives their constancy along that diagonal. An affirmative answer would give the full universal algebra in Theorem~\ref{circalg}. Fixing $a_0=1$ in advance discards the free unitary and in particular all the shift examples above.

\section{Real matrices and circulant orders}\label{sign-rows}

Let $\mathcal R_N^{\mathrm{II}}(A)$ denote the real Hadamard matrices of type~\textup{II} of order $N$ over $A$. Write $\mathcal C_N^{\mathrm{II}}(A)$ for the circulant ones, with $H_{ij}=a_{j-i}$ for $i,j\in\mathbb Z_N$.

For a real matrix we have $w_{ij}=z_{ji}$, hence $Q=P^t$. For type~\textup{II} the magic unitaries associated to the rows and columns must therefore be symmetric. This leads to a simple form of the commutator equations.

\begin{prop}\label{common-squares}
Let $H$ be a matrix of symmetries with $HH^t=H^tH=NI_N$. It is a Hadamard matrix of type~\textup{II} precisely when there are unitaries $R_{ij},S_{ab}$ such that
\[
 (H_{ia}H_{ja})^2=R_{ij},\qquad (H_{ia}H_{ib})^2=S_{ab}
\]
for all $i,j,a,b$. Then $[R_{ij},S_{ab}]=0$ for all indices.
\end{prop}
\begin{proof}
The characterization follows from Proposition~\ref{constant-commutators} since all entries are self-adjoint. Conjugation by $H_{ia}$ takes $R_{ij}$ to $R_{ij}^{-1}$. Conjugation by $H_{ib}$ does the same, by independence of the column. Thus $H_{ia}H_{ib}$ commutes with $R_{ij}$, and so does its square $S_{ab}$.
\end{proof}

Already at order $2$, take 2 anticommuting symmetries $s,t$ and put
\[
 H=\begin{pmatrix}s&t\\ t&s\end{pmatrix}.
\]
The off-diagonal scalar products vanish by $st+ts=0$. The common squares for distinct rows and for distinct columns are $-1$. Thus we have a circulant Hadamard matrix of type~\textup{II} whose entries commute neither along the rows nor along the columns.

At the next order we can already exclude real entries over any coefficient algebra.

\begin{cor}
At order $3$ there is no real Hadamard matrix of type~\textup{II} over a $C^*$-algebra.
\end{cor}
\begin{proof}
Use Corollary~\ref{corner-test}. Here $A_0$ is a symmetry and conjugates $U_i,V_a$ to their inverses. Since their commutator $R^{ia}$ commutes with them, inverting both generators preserves the commutator. Thus $R=R^{-1}$, and $R^3=1$ gives $R=1$. Now $A_0$ commutes with $W$. Squaring $U_1WV_1A_0$ gives $W^2$, a contradiction.
\end{proof}

We first apply the common square test to the reflections of Proposition~\ref{reflection-model}. Recall that dephasing a scalar matrix amounts to multiplying rows and columns by phases so that the first row and column consist of $1$'s.

\begin{thm}\label{reflected}
Let $F$ be a scalar complex Hadamard matrix and put $H_{ia}=s(F_{ia})$. Then $H$ is a Hadamard matrix of type~\textup{II} if and only if the dephased form of $F$ is real. Equivalently, one can make $F$ real by multiplying its rows and columns by scalar phases.
\end{thm}
\begin{proof}
Put $u_{ij}(a)=F_{ia}\bar F_{ja}$. By the formula for the product of two symmetries,
\[
 (H_{ia}H_{ja})^2=\mathrm{diag}\big(u_{ij}(a)^2,\overline{u_{ij}(a)}^2\big).
\]
By Proposition~\ref{common-squares} the square $u_{ij}(a)^2$ is independent of $a$. Taking $j=1$ and comparing with $a=1$ shows that each entry of the dephased matrix
\[
 D(F)_{ia}=F_{ia}\bar F_{1a}\bar F_{i1}F_{11}
\]
has square $1$. Conversely, if $F_{ia}=\lambda_i\mu_a R_{ia}$ for phases $\lambda_i,\mu_a$ and signs $R_{ia}$, the squares of the scalar quotients are $(\lambda_i\bar\lambda_j)^2$ for rows and $(\mu_a\bar\mu_b)^2$ for columns. This gives both conditions of Proposition~\ref{common-squares}.
\end{proof}

For $z,t\in\mathbb T$, the equality $s(z)s(t)=s(t)s(z)$ holds exactly when $z=\pm t$. Thus the entries commute on every row and every column in this construction precisely when $F$ is a real Hadamard matrix multiplied by a single phase. Multiplying just the second row of $F_2$ by $i$ gives after reflection a Hadamard matrix with noncommuting entries in its columns.

We now leave the reflection construction. When all $R_{ij}$ are $1$, the entries commute within each column, and we can study the columns one at a time. We give the spectral argument for arbitrary finite spectra since we shall use it again for roots of unity.

When the entries in two columns have finite spectra, their joint spectral projections reduce orthogonality to a scalar condition. For a column $a$ with commuting entries of spectra in $D$, denote by $E_a(x)$ the product of the spectral projections of $a_j$ at $x_j$, for $x\in D^N$.

\begin{lem}\label{spectral}
Let $D\subset\mathbb T$ be finite, and let $a,b\in A^N$ be two columns of unitaries with spectra in $D$, the entries commuting within each column. Write $E_a(x)$ and $E_b(y)$ for their joint spectral projections at $x,y\in D^N$. Then $\sum_j a_j b_j^*=0$ holds if and only if
\[
 E_a(x)E_b(y)=0
\]
whenever $\sum_j x_j\bar y_j\ne0$.
\end{lem}
\begin{proof}
Multiply the orthogonality relation on the left by $E_a(x)$ and on the right by $E_b(y)$. The resulting product equals
\[
 E_a(x)\Big(\sum_j a_j b_j^*\Big)E_b(y)
 =\Big(\sum_j x_j\bar y_j\Big) E_a(x)E_b(y).
\]
Conversely, summing this identity over $x,y$ recovers the original scalar product. Each family of joint spectral projections sums to $1$.
\end{proof}

In the real case the joint spectral points are sign vectors. For a column $i$ we have
\[
 E_i(x)=\prod_{j=1}^N\frac{1+x_jH_{ji}}2,\qquad
 H_{ji}=\sum_{x\in\{-1,1\}^N}x_j E_i(x).
\]
The preceding lemma says that for two different columns we have $E_i(x)E_k(y)=0$ unless $\langle x,y\rangle=0$.

The orthogonality graph of sign vectors has no edges in odd length. For $N=2(4)$ it is bipartite, with the parity of the number of minus signs giving a coloring, as in Godsil and Newman \cite{god}. The spectral projections let us use the same parity for columns over $A$.

\begin{thm}
For orthogonal columns of length $N$ consisting of commuting self-adjoint unitaries within each column, $2$ columns require $2\mid N$, and $3$ columns require $4\mid N$.
\end{thm}
\begin{proof}
Write $E_i(x)$ for the spectral projections of column $i$. If $N$ is odd, every scalar product of two sign vectors is an odd integer. For $i\ne k$ the spectral lemma gives $E_i(x)E_k(y)=0$ for all $x,y$. Summing gives $1=0$.

For $N$ even, put $s(x)=\prod_j x_j$ and let $C_i=\prod_j H_{ji}$. Two orthogonal sign vectors disagree in $N/2$ coordinates, so a nonzero product $E_i(x)E_k(y)$ requires $s(x)=(-1)^{N/2}s(y)$. We obtain
\[
 C_i=\sum_{x,y}s(x)E_i(x)E_k(y)
     =(-1)^{N/2}\sum_{x,y}s(y)E_i(x)E_k(y)=(-1)^{N/2}C_k .
\]
For $N=2(4)$, three columns would therefore give $C_1=-C_2=C_3=-C_1$, which is impossible for a unitary.
\end{proof}

Thus $3$ columns already imply $4\mid N$ when $R_{ij}=1$ throughout. For $4\mid N$ the same argument gives a common column product. It is central in the algebra generated by the entries, because it belongs to every column algebra and commutes with that column. If all $S_{ab}=1$ as well, the rows give a second central symmetry in the same way.

Every scalar real Hadamard matrix gives one over $A$ by replacing its signs by $\pm1_A$. Thus existence over every $A$ is equivalent to existence over $\mathbb C$. Can the choice of a particular $A$ give more orders?

For a general matrix the column algebras can be different. The next lemma allows us to choose orthogonal sign vectors from their joint spectra. The point is to make $N$ choices at once. Picking a point in the spectrum of the first column, and then points compatible with it in the other columns, need not give pairwise compatibility. When there are only two choices in each column, one state on $A$ suffices for all the choices.

\begin{lem}\label{select}
Let $H$ be an order $N$ matrix of symmetries with $H^tH=NI_N$ and commuting entries in each column. If each column has at most $2$ nonzero joint spectral projections, then there exists a scalar real Hadamard matrix of order $N$ whose $i$-th column belongs to the joint spectrum of column $i$ of $H$.
\end{lem}
\begin{proof}
Each column has either the single projection $1$ or a pair $p,1-p$. Choose a state $\varphi$ on $A$ such that $\varphi(p)\ne 1/2$ for all these pairs. To see that this is possible, for each pair choose a state taking the value $1$ on $p$. In the simplex of convex combinations of these states each equation $\varphi(p)=1/2$ cuts out a proper affine hyperplane or the empty set. Their finite union cannot cover the simplex. If there are no pairs, any state will do.

In each column $i$, choose the sign vector $x_i$ whose spectral projection $e_i$ satisfies $\varphi(e_i)>1/2$. For $i\ne j$ we have
\[
 \varphi(e_i)+\varphi(e_j)>1.
\]
Consequently $e_ie_j\ne0$, since orthogonal projections have sum at most $1$. The spectral projection lemma now gives $\langle x_i,x_j\rangle=0$. These $N$ sign vectors are the columns of the required matrix.
\end{proof}

The choice between $p$ and $1-p$ can also be viewed as a Boolean variable. Each incompatible pair of sign vectors forbids one pair of choices, giving a clause with at most $2$ literals. In this form the argument is related to the operator version of $2$-SAT studied by Atserias, Kolaitis and Severini \cite{aks}.

In $M_2(\mathbb C)$ any family of commuting symmetries has at most $2$ joint spectral points. Hence Lemma~\ref{select} applies, after transposition if necessary, as soon as one of the 2 families $R,S$ consists of identities. We first deal with the opposite situation when some common square is nonscalar.

\begin{lem}\label{two-eigenvalues}
Let $H$ be a real Hadamard matrix of type~\textup{II} over $M_2(\mathbb C)$. If some $R_{ij}$ or $S_{ab}$ is nonscalar, there exists a scalar real Hadamard matrix of the same order.
\end{lem}
\begin{proof}
By transposition assume that $R_{ij}$ is nonscalar. For any pair $k,l$ with $R_{kl}$ nonscalar, the products $H_{ka}H_{la}$ are constant up to sign as $a$ varies. Indeed neither factor can be scalar, so both have determinant $-1$. The product lies in $SU_2$, commutes with its square and is diagonal in the eigenbasis of that square. The choice of a square root for one eigenvalue determines the other by the determinant condition.

If some $k$ has both $R_{ik}$ and $R_{jk}$ scalar, they are signs, since conjugation by either factor inverts a common square. Thus $H_{ka}$ commutes or anticommutes with each of $H_{ia},H_{ja}$. In either case it commutes with $(H_{ia}H_{ja})^2=R_{ij}$. All entries of row $k$ therefore belong to the same diagonal algebra. Hence $S_{ab}=1$ for all $a,b$, and Lemma~\ref{select} applies to $H^t$.

Otherwise for every $k$ at least one of $R_{ik},R_{jk}$ is nonscalar. In the second case we use $H_{ka}H_{ia}=(H_{ka}H_{ja})(H_{ja}H_{ia})$. Thus in all cases
\[
 H_{ka}H_{ia}=\varepsilon_{ka}V_k,\qquad \varepsilon_{ka}\in\{-1,1\},
\]
for unitaries $V_k$ independent of $a$. Multiplying column $a$ on the right by $H_{ia}$ and row $k$ on the left by $V_k^*$ preserves row orthogonality and gives the required sign matrix.
\end{proof}

The remaining case involves the 3 Pauli matrices. A nonscalar symmetry in $M_2(\mathbb C)$ is of the form
\[
 X(v)=\begin{pmatrix}z&x-iy\\ x+iy&-z\end{pmatrix},
 \qquad v=(x,y,z)\in S^2.
\]
The product formula $X(v)X(w)=\langle v,w\rangle I+iX(v\times w)$, with $X$ extended linearly over $\mathbb R$, identifies commutation with parallelism and anticommutation with orthogonality.

\begin{thm}\label{two-by-two}
Suppose $A$ admits a unital representation of dimension $1$ or $2$. Then $M_N(A)$ contains a real Hadamard matrix of type~\textup{II} if and only if $M_N(\mathbb C)$ does. In particular, over $M_2(\mathbb C)$ the orders for type~\textup{II} are exactly the scalar real Hadamard orders.
\end{thm}
\begin{proof}
Scalar signs always give a solution. Conversely apply the given representation to a real Hadamard matrix over $A$. Dimension $1$ settles the question immediately. In dimension $2$, by Lemmas~\ref{select} and \ref{two-eigenvalues} we may assume that all $R_{ij},S_{ab}$ are signs and that each family contains a minus sign.
Choose $i,j$ with $R_{ij}=-1$. In every column these 2 rows give anticommuting symmetries. A row $k$ with $R_{ik}=R_{jk}=1$ would then consist of scalars, contradicting the occurrence of $-1$ among the $S_{ab}$. Every entry therefore anticommutes with some entry of its column, and all entries are nonscalar.

Partition the rows by $i\sim j$ when $R_{ij}=1$. Indeed these are exactly the pairs having parallel vectors in any one column. Partition the columns in the same way using $S_{ab}$. Distinct classes correspond to orthogonal directions, so each partition has $2$ or $3$ classes. Writing $\alpha(i),\beta(a)$ for the classes, we have
\[
 H_{ia}=\varepsilon_{ia}X_{\alpha(i),\beta(a)},\qquad
 \varepsilon_{ia}\in\{-1,1\},
\]
where $X_{uv}$ is one representative of each block. All entries in a block agree up to sign by moving first within a column and then within a row.

Rows of the same class already give orthogonal sign rows. For rows in distinct classes $u,v$ the equation is
\[
 \sum_b m_b X_{ub}X_{vb}=0,\qquad
 m_b=\sum_{\beta(a)=b}\varepsilon_{ia}\varepsilon_{ja}.
\]
If either partition has $3$ classes we may assume by transposition that the rows do. Let $w$ be the third row class. Then $X_{ub}X_{vb}=\pm iX_{wb}$ by the Pauli formula. The matrices $X_{wb}$ for distinct $b$ correspond to orthogonal directions. Thus all $m_b$ vanish and the sign matrix works.

There remain $2$ classes on each side. If $X_{11}X_{21}$ and $X_{12}X_{22}$ are linearly independent over $\mathbb R$, the same conclusion holds. Otherwise the 2 products are equal up to sign. Changing $X_{12}$ and all signs in its block by the same sign makes them equal. The equation now gives $m_1+m_2=0$ for every pair of rows in distinct classes. This completes the construction of a scalar real Hadamard matrix.
\end{proof}

If all the common squares are signs, we can remove them in any dimension by enlarging the coefficient algebra. We will need this observation for circulant matrices.

\begin{prop}\label{sign-removal}
Let $H$ be a real Hadamard matrix of type~\textup{II} over $A$ with all $R_{ij},S_{ab}$ scalar. There is a real Hadamard matrix of type~\textup{III} of the same size over $M_k(A)$ for some $k$.
\end{prop}
\begin{proof}
The scalars are signs. Choose symmetries $C_i,D_a$ in 2 finite matrix algebras with
\[
 C_iC_j=R_{ij}C_jC_i,\qquad D_aD_b=S_{ab}D_bD_a .
\]
For the first family take a separate copy of $M_2(\mathbb C)$ for each unordered pair with sign $-1$, assign the diagonal symmetry and the flip to its 2 endpoints and the identity to the other indices, and tensor over the pairs. Do the same for the second family. Then
\[
 K_{ia}=C_i\otimes H_{ia}\otimes D_a
\]
has commuting rows and columns, since each sign occurs twice. Row scalar products acquire the outside factors $C_iC_j$ and $1$, and column scalar products the factors $1$ and $D_aD_b$. Thus both Gram identities hold.
\end{proof}

A circulant matrix need not have scalar common squares. The cyclic symmetry allows us to pass to scalar squares in a representation of the algebra of even products.

\begin{thm}\label{circ-middle}
Let $H\in M_N(A)$ be a real circulant Hadamard matrix of type~\textup{II} over a $C^*$-algebra $A$. Then $M_N(M_k(\mathbb C))$ contains a real Hadamard matrix of type~\textup{III} for some $k$. In particular $N>2$ implies $4\mid N$.
\end{thm}
\begin{proof}
Write $H_{ia}=x_{a-i}$ with indices in $\mathbb Z_N$. For fixed $r$ the unitary
\[
 d_r=(x_{k+r}x_k)^2
\]
is independent of $k$. Every $x_j$ conjugates $d_r$ into $d_r^{-1}$, by taking $k=j$. Hence $d_r$ is central in $B=C^*(x_s x_t\mid s,t\in\mathbb Z_N)$. Take an irreducible representation $\pi$ of $B$ and write
\[
 \pi(d_r)=\lambda_r I,\qquad u_s=\pi(x_s x_0).
\]
Then $u_s^2=\lambda_s I$ and $(u_su_t^*)^2=\lambda_{s-t}I$. Consequently
\[
 u_su_t=\frac{\lambda_{s-t}\lambda_t}{\lambda_s}\,u_tu_s.
\]
The coefficient is a sign since $u_s^2$ is scalar. Thus all words in the $u_s$ reduce up to scalars to ordered products with exponents $0,1$. Since $x_sx_t=(x_sx_0)(x_tx_0)^*$, these products span $\pi(B)$. Irreducibility now gives a finite-dimensional representation.

Choose phases $\alpha_i$ with $\alpha_i^2=\lambda_i$ and put
\[
 V_{ia}=\alpha_i\bar\alpha_a u_{a-i},\qquad
 L_{ia}=\begin{pmatrix}0&V_{ia}\\V_{ia}^*&0\end{pmatrix}.
\]
For indices $s,t$ we have $u_su_t^*=\pi(x_sx_t)$ and $u_s^*u_t=\pi(x_0x_sx_tx_0)$. Thus the 2 diagonal blocks of every row or column scalar product for $L$ give the Gram identities of $H$, in the second block conjugated by $x_0$ before applying $\pi$, with the corresponding scalar phases.

The upper blocks of $(L_{ia}L_{ja})^2$ and $(L_{ia}L_{ib})^2$ are the scalars
\[
 \lambda_i\bar\lambda_j\lambda_{j-i},\qquad
 \bar\lambda_a\lambda_b\lambda_{a-b},
\]
respectively. Both are signs by the commutation formula above. The lower blocks are their inverses and hence equal to them. Proposition~\ref{sign-removal} applies to $L$, and the divisibility follows from the result on $3$ columns.
\end{proof}

The construction above can lose circulancy. We would like to keep the order of the entries on the circle, even at the cost of losing their operator algebra. For this purpose we go back to the products $u_j$ in the proof of Theorem~\ref{circ-middle}. The useful objects will be the successive quotients $u_{j+1}u_j^*$. We will replace each of these by a sign, and take successive products of the signs.

We first give the linear algebra behind the replacement. For a finite group $E$ of unitaries containing $iI$, suppose that each square and each commutator belongs to $\{I,-I\}$ and that the center is $\{I,iI,-I,-iI\}$. Write $[g]$ for the class modulo the center. The quotient $V$ is a vector space over $\mathbb F_2$, with nondegenerate alternating form $B$ given by
\[
 gh=(-1)^{B([g],[h])}hg .
\]
In fact bilinearity follows by commuting a product past a third element, and nondegeneracy is precisely the definition of the center.

Let $T$ preserve $B$. We can lift $T$ to an automorphism $\alpha$ of $E$ fixing every element whose class is fixed by $T$. Indeed, start a basis with a basis of $\ker(T-1)$. Choose representatives in $E$ of the basis vectors and their images, matching the squares by multiplication by $iI$, and keeping the same representatives on the fixed space. This gives the required automorphism fixing $iI$, since every element has a unique expression as a central element times an ordered product of the representatives with exponents $0,1$. All the commutations and squares in these expressions are preserved.

For a positive integer $k$ write $b(k)$ for the largest power of $2$ dividing $k$. We will need to distinguish the period of a vector from the period of its representative.

\begin{lem}\label{shift-sign}
Suppose that $w$ generates $V$ under $T$, and put
\[
 v_r=(1+T+\ldots+T^{r-1})w,\qquad
 l=\dim\ker\big((T-1)^{\dim V+1}\big).
\]
If $T^kv_r=v_r$, with $k,r\geq1$, and $[g]=v_r$, then $\alpha^k(g)=g$ except when $l$ is a power of $2$, $r$ is odd and $b(k)=l$. In this exceptional case $\alpha^k(g)=-g$. Moreover, when $l$ is a power of $2$ and $l\nmid r$, every such $k$ is divisible by $l$.
\end{lem}
\begin{proof}
On $F_k=\ker(T^k-1)$ the sign $\alpha^k(g)g^{-1}$ is a character of the additive group of classes, invariant under $T$. Thus it is trivial on $(T-1)F_k$. For odd $k$ it is trivial everywhere. Indeed the sum of the $k$ translates of a vector in $F_k$ is fixed by $T$, and the sign on the sum is the $k$-th power of the original sign.

Put $D=T-1$ and split $V=V_0\oplus V_1$ into the kernel and image of a sufficiently high power of $D$. This is an orthogonal splitting for $B$, since the adjoint of $D$ is $T^{-1}-1$. Thus $l=\dim V_0$ is even. On $V_1$ the map $D$ is invertible, also on $F_k\cap V_1$, so this part gives no sign. We may suppose $l>0$. Let $w_0$ be the component of $w$ in $V_0$. By cyclicity $w_0,Dw_0,\ldots,D^{l-1}w_0$ form a basis of $V_0$. In characteristic $2$ the root $1$ of $X^k-1$ has multiplicity $b(k)$. Thus $F_k\cap V_0=\ker D^{b(k)}$ and the component of $v_r$ starts with $D^{b(r)-1}w_0$, or vanishes if $b(r)>l$. It follows that $b(k)+b(r)-1\geq l$. If $l$ is a power of $2$ and $l\nmid r$, then $b(r)\leq l/2$, forcing $b(k)\geq l$ as claimed.

For $k,r$ both even we have $b(k)+b(r)-1>l$ by parity. On $V_0$ the component of $v_r$ then belongs to $D(\ker D^{b(k)})$. Indeed we can take out one factor $D$ and the remaining powers still vanish upon multiplication by $D^{b(k)}$. Thus the sign is $1$. For $r$ odd we have $b(k)\geq l$, and the sign is that of $w_0$ because $v_r$ and $w_0$ agree modulo $DV_0$ on this summand.

Take $[h]=w_0$ and form $a=\alpha^{k-1}(h)\ldots\alpha(h)h$. Its class is fixed by $T$, so that
\[
 a=\alpha(a)=\alpha^k(h)ah^{-1},\qquad
 \alpha^k(h)=aha^{-1}.
\]
The class of $a$ is $(1+T+\ldots+T^{k-1})w_0$. For $b(k)>l$ it is zero. For $b(k)=l$ it is $D^{l-1}w_0$. This last vector is nonzero and fixed by $T$, hence orthogonal to $DV_0$. It pairs to $1$ with $w_0$ by nondegeneracy. This gives exactly the minus sign in the statement.
\end{proof}

The minus sign occurs only at odd distances $r$. For $N=4,8,12,16,20$ the file \texttt{hadamard-checks.py} checks this calculation for all the symmetric sign lists $\epsilon$ with $\epsilon_0=\epsilon_1=1$ in the application below. To remove the sign we use Fourier analysis, allowing a change of sign after one turn.

\begin{lem}\label{shift-sequences}
Let $N=lm$ with $l,m$ even. Let $s_j\in\{-1,1\}$, $j\in\mathbb Z$, satisfy $s_{j+N}=\delta s_j$ with $\delta=\pm1$. For $0<r<N$ assume that
\[
 \begin{aligned}
 \sum_{j=0}^{N-1}s_{j+r}s_j&=0 &&\text{if }l\mid r,\\
 \sum_{t=0}^{m-1}(-1)^{rt}s_{a+lt+r}s_{a+lt}&=0 &&\text{if }l\nmid r,\quad 0\leq a<l.
 \end{aligned}
\]
Then $\sum_{j=0}^{N-1}s_{j+r}s_j=0$ for every $0<r<N$.
\end{lem}
\begin{proof}
Set $x_a(t)=s_{a+lt}$ and $X_a(z)=\sum_{t=0}^{m-1}x_a(t)z^t$ for $z^m=\delta$. Since $x_a(t+m)=\delta x_a(t)$ and $z^m=\delta$, we have
\[
 \sum_{h=0}^{m-1}x_a(t+h)z^h=z^{-t}X_a(z).
\]
Multiplying by $x_a(t)$ and summing over $a,t$, we obtain
\[
 \sum_{a=0}^{l-1}|X_a(z)|^2
 =\sum_{h=0}^{m-1} z^h\sum_{j=0}^{N-1}s_{j+lh}s_j=N .
\]
Indeed, by the first hypothesis only the term $h=0$ survives.

For $a\ne b$ use $r=b-a+lh$ in the second hypothesis. We can add $N$ to $r$ when needed, since this merely multiplies the sum by $\delta$. Multiplying by $z^h$ and summing over $h=0,\ldots,m-1$ gives
\[
 X_b(z)\overline{X_a((-1)^{b-a}z)}=0 .
\]
Here $-z$ belongs to the same set of roots because $m$ is even.

At any $z$ at most one even index and at most one odd index can give a nonzero value. If both occur, the same formula forces every value at $-z$ to vanish, contradicting the sum of squares there. Thus $X_b(z)\overline{X_a(z)}=0$ whenever $a\ne b$. Fourier inversion gives zero for the sums in the second hypothesis with the factor $(-1)^{rt}$ removed. Summing over $a$ proves the result.
\end{proof}

We can now return to the real circulant matrices. The reduction to scalar entries in the following result does not use the solution of the scalar circulant problem.

\begin{thm}\label{circ-signs}
Let $N>2$. If $M_N(A)$ contains a real circulant Hadamard matrix of type~\textup{II} for some $C^*$-algebra $A$, then $M_N(\mathbb C)$ contains a scalar real circulant Hadamard matrix.
\end{thm}
\begin{proof}
Use the irreducible representation in Theorem~\ref{circ-middle}, and extend $u_j,\lambda_j$ periodically to $\mathbb Z$. We have $u_0=1$ and
\[
 (u_{j+r}u_j^*)^2=\lambda_r I,\qquad
 \sum_{j=0}^{N-1}u_{j+r}u_j^*=0\qquad(0<r<N).
\]
The commutation signs in that proof give $\lambda_{s-t}^2=\lambda_s^2/\lambda_t^2$. Thus $\lambda_j^2=\lambda_1^{2j}$. In particular $\lambda_1^N=1$ since $\lambda_{N/2}=\lambda_{-N/2}=\lambda_{N/2}^{-1}$. Choose $\beta^2=\lambda_1$ and put
\[
 y_j=\beta^{-j}u_j,\qquad \epsilon_r=\beta^{-2r}\lambda_r .
\]
Now $y_{j+N}=\pm y_j$ with a fixed sign, all $\epsilon_r$ are signs and $(y_{j+r}y_j^*)^2=\epsilon_r I$. The zero sums are unchanged up to a common phase for each $r$.

The group $E$ generated by the $y_j$ and $iI$ is finite, by the commutations up to signs and the scalar squares. Its center consists of scalars by irreducibility, hence of the $4$ scalars above since every square is a sign. Put $p_j=[y_j]$ in $V$. The commutation signs are
\[
 (-1)^{B(p_j,p_k)}=\epsilon_{j-k}\epsilon_j\epsilon_k .
\]
Consequently the assignment $p_j\to p_{j+1}+p_1$ preserves all pairings, by expanding the 4 terms. Its images span $V$, since $p_0=0$ and the indices are cyclic. It therefore preserves all linear relations, by pairing with the images and using nondegeneracy. We obtain a symplectic map $T$, and with $w=p_1$ we have
\[
 p_{j+1}+p_j=T^jw,\qquad p_r=(1+T+\ldots+T^{r-1})w\quad(r>0).
\]
In particular $w$ is cyclic. Representatives of distinct classes are linearly independent as matrices, since under conjugation by $E$ they belong to distinct characters by nondegeneracy of $B$.

Choose the lift $\alpha$ as above. The successive quotients $y_{j+1}y_j^*$ and $\alpha^j(y_1)$ have the same class and the same square. Their ratio is a sign. We can therefore define signs $s_j$ on $\mathbb Z$ by $s_0=1$ and
\[
 y_{j+1}y_j^*=s_{j+1}s_j\alpha^j(y_1).
\]
Put $g_r=\alpha^{r-1}(y_1)\ldots\alpha(y_1)y_1$. Multiplication in this order gives
\[
 y_{j+r}y_j^*=s_{j+r}s_j\alpha^j(g_r),\qquad [g_r]=p_r .
\]
At $r=N$ both the left side and $g_N$ are scalar, so $s_{j+N}=\delta s_j$ for a fixed sign $\delta$.

Fix $0<r<N$. In the zero sum over $j$ we can group the terms according to $T^jp_r$. Each group sums to zero by linear independence. If $l$ in Lemma~\ref{shift-sign} is zero or is not a power of $2$, equal classes give identical representatives $\alpha^j(g_r)$, so we obtain $\sum_j s_{j+r}s_j=0$. The same conclusion holds for all even $r$.

It remains to treat the case where $l$ is a power of $2$. It is even, and $p_N=0$ gives $b(N)>l$ by the basis calculation in Lemma~\ref{shift-sign}. Thus $N=lm$ with $m$ even. When $l\nmid r$, equal classes occur only within a residue class $j=a+lt$. Within each group of equal classes the representatives at $t,t'$ differ by the sign
\[
 (-1)^{r(t-t')},
\]
since $b(l|t-t'|)=l$ exactly when $t-t'$ is odd, for $t\ne t'$. Cancelling the common matrix in each group and adding within the residue class gives the second hypothesis of Lemma~\ref{shift-sequences}. The first holds since all multiples of $l$ are even. This proves the scalar zero sums in all cases.

Finally the sum at $r=1$ contains $N/2$ minus signs. The product of its terms is $\delta$, but $4\mid N$ by Theorem~\ref{circ-middle}, so $\delta=1$. Thus $(s_0,\ldots,s_{N-1})$ is the first row of a scalar real circulant Hadamard matrix.
\end{proof}

We can now prove Theorem~D from the Introduction. In the first assertion we fix the coefficient algebra, and in the second we impose circulancy.

\begin{thm}\label{circ-orders}
For every $N\geq1$ we have
\[
 \mathcal R_N^{\mathrm{II}}(M_2(\mathbb C))\ne\emptyset
 \quad\Longleftrightarrow\quad
 \mathcal R_N^{\mathrm{II}}(\mathbb C)\ne\emptyset .
\]
For the real circulant matrices of type~\textup{II} we have
\[
 \mathcal C_N^{\mathrm{II}}(A)\ne\emptyset\ \text{for some }A
 \quad\Longleftrightarrow\quad N\in\{1,2,4\}.
\]
All $3$ orders occur over $M_2(\mathbb C)$.
\end{thm}
\begin{proof}
The first equivalence follows from Theorem~\ref{two-by-two} applied to the identity representation of $M_2(\mathbb C)$. In the circulant case, for $N>2$, Theorem~\ref{circ-signs} gives a scalar sign sequence of the same length, so the scalar circulant theorem \cite{ryserproof} forces $N=4$.

The first rows $(1)$ and $(-1,1,1,1)$ work at orders $1,4$. At order $2$ take the first row $(s,t)$ with
\[
 s=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 t=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
Then $st=-ts$, giving the order $2$ example at the beginning of this section.
\end{proof}

It is worth comparing what happens at order $2$ with the last step of the proof. A sign sequence with $s_{j+2}=-s_j$ can have zero correlation at shift $1$. The parity argument ruling out this change of sign starts precisely at orders divisible by $4$. For general real Hadamard matrices of type~\textup{II} we do not know whether $N>2$ forces $4\mid N$ when the common squares are not scalar. In the circulant case it was the translation of a pair of entries through the whole first row that made the common squares central in the algebra of even products.

\section{Small orders and Butson matrices}\label{orders}

Let us now impose commutation along the rows and columns.

\begin{defn}
A Hadamard matrix of type~\textup{III} over $A$ is a matrix $H\in M_N(A)$ with unitary entries satisfying the 4 orthogonality relations and
\[
 H_{ia}H_{ja}=H_{ja}H_{ia},\qquad H_{ia}H_{ib}=H_{ib}H_{ia}
\]
for all indices. We write $\mathcal R_N(A)$ for the real Hadamard matrices of type~\textup{III} over $A$.
\end{defn}

These equations say precisely that the quotient vectors agree in both directions, since commuting with a unitary is equivalent to commuting with its inverse. In particular the projection and Hopf image calculations apply. In the real case all the common squares of Proposition~\ref{common-squares} are $1$. The result on $3$ columns in Section~\ref{sign-rows} therefore gives $4\mid N$ as soon as $N>2$. For dephased matrices of type~\textup{II} the extra commutations already follow from Proposition~\ref{constant-commutators}.

We begin with the small orders. Over the scalars the list from order $2$ through order $5$ is $F_2,F_3,F_4^q,F_5$, up to the usual equivalence, with the result at order $5$ due to Haagerup \cite{haa}. For the first 2 orders we can remove all noncommutativity.

\begin{prop}\label{orders-two-three}
At orders $2,3$ the entries of a Hadamard matrix of type~\textup{III} commute with one another.
\end{prop}
\begin{proof}
At order $2$ use Proposition~\ref{two-normal}. The first row and column give $[A_0,V]=[A_0,U]=0$, and we already have $UV=VU$.

At order $3$ use Theorem~\ref{three-normal}. The corner $A_0$ commutes with the $U_i,V_a$ and the members of each family commute with one another. Thus $A_0$ commutes with $R=U_1V_1U_1^*V_1^*$. By Corollary~\ref{corner-test} we have $A_0 R A_0^*=R^{-1}$. As $R^3=1$, we have $R=1$. Now $B=W$, $A_0$ commutes with $W$ and all coefficients commute.
\end{proof}

The last conclusion recovers the commutativity theorem of \cite{ncx}. On the 2 spectral projections of $W$, after removing the commuting phases, we get $F_3$ and $\bar F_3$. The row permutation exchanging these may depend on the spectral point. Indeed $F_3\oplus\bar F_3$ cannot be carried to a constant $F_3$ by common permutations and central phases. Dephasing after any common permutations gives 2 conjugate matrices, which would have to be real if they agreed.

At order $4$ we assume dephasing. The next argument uses spectral projections in a faithful Hilbert space representation. The projections can be taken in the von Neumann algebra generated by the entries. Commutation of the original entries can be checked there.

\begin{thm}\label{four-dephased}
At order $4$ every dephased Hadamard matrix of type~\textup{III} has commuting entries. In particular its fibers are the dephased scalar matrices obtained by permuting the last $3$ rows and columns of
\[
 \begin{pmatrix}1&1&1&1\\1&1&-1&-1\\1&-1&q&-q\\1&-1&-q&q\end{pmatrix},
 \qquad q\in\mathbb T .
\]
The conclusion holds without any restriction on the spectra.
\end{thm}
\begin{proof}
In the lower $3\times3$ square each row consists spectrally of $-1,z,-z$ in some order. Indeed 4 unit complex numbers summing to zero occur in opposite pairs, as is seen by taking their common midpoint in the 2 decompositions of the same sum. Write $p_{ia}$ for the spectral projection of $H_{ia}$ at $1$ and $r_{ia}$ for the event in row $i$ that position $a$ is $-1$ and both other entries are nonreal. Here $i,a=1,2,3$. For each $i$ the 6 projections $p_{ia},r_{ia}$ form a partition of unity. Put $D_{ia}=p_{ia}+r_{ia}$.

We claim that $r_{ia}\leq D_{ka}$ for every $k$. Take $k\ne i$ and $b\ne a$. On $r_{ia}$ row $i$ reads $(-1,z,-z)$ in the order $a,b,c$, and on $D_{kb}$ row $k$ reads $(t,-1,-t)$, including $t=-1$ on $p_{kb}$. Compressing the row scalar product from the left and right by these projections gives
\[
 r_{ia}(1-z)(1-t^*)D_{kb}=0 .
\]
The 2 factors on their respective spaces have zero kernel, as do their adjoints. Cancelling by injectivity on the left and dense range on the right gives $r_{ia}D_{kb}=0$. Summing over $b$ proves the claim.

Let $E_a$ be the join of the $r_{ia}$ over $i$. These joins are mutually orthogonal and $E_a\leq D_{ia}$ for each $i$. In fact
\[
 E_a=r_{ia}+(E_a-r_{ia}),\qquad E_a-r_{ia}\leq p_{ia}.
\]
The first summand reduces row $i$ and on the second the row is scalar. Thus every $E_a$ reduces the whole matrix.

On $E_a$ fix $b\ne a$. The entry $H_{ib}$ is $-1$ on the real part of row $i$ and has zero spectral mass at both real points on $r_{ia}$. Hence its spectral projection at $-1$ recovers $E_a-r_{ia}$. This determines $H_{ia}$, and the row sum determines the remaining entry. All rows are therefore obtained from the single commuting column $b$ on this summand. On $1-\sum_a E_a$ we have a real dephased matrix. There the $p_{ia}$ form a magic unitary of size $3$, whose entries commute. Indeed for entries $p,q$ in distinct rows and columns, let $s$ occupy the remaining row and column. Expanding a line sum gives $pq=ps$, and permuting these 3 entries and taking adjoints gives $pq=qp$. This completes the proof, including the fiber description by the same row calculation.
\end{proof}

Thus already at order $4$ the requirement of dephasing cuts out a much smaller class. To see this, let us compare it with the normalization in which the row sums and column sums are fixed.

The scalar matrix $K=J-2I_4$ has one minus sign in each row and column. In terms of projections it amounts to replacing each entry $p$ of the identity permutation by $1-2p$. Wang's definition of a quantum permutation \cite{wang} allows us to make the same replacement for a magic unitary.

\begin{thm}
In $M_4(A)$ the formula $H=J-2u$ gives a bijection between magic unitaries and real Hadamard matrices of type~\textup{III} with all row and column sums equal to $2\cdot1$. The entries of $u$ and $H$ generate the same $C^*$-algebra.
\end{thm}
\begin{proof}
In each row or column the projections of $u$ are mutually orthogonal and sum to $1$. Thus the entries $1-2u_{ij}$ are commuting symmetries there, with sum $2\cdot1$. For orthogonality observe that $H=Ku$, since $Ju=J$. Both $K/2$ and $u$ are unitaries. Hence $HH^*=H^*H=4I_4$, which gives all the orthogonality relations because the entries are self-adjoint.

Conversely, $u_{ij}=(1-H_{ij})/2$ are projections summing to $1$ in each row and column. Such projections are pairwise orthogonal, so $u$ is magic. The two formulas also give the assertion about the generated algebras.
\end{proof}

In particular the universal coefficient algebra for these fixed sums is $C(S_4^+)$. To see how a full matrix algebra arises, we construct an example over $M_4(\mathbb C)$. We use a variant of the quaternion construction in the proof of Theorem~\ref{perm-all}.

\begin{prop}
There is a magic unitary $u$ of order $4$ over $M_4(\mathbb C)$ with every entry of rank $1$ and with the entries generating $M_4(\mathbb C)$.
\end{prop}
\begin{proof}
Take the orthonormal basis $e=(1,\mathbf i,\mathbf j,\mathbf k)$ of the real quaternions. Put $v=(\mathbf i+\mathbf j+\mathbf k)/\sqrt{3}$ and complete $f_1=1,f_2=v$ to an orthonormal basis $f$. On the complexification of this real Hilbert space put
\[
 u_{ab}=P_{f_a e_b},
\]
where $P_z$ is the orthogonal projection on $\mathbb C z$. Multiplication by a unit quaternion on either side is orthogonal. Thus the vectors are an orthonormal basis on each row and each column.

An operator commuting with the first-row projections is diagonal in the basis $e$. For each $b$ the vector $v e_b$ has nonzero coordinates at all $3$ positions other than $b$. Commutation with $P_{v e_b}$ forces the diagonal entries at these positions to be equal. Varying $b$ makes the diagonal scalar. The generated algebra is therefore $M_4(\mathbb C)$ by the finite-dimensional double commutant theorem.
\end{proof}

The deformed Fourier product of Section~\ref{fourier} with $X=Y=\mathbb Z_2$ and parameter rows $(x,y)$ and $(z,t)$ has the form
\[
 \begin{pmatrix}x&y&x&y\\ x&-y&x&-y\\ z&t&-z&-t\\ z&-t&-z&t\end{pmatrix}.
\]
Each row contains 2 entries with central quotient, for instance the entries in columns $1$ and $3$. This property survives all row and column permutations and multiplication of rows or columns by central unitaries.

\begin{thm}
For the rank $1$ magic unitary in the preceding proposition, the Hadamard matrix $J-2u$ of type~\textup{III} is inequivalent to every deformed product of 2 copies of $F_2$ under row and column permutations and multiplication of rows or columns by central unitaries.
\end{thm}
\begin{proof}
For different columns $a,b$ of any row $i$, we have
\[
 H_{ia}H_{ib}^*=1-2(u_{ia}+u_{ib}).
\]
Here $u_{ia}+u_{ib}$ is a rank $2$ projection, so the resulting symmetry has both eigenvalues $1,-1$. It is therefore noncentral in the generated algebra $M_4(\mathbb C)$. Thus a permutation or a change of central phases cannot carry this matrix to the displayed Fourier product.
\end{proof}

For equivalence in the real case we allow permutations and multiplication of lines by central symmetries. We can decide the question of equivalence to $J-2u$ by looking at a scalar matrix. Write $tr$ for the normalized trace.

\begin{prop}\label{four-trace}
Let $H$ be a real Hadamard matrix of type~\textup{III} of size $4\times4$ generating $M_d(\mathbb C)$, and put $T=(tr(H_{ia}))$. Then $H$ is equivalent to $J-2u$ for a magic unitary $u$ if and only if
\[
 \max_{a,b\in\{-1,1\}^4}\langle Tb,a\rangle=8 .
\]
It suffices to test $4$ vectors $b$, up to sign, and to take the sum of the absolute values of the coordinates of $Tb$.
\end{prop}
\begin{proof}
The central symmetries are signs. Permutations preserve the prescribed line sums, so we need only change signs. For a column of signs $b$ put $Y_i=\sum_j H_{ij}b_j$. Since $H^tH=4I$ we have
\[
 \sum_i tr\big((Y_i-2a_iI)^2\big)=32-4\langle Tb,a\rangle .
\]
Thus the maximum is at most $8$, with equality precisely when $Hb=2a$ over the scalars times the identity. Then $H^ta=2b$, so changing the row signs by $a$ and the column signs by $b$ gives the required normalization. For fixed $b$ the best choice of $a$ gives $\sum_i|(Tb)_i|$.

The common row product is a central sign $R$ by the parity calculation in Section~\ref{sign-rows}. A normalized row has exactly one minus sign at each joint spectral point, hence product $-1$. Therefore we can restrict to $\prod_j b_j=-R$, leaving $4$ choices up to overall sign.
\end{proof}

In particular any example with all entries traceless lies outside this class. There are already continuously many such examples in a fixed matrix algebra. For a real angle $s$ put
\[
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 X_s=\begin{pmatrix}\cos s&\sin s\\ \sin s&-\cos s\end{pmatrix}.
\]
Use subscripts $1,2$ on operators to indicate tensor positions in $M_2(\mathbb C)\otimes M_2(\mathbb C)$.

\begin{prop}\label{four-family}
For $0<s\leq t<\pi/2$, the matrices
\[
 H(s,t)=\begin{pmatrix}
 Z_1&Z_1&Z_2&Z_2\\
 Z_1&Z_1&-Z_2&-Z_2\\
 (X_t)_2&-(X_t)_2&(X_s)_1&-(X_s)_1\\
 (X_t)_2&-(X_t)_2&-(X_s)_1&(X_s)_1
 \end{pmatrix}
\]
are pairwise inequivalent real Hadamard matrices of type~\textup{III} generating $M_4(\mathbb C)$. None is equivalent to a matrix with all line sums $2I$.
\end{prop}
\begin{proof}
The entries in each line commute, and between the upper and lower rows the terms cancel in pairs. Within either pair of rows the scalar product is $2I-2I=0$. This gives both Gram identities by finite dimensionality. In each tensor position $Z$ and $X_s$ or $X_t$ generate $M_2(\mathbb C)$, and every entry is traceless. Finally for entries $h,k$ the distinct values of $|tr(hk)|$ strictly between $0$ and $1$ are $\cos s,\cos t$. They determine the ordered parameters, also when they coincide. This test even allows simultaneous unitary conjugation.
\end{proof}

Thus the scalar matrix of traces detects the normalization, but it can lose an entire family of parameters. It would be interesting to classify the remaining matrices, even under the additional assumption that all the traces vanish.

At order $5$ we first impose a finite level. We will then see how to remove this assumption. Write $B(N,q)$ for the scalar Butson matrices, with entries in the group $\mathbb Z_q$ of $q$-th roots of unity, written multiplicatively. Over $A$ the level condition is $H_{ia}^q=1$. The spectral test of Lemma~\ref{spectral} works even when the column algebras do not commute with one another.

\begin{prop}
Suppose two orthogonal columns of length $N$ consist of unitaries commuting within each column, and $H_{ij}^q=1$ for some $q\geq2$. Then $N$ belongs to the additive semigroup generated by the prime divisors of $q$.
\end{prop}
\begin{proof}
Some product $E_1(x)E_2(y)$ is nonzero, since their sum is $1$. Thus $\sum_j x_j\bar y_j=0$ is a vanishing sum of $N$ elements of $\mathbb Z_q$. The result follows from the weight theorem of Lam and Leung \cite{ll}.
\end{proof}

For example, at a prime power level $q=p^r$ the test requires $p\mid N$. At the shortest possible length it says considerably more. We write $\mathbb F_p$ for the field of exponents.

\begin{lem}\label{prime-alphabet}
Let $H\in M_p(A)$ be a dephased Hadamard matrix of type~\textup{III} at level $p^r$, with $p$ prime and $r\geq1$. Then $H_{ia}^p=1$ for all $i,a$. At each joint spectral point of a row other than row $0$, its entries are the $p$ distinct $p$-th roots. The same holds for columns.
\end{lem}
\begin{proof}
Let $\xi$ be a primitive $p^r$-th root. The row at a spectral point gives a sum of $p$ powers of $\xi$ equal to zero, containing $1$. The polynomial of exponents, of degree less than $p^r$, is divisible in $\mathbb Z[x]$ by
\[
 1+x^{p^{r-1}}+\ldots+x^{(p-1)p^{r-1}} .
\]
The quotient has degree less than $p^{r-1}$, so the translates of its coefficients do not overlap. They are positive or zero, sum to $1$ in the quotient, and the constant coefficient is present. Thus the quotient is $1$. The joint spectral decomposition gives the assertion.
\end{proof}

With $w=e^{2\pi i/p}$ we can therefore label a nonconstant row by a permutation $\sigma$ of $\mathbb F_p$ fixing $0$, the corresponding spectral value being $(w^{\sigma(a)})_a$. We put an edge between $\sigma,\tau$ if $\sigma-\tau$ is a permutation. By the lemma and orthogonality, spectral projections from distinct rows have zero product off the edges. This is a finite graph version of the problem even when $A$ has no finite dimensional representations.

\begin{thm}\label{five-level}
Let $H\in M_5(A)$ be a dephased Hadamard matrix of type~\textup{III} at level $5^r$, $r\ge1$. Its entries commute. The universal coefficient algebra with these conditions is $\mathbb C^{144}$, with points
\[
 H_{ia}=w^{\rho(i)\sigma(a)},\qquad w=e^{2\pi i/5},
\]
where $\rho,\sigma$ permute $\mathbb F_5$ fixing $0$. The only redundancy is $(\rho,\sigma)\to(t\rho,t^{-1}\sigma)$ for $t\in\mathbb F_5^*$.
\end{thm}
\begin{proof}
We first check the edges. Put $f=\tau\sigma^{-1}$. Both $f$ and $f-id$ must permute the field. In particular $f$ acts without fixed points on $\{1,2,3,4\}$. There are 3 double transpositions and 6 cycles of length $4$. The following list gives $f(1),\ldots,f(4)$, with a repeated difference in the excluded cases recorded by its 2 positions.
\[
\begin{array}{c|ccccccccc}
 f&2143&3412&4321&2341&2413&3421&3142&4312&4123\\ \hline
 &1,3&1,2&- &1,2&-&1,2&-&1,4&2,3
\end{array}
\]
Thus precisely $f(x)=tx$, $t=2,3,4$, work. The graph is the disjoint union of $6$ complete graphs of order $4$.

For one component $C$, sum the spectral projections labeled by its vertices in row $i$, obtaining $e_{iC}$. For distinct rows $i,j\ne0$ the test gives $e_{iC}(1-e_{jC})=0$. Interchanging the rows gives equality of the 2 projections. Thus we have a common projection $e_C$ belonging to every nonconstant row algebra, hence central.

Choose $\sigma\in C$ and $b$ with $\sigma(b)=1$. On this summand the whole array is recovered from column $b$ by
\[
 H_{ia}e_C=H_{ib}^{\sigma(a)}e_C .
\]
The entries commute since the column does. At a point of the resulting commutative algebra the row multipliers are distinct by orthogonality. This proves the formula. Conversely all the indicated matrices are Fourier matrices up to permutations. Equality of 2 formulas forces the indicated rescaling by fixing one nonzero row and then one nonzero column. This gives $(4!)^2/4=144$ points, separated by the entries.
\end{proof}

The count and the graph can be checked in \texttt{hadamard-checks.py}. The finite algebra is independent of $r$. In particular $H$ itself can be written as a sum of at most $144$ scalar matrices multiplied by orthogonal projections. Their row permutations need not be the same. This affects the quantum group even when all the scalar matrices are equivalent. Write $A_5$ for the alternating group on the $5$ indices.

\begin{prop}\label{five-groups}
For the Hadamard matrix $H$ of type~\textup{III} in Theorem~\ref{five-level}, $G_H,G_{H^t}$ are each $\mathbb Z_5$ acting by translations up to conjugacy, or $A_5$. All $4$ pairs occur. Both groups are $A_5$ for the universal matrix.
\end{prop}
\begin{proof}
Column permutations conjugate the model in its range. Row permutations relabel the acting group. Thus a point contributes $\rho^{-1}\mathbb Z_5\rho$ to the row group and $\sigma^{-1}\mathbb Z_5\sigma$ to the column group. A direct sum of representations gives the subgroup generated by the individual images, by the defining minimality. Here all the groups are classical.

There are $6$ subgroups of order $5$ in $A_5$, obtained already with permutations fixing $0$ since one can compose with a translation. Any 2 distinct ones generate $A_5$. Indeed their group has at least $6$ Sylow $5$-subgroups by Sylow's theorem, so its order is at least $30$. Index $2$ is impossible since the $3$-cycles generate $A_5$. Taking 2 points and varying either permutation independently gives all the assertions.
\end{proof}

We now remove the level assumption at order $5$. The point is that having all the rows available gives more information about a pair of them than their mutual orthogonality. We first explain this for arbitrary spectra.

Represent $A$ faithfully on a Hilbert space. For a dephased Hadamard matrix of type~\textup{III}, let $X_i\subset\mathbb T^N$ be the joint spectrum of row $i$ and $E_i$ its spectral measure. All points have initial coordinate $1$, and for $i\ne0$ they are orthogonal to the constant vector.

\begin{lem}\label{third-row}
For distinct rows $i,j,k$ of a dephased Hadamard matrix of type~\textup{III} and each $x\in X_i$, there exist $y\in X_j,z\in X_k$ such that $x,y,z$ are pairwise orthogonal. More precisely, if $x\in X_i,y\in X_j$ are not orthogonal or have no common orthogonal vector in $X_k$, there are neighborhoods $U,V$ of $x,y$ with
\[
 E_i(U)E_j(V)=0 .
\]
No commutation between the spectral measures of different rows is assumed.
\end{lem}
\begin{proof}
First let $\lambda=\sum_a x_a\bar y_a\ne0$. For neighborhoods of radius $\epsilon$ in the maximum norm put $P=E_i(U)$, $Q=E_j(V)$ and $D=PQ$. Multiplying the row orthogonality relation on the left by $P$ and on the right by $Q$ gives $\sum_a H_{ia}D H_{ja}^*=0$. We subtract one factor at a time, using
\[
 H_{ia}D H_{ja}^*-x_a\bar y_aD
 =(H_{ia}-x_a)D H_{ja}^*+x_aD(H_{ja}^*-\bar y_a).
\]
Since $PD=DQ=D$, the spectral bounds $\|(H_{ia}-x_a)P\|,\|Q(H_{ja}^*-\bar y_a)\|\leq\epsilon$ give a bound of $\epsilon\|D\|$ for each term on the right. Summing gives $|\lambda|\|D\|\leq 2N\epsilon\|D\|$. Taking $2N\epsilon<|\lambda|$ proves the first case.

If there is no common orthogonal vector, each $z\in X_k$ fails one of the two orthogonality tests. By the first case we can choose a neighborhood of $z$ whose spectral projection is orthogonal to that of a neighborhood of $x$ or of $y$. Take a finite subcover of $X_k$, refine it to a Borel partition and intersect the finitely many neighborhoods on each of the other two sides. Inserting the partition of the identity from row $k$ between $E_i(U)$ and $E_j(V)$ proves the formula.

Finally if no $y$ worked for the given $x$, repeat the finite covering argument on $X_j$. This would give a neighborhood $U$ of $x$ with $E_i(U)=0$, contradicting the definition of the joint spectrum.
\end{proof}

At order $5$, including the constant row, we have now reached $4$ scalar rows. The missing row is forced up to phase.

\begin{thm}\label{five-all}
Every dephased Hadamard matrix of type~\textup{III} at order $5$ has commuting entries, without a level assumption. Its universal coefficient algebra is $\mathbb C^{144}$, and the conclusions of Proposition~\ref{five-groups} hold. The same assertions hold for dephased matrices of type~\textup{II}.
\end{thm}
\begin{proof}
Fix any spectral point $x$ of a nonconstant row. Applying Lemma~\ref{third-row} to this row and $2$ other nonconstant rows gives a scalar $4\times5$ matrix $R$ with rows $1,x,y,z$ of phases and $RR^*=5I_4$. The projection
\[
 I_5-\frac15R^*R
\]
has rank $1$ and all its diagonal entries are $1/5$. Thus its range is spanned by a unit vector all of whose coordinates have modulus $1/\sqrt5$. Taking the adjoint of this vector and multiplying by $\sqrt5$ and a phase completes $R$ to a dephased scalar Hadamard matrix.

By Haagerup's theorem \cite{haa} this matrix is equivalent to $F_5$. In dephasing, the line phases cancel, so every coordinate of $x$ is a fifth root of unity. As $x$ was arbitrary, functional calculus gives $H_{ia}^5=1$ throughout. Theorem~\ref{five-level} and Proposition~\ref{five-groups} now apply. For type~\textup{II} use Proposition~\ref{constant-commutators} and dephasing.
\end{proof}

At order $5$, Theorem~\ref{defect-linear} gave local isolation of the dephased scalar matrices in type~\textup{I}. For types~\textup{II} and~\textup{III} we now have a global classification. The completion in this proof is made for one spectral point at a time. We did not choose simultaneous spectral values of the $4$ nonconstant rows. Such a choice would already presume much of what we want to prove.

At order $7$ we return to level $7^r$. We have $19$ neighbors of the identity permutation, of which only $5$ are scalar multiples. This time a third row eliminates every extra edge.

\begin{lem}\label{seven-edges}
In the graph on permutations of $\mathbb F_7$ fixing $0$, with adjacency given by the difference being a permutation, the edges lying in triangles are precisely the pairs $\sigma,t\sigma$ with $t\ne0,1$.
\end{lem}
\begin{proof}
Compose on the right by $\sigma^{-1}$. We need the graph induced on the neighbors $f$ of the identity. Here is the full enumeration, writing the values at $1,\ldots,6$ as a word. The last column counts neighbors within this list for each individual word.
\[
\begin{array}{c|l|c}
 f(1)&f(1)\ldots f(6)&\text{degree}\\ \hline
 2&246135&4\\
 3&362514&4\\
 4&415263&4\\
 5&531642&4\\
 6&654321&4\\ \hline
 2&251643,\ 265314&0\\
 3&316524,\ 352164,\ 361542,\ 364215&0\\
 4&431625,\ 462531&0\\
 5&514632,\ 532614,\ 536241,\ 541362&0\\
 6&635142,\ 642513&0
\end{array}
\]
For the enumeration, at position $j$ take each unused $a\ne j$ for which $a-j$ has not occurred among the differences, modulo $7$. This gives the middle column. Compare each pair of words by subtracting their digits modulo $7$ and retaining the pair precisely when the $6$ differences are distinct and nonzero. The first $5$ words are $f(j)=tj$ and form a complete graph. These tests are also included in \texttt{hadamard-checks.py}.
\end{proof}

We may therefore use the argument at order $5$, with the triangle condition inserted before passing to the components.

\begin{thm}\label{seven-level}
At order $7$ and level $7^r$, $r\geq1$, every dephased Hadamard matrix of type~\textup{III} has commuting entries. Its universal coefficient algebra is $\mathbb C^{86400}$, with points
\[
 H_{ia}=w^{\rho(i)\sigma(a)},\qquad w=e^{2\pi i/7},
\]
where $\rho,\sigma$ are permutations of $\mathbb F_7$ fixing $0$. This holds also for dephased matrices of type~\textup{II}.
\end{thm}
\begin{proof}
Use Lemma~\ref{prime-alphabet} and write $P_{i,\sigma}$ for the spectral projections in row $i\ne0$. For distinct nonzero $i,j$ take $k\ne0,i,j$. In
\[
 P_{i,\sigma}P_{j,\tau}=\sum_\nu P_{i,\sigma}P_{k,\nu}P_{j,\tau}
\]
the two outer labels must already be adjacent for the left side to be nonzero. A nonzero term requires a common neighbor. Thus by Lemma~\ref{seven-edges} the product vanishes unless $\tau=t\sigma$ with $t\ne0,1$.

For each orbit of scalar multiplication the sum of its projections is now the same in every nonconstant row, by multiplying with the partition of unity of another row. It is central, and on this summand, choosing $b$ with $\sigma(b)=1$, we have $H_{ia}=H_{ib}^{\sigma(a)}$ as in Theorem~\ref{five-level}. Column $b$ commutes, giving the assertion. The count is $(6!)^2/6=86400$, with the same simultaneous rescaling as before. Dephasing again gives the assertion for type~\textup{II}.
\end{proof}

Let $\mathcal F_N$ be the finite set of distinct matrices obtained from $F_N$ by permutations of the rows and columns fixing the first row and column. We can now prove Theorem~E from the Introduction.

\begin{thm}\label{fourier-summands}
Let $H$ be a dephased Hadamard matrix of type~\textup{II} or~\textup{III} of order $N$ over $A$. Its entries commute for $N\leq5$. At $N=5$ without restriction on the level, and at $N=7$ with $H_{ia}^{7^r}=1$ for all $i,a$ and some $r\geq1$, we have
\[
 H=\sum_{D\in\mathcal F_N}D p_D,\qquad
 p_D=p_D^*=p_D^2,\qquad \sum_{D\in\mathcal F_N}p_D=1 .
\]
The projections $p_D\in A_H$ are mutually orthogonal and uniquely determined by $H$.
\end{thm}
\begin{proof}
Dephasing makes types~\textup{II} and~\textup{III} equivalent by Proposition~\ref{constant-commutators}. At order $1$ we have $H=(1)$. For orders $2,3$ use Proposition~\ref{orders-two-three}, and at order $4$ use Theorem~\ref{four-dephased}.

At orders $5,7$ under the stated hypotheses, Theorems~\ref{five-all} and~\ref{seven-level} give commutation and show that every joint spectral point belongs to $\mathcal F_N$. For $D\in\mathcal F_N$ put
\[
 p_D=\prod_{i,a}\left(\frac1N\sum_{k=0}^{N-1}(\bar D_{ia}H_{ia})^k\right).
\]
Indeed each factor selects the value $D_{ia}$ of $H_{ia}$, since $H_{ia}^N=1$. Their product selects exactly the point $D$, and vanishes if this point is absent. The joint spectral decomposition now gives the formula for $H$. In any such decomposition the same product recovers the summand projection, proving uniqueness.
\end{proof}

We do not know how far the argument extends to larger primes. The relevant issue is whether an edge survives the insertion of further rows. A nonzero product of several projections in a given order need not imply a nonzero product after deleting an intermediate projection. This is the difficulty with replacing the triangle test by a search for complete subgraphs.

We finish with the real circulant problem, where the level is $2$. Write $H_{ij}=a_{j-i}$ with indices in $\mathbb Z_N$, now written additively. The relevant scalar objects are the sign sequences with zero periodic autocorrelations,
\[
 \mathcal C_N=\left\{x\in\{-1,1\}^N\ \bigg|\ 
 \sum_{k\in\mathbb Z_N}x_k x_{k+t}=0\quad (t\ne 0)\right\}.
\]
Each such sequence gives a scalar circulant Hadamard matrix with first row $x$.

\begin{lem}
The real circulant Hadamard matrices of type~\textup{III} over $A$ are precisely the matrices
\[
 H_{ij}=\sum_{x\in\mathcal C_N} x_{j-i}p_x ,
\]
where the $p_x\in A$ are mutually orthogonal projections with sum $1$. These projections are uniquely determined and some of them may be zero.
\end{lem}
\begin{proof}
Every coefficient $a_k$ occurs in the first column, so the $a_k$ are commuting symmetries. Their joint spectral projections are
\[
 p_x=\prod_{k\in\mathbb Z_N}\frac{1+x_k a_k}{2},
 \qquad x\in\{-1,1\}^N.
\]
Multiplication of $\sum_k a_k a_{k+t}=0$ by $p_x$ gives $(\sum_k x_kx_{k+t})p_x=0$ for every $t\ne0$. Thus $p_x$ can be nonzero only for $x\in\mathcal C_N$. Conversely a partition of unity as in the statement gives a scalar circulant Hadamard matrix on each summand $p_x$. The product formula recovers the original projections.
\end{proof}

We can now apply the scalar classification to any nonzero summand.

\begin{thm}\label{circulant}
For any $C^*$-algebra $A$, there is a real circulant Hadamard matrix of type~\textup{III} in $M_N(A)$ if and only if $N=1$ or $N=4$.
\end{thm}
\begin{proof}
The projections in the lemma sum to $1$, so at least one of them is nonzero. Its sign sequence gives a scalar real circulant Hadamard matrix of order $N$, so the scalar circulant Hadamard theorem \cite{ryserproof} gives $N=1$ or $N=4$. Conversely, the first rows $(1)$ and $(-1,1,1,1)$ give examples at these orders, with each sign multiplied by $1_A$.
\end{proof}

At order $4$, summing the autocorrelations gives $(\sum_k x_k)^2=4$, so there is either one minus sign or one plus sign. All $8$ such sequences work. In particular, the universal coefficient algebra for the real circulant matrices of order $4$ is $\mathbb C^8$.

\section{Fourier matrices and mutually unbiased bases}

For type~\textup{III} the Di\c t\u a construction takes the following simple form.

\begin{prop}\label{line-product}
Let $H,K$ be Hadamard matrices of type~\textup{III} and $T$ a matrix of unitaries, with the $3$ coefficient algebras commuting pairwise. Then $L=H\otimes_T K$ is of type~\textup{III} if and only if the entries of $T$ commute on each row and each column. In this case
\[
 G_L\subset G_K\wr_*G_H,\qquad
 G_{L^t}\subset G_{H^t}\wr_*G_{K^t}
\]
with the usual exchange of indices for the transpose.
\end{prop}
\begin{proof}
The orthogonality relations follow from Theorem~\ref{deformation}. In the commutator formula of Theorem~\ref{constant-product}, the factors from $H,K$ are $1$. What remains is $c^T_{ij}(c)$, and for the transpose we obtain $c^{T^t}_{ab}(i)$. Setting all these terms equal to $1$ gives exactly the stated conditions. The inclusions follow from Theorem~\ref{wreath-theorem}.
\end{proof}

For Fourier factors $F_X,F_Y$ the universal parameter group is the graph product of Section~\ref{relations}, namely
\[
 \Gamma_{X,Y}=\langle t_{ia}\mid [t_{ia},t_{ja}]=[t_{ia},t_{ib}]=1\rangle .
\]
Thus Theorem~\ref{torsion} gives the full free wreath products in both directions for unrestricted orders of the parameters, and the precise folding rule at level $2$. With a trivial factor the result reduces to the ordinary Fourier matrix. For infinite cyclic vertex groups there is also an elementary proof of the freeness used in this calculation.

For each $c\in Y$ let $B_c$ be the subgroup of $\Gamma_{X,Y}$ consisting of the products $\prod_i t_{ic}^{n_i}$ with $\sum_i n_i=0$. Retraction onto one column identifies $B_c$ with the kernel of summation on $\mathbb Z^X$.

\begin{lem}\label{free-columns}
The subgroups $B_c$ of $\Gamma_{X,Y}$ generate their free product.
\end{lem}
\begin{proof}
Consider a word $b_1\ldots b_m$ with $1\ne b_k\in B_{c_k}$ and $c_k\ne c_{k+1}$. Let $n_k$ be the exponent vector of $b_k$. At least two coordinates of $n_k$ are nonzero. Choose $i_k$ successively with $n_k(i_k)\ne0$ and $i_k\ne i_{k-1}$ for $k>1$.

On a space with basis indexed by $0,\ldots,m$ assign to $t_{ic}$ the matrix
\[
 I+\sum_{k:(i_k,c_k)=(i,c)}E_{k-1,k}.
\]
Two consecutive matrix units in the chain have labels with different rows and different columns. Consequently the strictly upper triangular parts of any two matrices in a common row or column multiply to zero in both orders. The assignments define a group representation by invertible matrices.

Each $b_k$ now has image $I+\sum_{l:c_l=c_k}n_k(i_l)E_{l-1,l}$. To obtain an entry at $(0,m)$ in the product one has to take one step at every factor, giving
\[
 (b_1\ldots b_m)_{0m}=\prod_{k=1}^m n_k(i_k)\ne0
\]
in this representation. Thus the word is nontrivial. This proves the assertion for every reduced word.
\end{proof}

When one row and one column of $T$ consist of $1$'s, the constant commutators of Theorem~\ref{constant-product} are necessarily $1$. This normalization can change the Hopf image. The word calculation of Section~\ref{fourier} gives the exact answer when the inner group has order $2$, including the dependence on the outer group.

\begin{thm}\label{two-fiber}
Let $Y=\mathbb Z_2$ and take the universal dephased parameter array for type~\textup{III}, with $t_{i0}=t_{01}=1$. For $n=|X|\geq2$ we have
\[
 \Lambda/K=\mathbb Z^{n-1}\rtimes\mathbb Z_2 ,
\]
where the involution acts by inversion. With this array the row moments at $k\geq1$ are
\[
 \frac1n\sum_{l=0}^{[k/2]}\binom{k}{2l}n^{k-2l}
 \sum_{a_1+\ldots+a_n=l}\binom{l}{a_1,\ldots,a_n}^2 ,
\]
the inner sum running over integers $a_j\ge0$.
\end{thm}
\begin{proof}
There is just one free column, with independent commuting generators $t_i=t_{i1}$ for $i\ne0$. Denote the involutions in the free product by $s_i$. The matrices $\rho_r(s_i)$ exchange the 2 coordinates with weights $t_i t_{i-r}^{-1}$ and its inverse. A word in the kernel has even length. Write $b_i$ for the number of times $i$ occurs in odd places minus its number of occurrences in even places. The 2 weights of an even word are inverses and one is
\[
 \prod_i(t_i t_{i-r}^{-1})^{b_i}=\prod_i t_i^{b_i-b_{i+r}} .
\]
Vanishing of all exponents except possibly at $0$ implies vanishing there as well by their sum. Thus the test for every $r$ says $b$ is constant, hence zero since $\sum b_i=0$. This condition is translation invariant.

The elements $s_i s_0$, $i\ne0$, therefore generate a free abelian subgroup with basis given by these elements, and $s_0$ inverts each of them. This gives the claimed group. In Corollary~\ref{wordmom} choose the $2l$ nonidentity letters. In the other positions the copy can be chosen in $n$ ways. On the chosen positions the 2 lists of indices must have the same multiplicities, giving the squared multinomials.
\end{proof}

There is a finite arithmetic version in which the order of the outer group reappears in the answer. In the following statement $q$ refers to the parameters after dephasing.

\begin{prop}\label{mod-words}
For the matrix $L$ of type~\textup{III} in Theorem~\ref{two-fiber}, impose $t_i^q=1$ on the independent parameters. Write $E_q=\{b\in\mathbb Z_q^n:\sum_i b_i=0\}$. With $D_q$ the subgroup of constant vectors in $E_q$, we have the following formulas for the group and the Hopf image
\[
 \Lambda/K=(E_q/D_q)\rtimes\mathbb Z_2,\qquad
 \dim C(G_L)=\frac{2nq^{n-1}}{\gcd(n,q)},
\]
where the involution acts by inversion.
\end{prop}
\begin{proof}
The exponent comparison in the proof gives $b_i=b_{i+r}(q)$ for all $i,r$. The integer differences of multiplicities have sum zero and take every value in the integer lattice of sum zero, by using the words $s_i s_0$ and their inverses. Reduction of that lattice surjects onto $E_q$ since we can correct the sum of any lift at one position. Dividing by the constant vectors gives the answer for even words. The generator $s_0$ realizes inversion and has odd length. A constant vector $(c,\ldots,c)$ belongs to $E_q$ precisely when $nc=0$ in $\mathbb Z_q$. Thus $|E_q|=q^{n-1}$ and $|D_q|=\gcd(n,q)$, giving the dimension formula. In the moment formula the 2 lists of multiplicities may now differ by any vector whose reduction modulo $q$ is constant.
\end{proof}

For $n=3$ this gives dimension $6q^2$ when $3$ does not divide $q$ and $2q^2$ otherwise. At fixed $k$ the finite and infinite moment formulas agree as soon as $q>k$. Indeed $|b_i-b_j|\leq 2l\leq k$, so congruence then forces equality in the integers.

For $n=3$ the infinite version replaces a free group on $2$ generators in the even part by $\mathbb Z^2$. In particular, for $X=\mathbb Z_3$ and $Y=\mathbb Z_2$ every dephased array gives a proper subgroup of $Y\wr_*X$, since every choice of its commuting parameters is a specialization of the universal one. For $n=2$ both even parts are infinite cyclic. The next computation treats arbitrary operator parameters at that smallest size, where the group element hypothesis of Theorem~\ref{words} can be dropped.

For cyclic groups of orders $r,s$ write $\Gamma_{r,s}$ for $\Gamma_{\mathbb Z_r,\mathbb Z_s}$ and use the Fourier matrices $F_r,F_s$ with entries $w_r^{ij},w_s^{ab}$, where $w_n=e^{2\pi i/n}$.

For $r=s=2$ the two diagonal generators commute with both off-diagonal generators. Within either pair there is no relation. Thus $\Gamma_{2,2}=F_2\times F_2$, where $F_2$ here denotes the free group on $2$ generators. Taking $t_{00}=U$, $t_{11}=V$ and $t_{01}=t_{10}=1$ gives
\[
 H(U,V)=
 \begin{pmatrix}
 U&1&U&1\\ U&-1&U&-1\\
 1&V&-1&-V\\ 1&-V&-1&V
 \end{pmatrix}.
\]
In particular $A_{H(U,V)}=C^*(1,U,V)$ for any 2 unitaries $U,V\in A$.

\begin{prop}
Any $C^*$-algebra generated by $m\geq2$ unitaries is generated by the entries of a complex $m^2\times m^2$ Hadamard matrix of type~\textup{III}.
\end{prop}
\begin{proof}
Put the given generators on the diagonal of an $m\times m$ parameter matrix $T$ and put $1$ everywhere else. Every row and column has at most one entry different from $1$. Proposition~\ref{line-product} gives the required matrix with $r=s=m$.
\end{proof}

For example, take $UV=e^{2\pi i\theta}VU$ with $\theta$ irrational and $U,V$ the canonical generators of the rotation algebra $A_\theta$. The entries of $H(U,V)$ generate $A_\theta$, although $A_\theta$ has no unital representation into any $M_d(\mathbb C)$. Indeed, taking determinants in the commutation relation would give $e^{2\pi i d\theta}=1$. This gives an order $4$ example over an algebra which cannot be represented unitally in $M_d(C(X))$ for any $d$ and compact space $X$ with a point.

It is useful to distinguish the entries of $H$ from the entries of the projections $P_{ij}$. The passage from $H$ to a quotient of two rows already loses the freedom to multiply a column on the right by a common unitary. The passage from a column $z$ to $zz^*$ loses a further common right factor. For $H(U,V)$ we can compute the resulting algebra explicitly.

\begin{prop}
For the Hadamard matrix $H=H(U,V)$ of type~\textup{III}, the entries of the $P_{ij}(H)\in M_4(A)$ generate
\[
 C^*\big(1,(P_{ij}(H))_{ab}\mid 1\leq i,j,a,b\leq4\big)=C^*(1,UV,VU)
\]
as a $C^*$-subalgebra of $A$.
\end{prop}
\begin{proof}
Divide the rows into the pairs $\{1,2\}$ and $\{3,4\}$. Quotients of rows in the same pair are scalar sign vectors. For a row in the first pair and one in the second, their quotient vector is
\[
 (U,\varepsilon V^*,-U,-\varepsilon V^*)^t,\qquad \varepsilon\in\{-1,1\}.
\]
In reverse order the quotient is its entrywise adjoint. Hence the entries of all the projections belong to $C^*(1,UV,VU)$. Conversely $4(P_{13})_{12}=UV$ and $4(P_{31})_{12}=(VU)^*$, which proves the equality.
\end{proof}

For instance, take $V=U^*$. The projections are then scalar even when $U$ has full circle spectrum. For a freely chosen pair the two products can themselves fail to commute. This brings us to the Hopf image of the model.

For the Hopf image we can go further. Let $s_0,s_1$ denote the two canonical involutions in $\mathbb C[\mathbb Z_2*\mathbb Z_2]$ and set $t=s_0s_1$. Write $e_0,e_1$ for the point masses on the outer $\mathbb Z_2$. The rotation $t$ is inverted by interchanging $s_0,s_1$. This leads to a distinction between even and odd products of spectral values.

\begin{thm}\label{pair-hopf}
For the Hadamard matrix $H(U,V)$ of type~\textup{III} let $\Lambda$ be the spectrum of $UV^2U$, put $E=\Lambda\cup\bar\Lambda$, and let $D$ be the closed subgroup of $\mathbb T$ generated by $EE=\{xy\mid x,y\in E\}$. If $D$ is infinite then
\[
 G_{H(U,V)}=\mathbb Z_2\wr_*\mathbb Z_2.
\]
If $|D|=d<\infty$, the Hopf image is obtained from the free wreath product algebra by imposing the single relation
\[
 t^d=e_0+\eta e_1,\qquad \eta=\lambda^d\quad(\lambda\in\Lambda).
\]
The sign $\eta\in\{1,-1\}$ is independent of $\lambda$, and the resulting algebra has dimension $4d$.
\end{thm}
\begin{proof}
On the summand $e_0$ both involutions act as the flip. On $e_1$, the two diagonals of Section~\ref{fourier} are $\mathrm{diag}(U,V^*)$ and $\mathrm{diag}(U^*,V)$. Thus the involutions act as
\[
 S_0=\begin{pmatrix}0&UV\\ V^*U^*&0\end{pmatrix},
 \qquad S_1=\begin{pmatrix}0&U^*V^*\\ VU&0\end{pmatrix}.
\]
Their product is diagonal with first entry $UV^2U$ and second entry conjugate by a unitary to $(UV^2U)^{-1}$. Its spectrum is therefore $E$.

If $D$ has order $d$, all ratios of elements of $E$ belong to $D$, as do their squares. This proves the assertion about $\eta$ and gives the displayed relation in the model. It defines a Hopf quotient. Indeed,
\[
 \Delta(t)=te_0\otimes t+te_1\otimes t^{-1},
 \qquad \Delta(e_r)=\sum_{a+b=r}e_a\otimes e_b.
\]
Substitution in $\Delta(t^d)$ gives $\Delta(e_0+\eta e_1)$ since $\eta^2=1$. The counit respects the relation, and the antipode sends $t$ to $e_0t^{-1}+e_1t$, preserving it as well.

To see that these are all the relations, take an element of the Hopf ideal on representative functions. On the summand $e_r$ it can be written as
\[
 e_r\big(f_r(t)+g_r(t)s_0\big)
\]
for Laurent polynomials $f_r,g_r$, since $s_0ts_0=t^{-1}$. Apply the iterated coproduct followed by the model in each of $m$ tensor factors, restricting every factor to $e_1$. The result vanishes, since the model factors through the Hopf image. Only $r=m(2)$ contributes. By the coproduct formula, $t$ acts there as the tensor product of $S_0S_1$ and its inverse in alternation. Its spectrum is $E^m$, the set of products of $m$ members of $E$. This follows by representing the coefficient algebra faithfully on a Hilbert space and taking spatial tensor products of the normal operators.

In the tensor product of the coordinate bases this operator is diagonal in the matrix indices, while $s_0$ acts by a tensor product of off-diagonal flips with unitary coefficients. The latter has no fixed coordinate. Thus the diagonal part and the part involving $s_0$ vanish separately. Both $f_r$ and $g_r$ vanish on $E^m$ for every positive $m$ of parity $r$.

Since $E=E^{-1}$, the closure of the union of the even products is $D$, and the closure for the odd products is $\lambda D$ for any $\lambda\in E$. If $D$ is infinite, all four Laurent polynomials vanish identically. Otherwise reduce them on $e_r$ modulo $t^d-\eta^r$ to degrees less than $d$. Their vanishing on the $d$ points of the corresponding coset makes every coefficient zero. The same argument proves linear independence of the $4d$ spanning elements $e_rt^k s_0^a$, $0\leq k<d$, $r,a\in\{0,1\}$. This proves the result.
\end{proof}

For the canonical generators of $C^*(F_2)$ the scalar specializations $V=1$, $U\in\mathbb T$ already give the whole circle as spectrum. At the opposite extreme $V=U^*$ gives $d=1$, $\eta=1$ and the Klein group. For scalar $U,V$ the integer $d$, when finite, is the order of $(UV)^4$. Even a one-point spectrum can give the full free wreath product if this phase has infinite order.

There are 2 other places where the same commutation requirement can be read directly on the parameters. For a circulant, the first row contains every entry. Thus the normalized entries of Theorem~\ref{circalg} commute and $D$ must commute with them. Conversely every choice of $D$ commuting with the normalized entries works. At prime order the universal coefficient algebra is therefore
\[
 \mathbb C^{h_p}\otimes C(\mathbb T).
\]
Here the first factor records the normalized sequence and the second the value of its initial phase.

For a master matrix $H_{ia}=U_i^{n_a}$ as in Proposition~\ref{mastertest}, row commutation is automatic. To the spectral conditions of that proposition one has only to add
\[
 [U_i^{n_a},U_j^{n_a}]=0\qquad(i,j,a=0,\ldots,N-1).
\]
For consecutive exponents the column $a=1$ forces all the $U_i$ to commute. The universal algebra is then $C(S_{N-1})$, with the permutation acting on the nonconstant rows of $F_N$.

We next consider the construction from mutually unbiased bases of McNulty and Weigert \cite{mw}. Let $F$ be a scalar Hadamard matrix of order $n$. In $\mathbb C^d$ take orthonormal bases with unitary matrices $A_i,B_j$, where every $A_i$ is unbiased to every $B_j$. Thus $M_{ij}=\sqrt d A_i^*B_j$ has phase entries. Use a fixed orthogonal decomposition $\mathbb C^d=\bigoplus_{s=1}^l E_s$ such that each vector $B_j e_b$ lies in one summand $E_{\rho_j(b)}$. For a single summand we get the original formula with a row multiplier.

\begin{thm}\label{mw-op}
Let $T$ be an $n\times l$ array of unitaries commuting in each row and in each column. Then
\[
 H_{ia,jb}=F_{ij}(M_{ij})_{ab}T_{i,\rho_j(b)}
\]
is a Hadamard matrix of type~\textup{III}. The row group preserves the partition into the blocks with fixed $i$ if and only if all the $B_j$ agree up to phases and permutations of their vectors.
\end{thm}
\begin{proof}
Line commutation is immediate. Denote the projection onto $E_s$ by $e_s$. Summing over the columns of $B_j$ belonging to $E_s$ gives
\[
 \sum_{b:\rho_j(b)=s}(M_{ij})_{ab}\overline{(M_{kj})_{cb}}
 =d(A_i^* e_s A_k)_{ac}.
\]
This is independent of $j$, so the sum over $j$ kills distinct outer rows. For equal outer rows the parameters cancel and summing the projections gives the required scalar product. Reversing the order of adjunction gives the same conclusion by conjugating the scalar calculation. The other 2 relations follow as in Proposition~\ref{mastertest}.

The block partition is preserved precisely when its indicator matrix commutes with the magic unitary. Equivalently the sums $\sum_c P_{ia,kc}$ are independent of $a$. Indeed in each rectangular block the constant row sum then agrees with the column sums, since these are projections with the same total and each is dominated by the row sum. More explicitly each entry is dominated by the common row sum, and orthogonality down each column gives the domination for its sum. This relation passes to the Hopf image by the fixed vector argument of Proposition~\ref{moment-test}.

In the $(jb,j'b')$ position of this sum, the dependence on $a$ is through
\[
 (M_{ij})_{ab}\overline{(M_{ij'})_{ab'}}(B_j^*B_{j'})_{bb'} .
\]
Indeed summing over $c$ gives $d(B_j^*B_{j'})_{bb'}$ and the remaining factors are $1/n$, scalar phases and a product of unitaries independent of $a$. Whenever the last scalar is nonzero the first 2 factors have constant product precisely when the corresponding 2 columns are proportional. This says that any 2 vectors from the indicated bases are orthogonal or proportional, giving the criterion.
\end{proof}

Here is a concrete choice for which the partition is lost. Take $n=2$, $d=4$, $F=F_2$ and
\[
 A_0=A_1=(F_2\otimes F_2)/2,\qquad B_0=I_4,\qquad
 B_1=I_2\otimes\frac1{\sqrt2}\begin{pmatrix}1&i\\i&1\end{pmatrix}.
\]
The required unbiasedness follows from $|1\pm i|=\sqrt2$. The 2 coordinate planes in the first tensor index give the summands $E_s$. Taking $T$ diagonal in the sense $T_{00}=U,T_{11}=L,T_{01}=T_{10}=1$ gives arbitrary unitaries $U,L$ generating the coefficient algebra. The block system in the theorem disappears. This test concerns the displayed partition only. How can we exclude all nontrivial invariant partitions at once?

\section{Between Di\c t\u a and wildness}\label{between}

Recall that for the fundamental magic unitary $u$ of an associated group $G$ we have
\[
 c_k=\int_G(Tr\,u)^k=\dim Fix(u^{\otimes k}).
\]
For $G=S_N^+$ with $N\geq4$ the first moments are $1,2,5,14$. How soon can a proper subgroup be distinguished from $S_N^+$ by its moments?

For a Di\c t\u a product with both sizes greater than $1$, $c_2\geq3$. Indeed the 2 coordinates being equal, the outer coordinates being equal and the unrestricted pair give 3 independent invariant functions by the free wreath product bound. At the other extreme, the group $A_5$ obtained in Proposition~\ref{five-groups} gives
\[
 c_k=\frac{5^k+20\cdot2^k+15}{60}\qquad(k\geq1)
\]
by counting fixed points of the identity, $3$-cycles, double transpositions and $5$-cycles. This gives $1,2,5,16,63$ in the first $5$ degrees. Thus the first difference from wildness occurs at degree $4$.

Can we have $c_2=2$ and a proper, genuinely quantum group with noncommuting Hadamard entries? We construct such examples at every order $4^m$ with $m\geq2$. An alternating form will be detected on triples but will leave no extra invariant on pairs.

Let $V=\mathbb F_2^{2m}$ with a nondegenerate alternating bilinear form $B$, for instance
\[
 B((x,y),(a,b))=\langle x,b\rangle+\langle y,a\rangle,\qquad x,y,a,b\in\mathbb F_2^m .
\]
Write $f_v(x)=B(v,x)$ for $v\ne0$. The transvection $x\to x+f_v(x)v$ is a linear involution preserving $B$. We allow an independent choice of whether to add $v$ on each of the 2 parallel hyperplanes. The quantum version of these choices uses 2 projections which need not commute.

Fix $v\ne0$. Choose $t$ with $B(v,t)=1$ and write $V=\langle v,t\rangle\oplus W$ as an orthogonal sum. Identify $x=it+av+z$ with $(i,a,z)$, where $z\in W$. Let
\[
 T=\begin{pmatrix}1&U\\ L&1\end{pmatrix},\quad
 U=\begin{pmatrix}1&0\\0&e^{2\pi i\theta}\end{pmatrix},\quad
 L=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad \theta\notin\mathbb Q .
\]
The parameters depend on the 2 values of $f_v$ on the rows and on the columns.

\begin{lem}\label{one-direction}
The matrix
\[
 H^v_{xy}=(-1)^{B(x,y)} T_{f_v(x),f_v(y)}
\]
is a Hadamard matrix of type~\textup{III}. For either $H^v$ or its transpose the quantum group is the product of $\mathbb Z_2\wr_*\mathbb Z_2$ on $(i,a)$ and the translations of $W$ on $z$.
\end{lem}
\begin{proof}
In the plane write $y=jv+bt$. The sign there is $(-1)^{ij+ab}$ and the parameter is $T_{ib}$. Exchanging $b=0,1$ and multiplying rows by $(-1)^a$ gives the matrix $H(U,L)$ of Theorem~\ref{pair-hopf}. Since $UL^2U=U^2$ has an eigenvalue of infinite order, the group is the full free wreath product. For the transpose the parameters are exchanged and $LU^2L$ gives the same conclusion. Both are Hadamard matrices by Proposition~\ref{line-product}.

The other factor is the scalar Fourier matrix of $W$. The quotient projections of the tensor product are $D_{ij}\otimes R_{z-z'}$ in the corresponding indices, where $R$ are the Fourier projections. This gives the product upper bound. For equality, restrict the representation to one spectral summand $R_s$. On $s=0$ one obtains the plane model acting trivially on $W$, so its Hopf image contains the plane group. On arbitrary $s$ the representation is the same plane model translated by $s$ in the other factor. The quotient relations vanishing on the generated subgroup therefore vanish on this translated model. More explicitly, if $f=\sum_s f_s\otimes e_s$ vanishes on the subgroup, then $\pi(f_s)=0$ for every $s$. Applying the coproduct and restricting the first leg to the plane group gives $(id\otimes\pi)\Delta(f_s)=0$ for each $s$. On representative functions this implies $f_s=0$, since the matrix of each irreducible representation remains unitary under $\pi$ and its coefficients are linearly independent in the first leg. This proves equality.
\end{proof}

In coordinates on $V$ the plane group together with the translations of $W$ has the following simple description. On a summand specified by the translations of $i$ and $z$, there is a fixed $h$ and the entry in row $x$ can be nonzero only at
\[
 y=x+h+\lambda v,\qquad \lambda=0,1.
\]
The 2 entries there are $p_{f_v(x)}$ and $1-p_{f_v(x)}$, with $p_0,p_1$ arbitrary projections. This follows directly from the free wreath presentation, since the outer flip is central. In particular all translations and the transvection in direction $v$ occur as classical permutations.

We can now prove Theorem~F from the Introduction by using all the directions at once.

\begin{thm}\label{symplectic}
At every order $N=4^m$, $m\geq2$, let
\[
 H_{xy}=\bigoplus_{0\ne v\in V}H^v_{xy}.
\]
This Hadamard matrix of type~\textup{III} generates $\bigoplus_{v\ne0} M_2(\mathbb C)$. Its row and column groups coincide, $G_H=G_{H^t}=G$, where $G$ is infinite and nonclassical, with
\[
 c_1(G)=1,\qquad c_2(G)=2,\qquad c_3(G)=6 .
\]
Consequently neither action admits a nontrivial Di\c t\u a block system, and neither is wild.
\end{thm}
\begin{proof}
Each summand generates $M_2(\mathbb C)$ by $U,L$. The first column has entries $L^{f_v(x)}$. The representations corresponding to distinct $v$ are inequivalent since an entry can be the identity in just one of a given pair. The finite dimensional double commutant theorem gives the asserted algebra. By Lemma~\ref{one-direction} both groups are generated by the same collection of subgroups. Each contains the infinite nonclassical free wreath product, with 2 free projections on a central summand.

The classical permutations already give transitivity on ordered distinct pairs. In fact 2 nonzero differences $a,b$ with $B(a,b)=1$ are exchanged by the transvection along $a+b$. For distinct orthogonal differences one can first go to a vector pairing to $1$ with both, by solving 2 independent linear equations. This proves the first 2 moments.

For triples consider the function
\[
 C(x,y,z)=(-1)^{B(x+y,x+z)} .
\]
We prove that it is fixed by each generating group. On the summand above the common translation disappears. Adding $\lambda v,\mu v,\nu v$ to the 3 points changes the exponent by
\[
 \lambda(f_v(y)+f_v(z))+\mu(f_v(x)+f_v(z))
 +\nu(f_v(x)+f_v(y)).
\]
In the ordered product of the 3 matrix entries, summation against these signs gives a factor $1$ at a zero coefficient and $2p_{f_v(x)}-1$ at a nonzero first coefficient, and likewise at the other positions. If the 3 bits agree, all factors are $1$. Otherwise precisely the 2 positions carrying the same bit contribute a symmetry, the same one twice. Their product is $1$, even when they are separated by the middle position. This proves invariance without interchanging any operators.

For completeness the translations and transvections are transitive on distinct triples with given value of $C$. After translation and the pair argument we must fix $a\ne0$ and send $b$ to $c$ with $B(a,b)=B(a,c)$. The case $b=c$ needs no move. If $B(b,c)=1$ use $b+c$. Otherwise seek $d$ with
\[
 B(a,d)=B(a,b),\qquad B(b,d)=B(c,d)=1 .
\]
For independent $a,b,c$ such a $d$ exists. In the dependent case $a=b+c$ the first equation is the sum of the other 2. The transvections along $b+d,d+c$ fix $a$ and do the job. Both values of $C$ occur on distinct triples since $m\geq2$. Together with the 4 repeated-index patterns this gives at most $6$ fixed dimensions. The 5 equality patterns and $C$ give $6$ independent fixed functions, proving equality.
\end{proof}

The bilinear form can therefore be recovered on differences from an invariant in degree $3$. In degree $2$ the group has exactly the orbitals of $S_N^+$. This excludes every nontrivial invariant partition. Indeed the indicator of belonging to the same block would give a third fixed vector, independent of the constant function and the diagonal indicator.

One can also keep the 2 moments $c_2=2,c_3=6$ with scalar data in each summand. Indeed replacing $T$ by the scalar array with $T_{11}=e^{2\pi i\theta}$ and the other entries $1$ gives the same plane group. The noncommuting version shows how the same actions can be achieved with prescribed matrix blocks.

We now identify the group in Theorem~\ref{symplectic}. Put $d=2^m$, so $N=d^2$, and denote the group by $G$. Two descriptions will be useful. The first is by the tensor $C$ on triples, the second by the flat matrix model on $M_d(\mathbb C)$ associated to a Pauli basis. Our problem is to identify the group generated by the Hadamard matrices $H^v$ with the group of this model.

Equip the functions on $V$ with the uniform scalar product, and use normalized trace on $M_d(\mathbb C)$. The characters $e_a(x)=(-1)^{B(a,x)}$ are an orthonormal basis. For $a=(u,z)\in\mathbb F_2^m\oplus\mathbb F_2^m$ use the Hermitian Pauli basis
\[
 W_a=\bigotimes_{j=1}^m i^{u_jz_j}X^{u_j}Z^{z_j},\qquad
 X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Then $W_a^2=1$, $W_a W_b=(-1)^{B(a,b)}W_bW_a$, and each product is a phase times $W_{a+b}$. For a list $a=(a_1,\ldots,a_k)$ write $|a|=a_1+\ldots+a_k$ and define
\[
 W_{a_1}\ldots W_{a_k}=\gamma(a)W_{|a|},\qquad
 D_k(e_{a_1}\otimes\ldots\otimes e_{a_k})
 =\overline{\gamma(a)}\, W_{a_1}\otimes\ldots\otimes W_{a_k}.
\]
These unitaries keep track of the order in products of Pauli matrices. Let $Ad$ denote the conjugation action of $U_d$ on matrices, which factors through $PU_d$.

\begin{lem}\label{pauli-lower}
For every $k$ we have
\[
 D_k Fix(u_G^{\otimes k})\ \subset\ Fix(Ad^{\otimes k}).
\]
In fact the individual directions $v$ give invariance under conjugation by $\exp(i\theta W_v/2)$ for every real $\theta$.
\end{lem}
\begin{proof}
Translation invariance restricts a fixed vector $\xi$ to lists with $|a|=0$. Fix $v\ne0$. Call a position $j$ active if $B(v,a_j)=1$. There are an even number of active positions in every such list. Use the summand with $h=0$ in Lemma~\ref{one-direction} and choose the 2 symmetries
\[
 2p_b-1=\cos\theta\, Z+(-1)^b i\sin\theta\, XZ,\qquad b=0,1 .
\]
These are self-adjoint and square to $1$. The resulting action on an inactive character is trivial and on an active one is
\[
 e_a\ \to\ \cos\theta\, e_a\otimes Z+
                   i\sin\theta\, e_{a+v}\otimes XZ .
\]
For comparison let $g=\exp(i\theta W_v/2)$. On an active matrix $gW_a g^*=\cos\theta\,W_a+i\sin\theta\, W_v W_a$, and the inactive ones are fixed.

Choose a subset $S$ of the active positions in which to take the second term. Write $a'$ for the list with $v$ added there and $b_j$ for the number of active positions before $j$. Apart from the common powers of the cosine and sine, the ordered product on the model side is
\[
 i^{|S|}(-1)^{\sum_{j\in S}b_j} X^{|S|}.
\]
Indeed each added $X$ passes the preceding $Z$'s and the total number of $Z$'s is even. On the conjugation side write $W_v W_{a_j}=\eta_j W_{a_j+v}$. Moving all inserted $W_v$ to the left gives
\[
 \gamma(a')\prod_{j\in S}\eta_j
       =(-1)^{\sum_{j\in S}b_j}\gamma(a)
\]
since $|a|=0$. This proves that after applying $D_k$ the coefficients agree except for $X^{|S|}$. This last factor is common to all contributions to a given output list, being $1$ for total $0$ and $X$ for total $v$. The latter coefficients must vanish in the fixed vector equation. Hence $D_k\xi$ is fixed by conjugation by $g$. Finally the $iW_v$, $v\ne0$, form a real basis of the traceless skew-adjoint matrices. Their one-parameter groups generate $SU_d$ by the inverse function theorem, which suffices for conjugation.
\end{proof}

For the reverse inclusion let $K$ be the largest quantum subgroup of $S_N^+$ fixing $C$. It exists by imposing the fixed vector equations, and $G\subset K$ by Theorem~\ref{symplectic}. The key point is that $C$ supplies crossings with exactly the Pauli signs.

\begin{lem}\label{crossing}
The map $R(e_a\otimes e_b)=(-1)^{B(a,b)} e_b\otimes e_a$ intertwines $u_K^{\otimes2}$ with itself. In particular
\[
 Fix(Ad^{\otimes k})\ \subset\ D_k Fix(u_K^{\otimes k})
\]
for every $k$.
\end{lem}
\begin{proof}
Pointwise multiplication $M(e_a\otimes e_b)=e_{a+b}$ intertwines the action since it is magic. The Fourier expansion
\[
 C=\frac1N\sum_{a,b}(-1)^{B(a,b)} e_a\otimes e_b\otimes e_{a+b}
\]
follows by summing first in $a$. Contracting 2 legs with the invariant scalar pairing produces the second intertwiner $M'(e_a\otimes e_b)=(-1)^{B(a,b)}e_{a+b}$. Here the characters are real, and reversing the contracted pair makes no difference by symmetry. Consider
\[
 L=(M'\otimes1)(1\otimes M^*),\qquad
 L'=(1\otimes M')(M^*\otimes1).
\]
On $e_a\otimes e_b$ both give sums of $e_{a+s}\otimes e_{b+s}$ over $s\in V$, with signs $(-1)^{B(a,s)}$ and $(-1)^{B(b,s)}$, respectively. The coefficient of $e_{a+t}\otimes e_{b+t}$ in $L'L$ is
\[
 \sum_s(-1)^{B(a,s)+B(b+s,t+s)}
       =N\delta_{t,a+b}(-1)^{B(b,t)} .
\]
Thus $R=L'L/N$.

By Schur--Weyl duality, as in Fulton and Harris \cite{fh}, the invariant linear forms on $k$ matrices for simultaneous conjugation are spanned by products of traces, one ordered trace per cycle of a permutation. Indeed under $M_d(\mathbb C)^{\otimes k}=End((\mathbb C^d)^{\otimes k})$ the commutant is spanned by the permutations of the tensor positions. Taking the trace against a permutation gives the stated forms.

Pull such a form with normalized traces back by $D_k$. For consecutive cycles in their given order the value on a list of characters is the product of the indicators that each cycle sums to $0$. In fact if all cycle sums vanish, the product of the phases of the cycles is $\gamma(a)$, cancelling the phase in $D_k$. The indicators are invariant forms obtained by pointwise multiplication followed by uniform averaging. Rearranging a list by an adjacent exchange multiplies $\gamma$ by the sign $(-1)^{B(a,b)}$. Thus an arbitrary order is handled by using $R$ for each adjacent exchange. This gives invariant forms for $K$, and taking adjoints proves the inclusion for vectors.
\end{proof}

It remains to relate this calculation to the flat model. For $g\in U_d$ put
\[
 \pi_g(v_{xy})=Proj(W_x g W_y),
\]
where $v$ is the universal magic unitary and $Proj(T)$ is the orthogonal projection onto $\mathbb C T$ in $M_d(\mathbb C)$ with the normalized trace scalar product. Multiplication on either side by a unitary preserves this scalar product. Thus in each row and each column the vectors form an orthonormal basis, making the matrix of projections magic. This is the Pauli--Weyl model for the elementary abelian group of order $d$. Its associated group is the smallest quantum subgroup of $S_N^+$ through which every $\pi_g$ factors.

We can now prove Theorem~G from the Introduction.

\begin{thm}\label{weyl-equality}
The following $3$ quantum permutation groups on $V$ coincide.
\begin{enumerate}
\item The group $G=G_H=G_{H^t}$ of Theorem~\ref{symplectic}, generated by the row models of the matrices $H^v$, $v\ne0$.
\item The full quantum permutation group preserving $C(x,y,z)=(-1)^{B(x+y,x+z)}$.
\item The group of the Pauli--Weyl model $(\pi_g)_{g\in U_d}$.
\end{enumerate}
For this group the unitaries $D_k$ identify the fixed spaces with those of conjugation on $M_d(\mathbb C)$. In particular, writing $f^\lambda$ for the number of standard tableaux of shape $\lambda$, the moments are
\[
 c_k=\int_{U_d}|Tr(g)|^{2k}\,dg
     =\sum_{\lambda\vdash k,\ \mathrm{length}(\lambda)\leq d}(f^\lambda)^2 .
\]
Here $dg$ is Haar probability measure on $U_d$ and $Tr$ is the ordinary trace. The moments are $k!$ for $k\leq d$ and $(d+1)!-1$ at $k=d+1$.
\end{thm}
\begin{proof}
The 2 lemmas and $G\subset K$ give equality of all the indicated fixed spaces for the first 2 groups. For the third we compute in the character basis. Let $L_a,R_b$ denote left and right multiplication by $W_a,W_b$ on matrices, and put $O_{ab}(g)=tr(W_a g W_b g^*)$. Then the matrix of the flat model in that basis has entries
\[
 \frac1N\sum_{x,y}e_a(x)e_b(y)Proj(W_xgW_y)
                 =O_{ab}(g)L_a R_b .
\]
Indeed the $L_a R_b$ are an orthonormal basis of operators for normalized trace. The ordinary operator trace against the rank $1$ projection on the left before summing is $e_a(x)e_b(y)O_{ab}(g)$, which gives the formula by Fourier orthogonality.

At $g=1$ this action is diagonal with entries $L_aR_a$. Their product on a list is conjugation by $W_{|a|}$, the identity exactly for $|a|=0$. Thus an invariant vector has that support. For an input list $b$ of total $0$ the ordered coefficient of the tensor power at output $a$ is
\[
 \left(\prod_j O_{a_j b_j}(g)\right)
 \gamma(a)\overline{\gamma(b)} L_{|a|}.
\]
Here the right multiplications occur in reverse order. Cancelling the common left multiplication gives precisely invariance after $D_k$ under $Ad(g)^{\otimes k}$. This calculation works in both directions. As in Proposition~\ref{moment-test}, common fixed vectors give the fixed vectors of the Hopf image.

Fixed spaces in all degrees determine a quantum permutation subgroup by Tannaka--Krein duality, since the fundamental representation is orthogonal. The character of conjugation is $|Tr(g)|^2$, giving the character law of \cite{flat} for the Pauli--Weyl model. Schur--Weyl duality gives the stated sum from the dimension of the commutant on $(\mathbb C^d)^{\otimes k}$. In the stable range all partitions occur and the sum is the dimension $k!$ of the symmetric group algebra. At $d+1$ just the single column, of dimension $1$, is lost.
\end{proof}

The phases in $D_k$ come from a $2$-cocycle. Indeed, writing $W_aW_b=\sigma(a,b)W_{a+b}$, associativity gives
\[
 \sigma(a,b)\sigma(a+b,c)=\sigma(b,c)\sigma(a,b+c),\qquad
 \gamma(a_1,\ldots,a_k)=\prod_{j=2}^k \sigma(a_1+\ldots+a_{j-1},a_j).
\]
Thus replacing $e_ae_b$ by $\sigma(a,b)e_{a+b}$ turns $C(V)$ into $M_d(\mathbb C)$ via $e_a\to W_a$. For comparison, Gromada \cite{gromtwist} uses the twist on $\mathbb Z_d^2$ to obtain the monoidal equivalence of $S_{d^2}^+$ and the projective free orthogonal quantum group $PO_d^+$. Here the Pauli basis comes from $m$ copies of the case $d=2$.

By Theorem~\ref{weyl-equality} the Pauli--Weyl group can be obtained by finitely many Hadamard matrices even though its flat model is indexed by the full projective unitary group. For example, the first values are
\[
\begin{array}{c|rrrrrr}
 N\backslash k&1&2&3&4&5&6\\ \hline
 16&1&2&6&24&119&694\\
 64&1&2&6&24&120&720
\end{array}
\]
where at $d=4,k=6$ the omitted shapes have dimensions $1$ and $5$. The file \texttt{hadamard-checks.py} computes the first $5$ moments independently by the directional actions. We explain the finite test to make the computation reproducible.

In a fixed direction $v$, expand a function on tuples by varying $x_j$ to $x_j+\lambda_jv$, $\lambda_j\in\mathbb F_2$. Each Walsh coefficient indexed by a subset $S$ of the positions is multiplied by the word
\[
 \prod_{j\in S}^{\longrightarrow}(2p_{f_v(x_j)}-1).
\]
This follows by summing the 2 entries at each position, with a minus sign on the second entry precisely for $j\in S$. Hence such a coefficient must vanish unless the word reduces to the identity by deleting adjacent equal letters, since the 2 symmetries are free involutions. Conversely these conditions and translation invariance suffice. The classical translations and transvections already take care of the words having an odd number of either letter.

For the computation, tuples up to translation and symplectic changes of basis are recorded by the linear relations and pairings of the differences $x_j+x_1$. These data suffice by extending an isometry between subspaces to a symplectic basis change. One can do this by splitting off hyperbolic pairs, completing a basis of the radical to hyperbolic pairs and then completing the resulting nondegenerate space. A subspace of dimension $s$ with pairing of rank $2r$ fits precisely when $s-r\leq m$. Using all these changes of basis is legitimate since the symplectic group is generated by transvections. Indeed the pair and triple argument in Theorem~\ref{symplectic} matches any first hyperbolic pair, and one then continues in its orthogonal complement.

For a nonconstant bit list translate $x_1$ to $0$ and take the first point with bit $1$ as partner $t$ of $v$. Write the other points as $w_j+f_v(x_j)t+\lambda_jv$, with $w_j$ in the orthogonal complement of this plane. The same enumeration there gives all the tests, with the 2 distinguished $w_j$ zero. Taking all Walsh coefficients permits arbitrary choices of origins on these binary cubes. For $m=2$ the classical orbit counts in degrees $4,5$ are $29,219$ and the ranks of the extra equations are $5,100$. This gives $24,119$ directly.

We can reduce both the number of summands and the level of the entries used above. The next statement concerns the number of directions in this particular construction.

\begin{thm}\label{few-directions}
For every $m\geq2$ the group of Theorem~\ref{weyl-equality} occurs for a Hadamard matrix of type~\textup{III} at order $4^m$ with entries of sixth power $1$ generating $2m+1$ copies of $M_2(\mathbb C)$ in direct sum. Exactly $2m+1$ directions are necessary and sufficient among the directional models of Lemma~\ref{one-direction} with full plane group.
\end{thm}
\begin{proof}
For the level take the 2 unitaries in the parameter array to be
\[
 U=-\tfrac12 I+i\tfrac{\sqrt3}{2}Z,\qquad
 L=-\tfrac12 I+i\tfrac{\sqrt3}{2}X .
\]
Both have cube $1$ and generate $M_2(\mathbb C)$. The product $UL^2U$ has determinant $1$ and ordinary trace $1/2$, by taking the trace of $U^2L^2$. Its eigenvalues cannot be roots of unity, since their sum would be a rational algebraic integer. The same holds in reverse order. Thus both plane groups are full by Theorem~\ref{pair-hopf}. The coefficient algebra argument in Theorem~\ref{symplectic} still applies.

Realize $V$ as the even subsets of $2m+1$ letters under symmetric difference with pairing the parity of intersection. This is nondegenerate since the all-ones vector has odd weight. Use the $2m$ consecutive pairs and one set of size $4$. Transvection in a pair transposes its 2 letters. Moreover conjugation of a direction group by a symplectic permutation gives the group for the transformed direction. Indeed each direction group consists of the translations together with the 2 independent flips on the level sets of $f_v$, as in Lemma~\ref{one-direction}. Thus we obtain all pairs and all $4$-sets. Two directions with odd intersection give their symmetric difference by transvection. Meeting a $2r$-set in one letter with a $4$-set therefore gives a $(2r+2)$-set whenever $2r+2\leq2m$. This obtains every direction.

Conversely on differences each direction group preserves the cosets of its direction span in the following sense. For a common span $E$ the function $1$ on pairs with $x+y\in E$ and $0$ elsewhere is fixed, since the common translation cancels and both added vectors belong to $E$. Thus a nonempty generating set must span $V$ by $c_2=2$. If only $2m$ directions occur they form a basis. Choose the quadratic form $Q$ with polar form $B$ taking value $1$ on these basis vectors, by extending with $Q(x+y)=Q(x)+Q(y)+B(x,y)$. Now $Q(x+y)$ is fixed by each model. When the bits of $x,y$ agree, the two flips agree in the pair action by orthogonality of the projections. When they differ we have $Q(x+y+v)=Q(x+y)$. If $Q$ were constant away from $0$, it would be $1$ there by its values on the basis. Since $m\geq2$, we can choose $x\ne0$ and $y\in x^\perp-\{0,x\}$. Then $x+y\ne0$ and $Q(x+y)=1+1+0=0$, a contradiction. Thus $1,\delta_{xy},Q(x+y)$ are linearly independent fixed vectors, contradicting $c_2=2$.
\end{proof}

One can also keep only some of the directions. This gives a formula for all moments even when the transvections no longer act transitively on the nonzero vectors.

\begin{thm}\label{partial-directions}
For $\emptyset\ne S\subset V-\{0\}$ let $G_S$ be the group obtained by keeping only the Hadamard matrices $H^v$ of type~\textup{III} with $v\in S$ in Theorem~\ref{symplectic}. Let $L_S\subset U_d$ be the closed group generated by all the $W_a$ and by
\[
 \exp(i\theta W_v/2),\qquad v\in S,\quad \theta\in\mathbb R .
\]
Then $D_k$ identifies $Fix(u_{G_S}^{\otimes k})$ with $Fix(Ad_{L_S}^{\otimes k})$. In particular $c_k(G_S)$ is the integral of $|Tr(g)|^{2k}$ over $L_S$ with Haar probability.
\end{thm}
\begin{proof}
Translations correspond to the conjugations by $W_a$, since both give the signs $(-1)^{B(a,b)}$ on the respective bases. Lemma~\ref{pauli-lower} gives one inclusion. For the converse take a tensor fixed after applying $D_k$ and consider one direction $v\in S$. The proof of the lemma is reversible for the displayed choices of $p_0,p_1$, since the common factor $1$ or $X$ at a given output is invertible. It remains to allow arbitrary $p_0,p_1$.

Write $s_j=2p_j-1$, $A=(s_0+s_1)/2$ and $B'=(s_0-s_1)/2$. The 2 required coefficients on an active character are now $A,B'$, with
\[
 A^2+(B')^2=1,\qquad AB'=-B'A .
\]
The squares are central in the generated algebra. In an irreducible representation they are therefore scalars $c^2,s^2$ with $c,s\geq0$, $c^2+s^2=1$. If $cs\ne0$, the 2 normalized symmetries anticommute. The second interchanges the positive and negative eigenspaces of the first unitarily. Choosing bases in these spaces gives copies of $Z,iXZ$ up to unitary equivalence. Hence the test with cosine $c$ and sine $s$ applies. If one square is zero the surviving symmetry is handled by the 2 eigenvalues at the endpoint of the same test. Since irreducible representations separate the elements, we have proved invariance under both free projections. Composing with translations gives every summand of the direction group, as required.
\end{proof}

In low degrees there is an even shorter count. A word of length at most $3$ in the 2 involutions reduces to the identity as soon as both multiplicities are even. Thus for $k\leq3$ the Walsh test gives exactly the classical orbit count for translations and the chosen transvections. For the consecutive pairs alone in the even subset realization, the orbits on differences are specified by the even cardinalities
\[
 0,2,4,\ldots,2m .
\]
In this example $c_2=m+1$. Adding just one direction of weight $4$ brings this down to $2$ and gives the whole group of Theorem~\ref{weyl-equality}.

In particular at order $16$ it suffices to use $5$ blocks of size $2$. The lower bound refers only to this construction. The minimum matrix size for a single realization, even at this order, is a separate problem.

What happens if we allow type~\textup{I}? We can then use the 2 operations of Section~\ref{basics} to change the coefficient algebra or to make the entries real.

\begin{cor}\label{real-pauli}
Let $N=4^m$, $m\geq2$, and let $G$ be the Pauli--Weyl group of Theorem~\ref{weyl-equality}. There are Hadamard matrices $K,R$ of type~\textup{I} of order $N$ with
\[
 A_K=M_{2(N-1)}(\mathbb C),\qquad R\in M_N\big(M_{4(2m+1)}(\mathbb C)\big),
\]
where $R$ is real and all $4$ models of each matrix have associated quantum group $G$.
\end{cor}
\begin{proof}
Take the direct sum $H$ of Theorem~\ref{symplectic}. We have $H_{00}=1$ and $A_H=\bigoplus_{v\ne0}M_2(\mathbb C)$. Let $D$ cyclically permute the $N-1$ summands on the representation space and put $K_{xy}=DH_{xy}$. We recover $D=K_{00}$ and then all the diagonal blocks from $D^*K_{xy}$. Thus $A_K$ is the full matrix algebra, and Proposition~\ref{shift-model} preserves all $4$ groups.

For the real matrix take the direct sum $F$ of the $2m+1$ directions in Theorem~\ref{few-directions}. In each block $XZ$ conjugates $Z$ to $-Z$ and $X$ to $-X$, hence $U,L$ to $U^*,L^*$. Thus $\bar F$ is obtained from $F$ by the same unitary conjugation on every entry. Put
\[
 R_{xy}=\begin{pmatrix}0&F_{xy}\\ F_{xy}^*&0\end{pmatrix}.
\]
By Proposition~\ref{reflection-model} the $P$ model of $R$ is the direct sum of those of $F$ and $\bar F$, both giving $G$. Since $F$ has commuting columns, $P_{ij}(\bar F)=P_{ji}(F)$, so the $Q$ model simply exchanges the 2 summands. The same argument applies to $F^t$ since $F$ also has commuting rows.
\end{proof}

Can we realize the same group with a Hadamard matrix of type~\textup{III} whose entries generate a full matrix algebra? The multiplication by $D$ in Corollary~\ref{real-pauli} runs into the following obstruction.

\begin{prop}
Let $H$ be a Hadamard matrix of type~\textup{III} with $H_{00}=1$, and let $D$ be unitary. Then $(DH_{ia})$ is of type~\textup{III} if and only if $D$ commutes with $A_H$.
\end{prop}
\begin{proof}
Commutation along column $0$ gives $[D,DH_{i0}]=0$, so $D$ commutes with every $H_{i0}$. Commutation along row $i$ now gives
\[
 H_{i0}DH_{ia}=H_{ia}DH_{i0}=H_{i0}H_{ia}D .
\]
Cancelling $H_{i0}$ proves necessity. The converse follows from the defining relations.
\end{proof}

In particular this operation leaves the central projections of the direct sum central. There is another way to vary the construction, suggested by the moment $c_3=6$. The extra invariant depends on a choice of alternating form. If we make several choices on the same space, the associated group must preserve only the common fixed vectors. Let $H$ be the matrix of Theorem~\ref{symplectic} and put
\[
 K_{xy}=\bigoplus_{g\in GL(V)} H_{gx,gy} .
\]
We use all the linear changes of coordinates in order to make the next calculation transparent.

\begin{prop}\label{four-moments}
For the Hadamard matrix $K$ of type~\textup{III} above the row and column groups coincide. The common group is infinite and nonclassical, and its first $4$ moments are
\[
 c_1=1,\qquad c_2=2,\qquad c_3=5,\qquad c_4=14 .
\]
Thus none of these moments distinguishes it from $S_N^+$.
\end{prop}
\begin{proof}
The group is generated by all the linear conjugates of the group of Theorem~\ref{symplectic}, by the direct sum formula. In particular it contains that group and all the classical affine transformations. Indeed we have the translations and all conjugates of a transvection, which include the elementary additions of one coordinate to another. Over $\mathbb F_2$ these generate $GL(V)$.

The affine group is transitive on ordered triples of distinct points, since the $2$ differences from the first point are linearly independent. This gives the first $3$ moments. At degree $4$ the affine orbits are the equality patterns, with the pattern of $4$ distinct points split according to whether their sum is zero. Indeed the $3$ differences are either independent or have sum zero. Thus the affine fixed space has dimension $16$. Besides the $14$ noncrossing partition vectors we can use
\[
 R(x)=\delta_{x_1x_3}\delta_{x_2x_4},\qquad
 S(x)=\delta_{x_1+x_2+x_3+x_4,0}.
\]
The $15$ partition vectors are independent by inversion on the partition lattice, and $S$ separates the $2$ orbits of distinct points.

Fix a direction $v$ with partner $t$ and complement $W$ as in Lemma~\ref{one-direction}. For a tuple with bits $(0,1,0,1)$ the Walsh coefficient on all $4$ positions must vanish by the test above, since the word in the $2$ free involutions is alternating. In other words, for a fixed function $F$ we must have
\[
 \sum_{\lambda\in\mathbb F_2^4}(-1)^{\lambda_1+\lambda_2+\lambda_3+\lambda_4}
 F(x_1+\lambda_1v,\ldots,x_4+\lambda_4v)=0 .
\]
At $x=(0,t,w,t+w)$ with $0\ne w\in W$ this sum is zero for $R$ and $8$ for $S$. At $x=(0,t,0,t)$ it is $4$ for $R$. Since the noncrossing vectors are fixed, first the coefficient of $S$ and then that of $R$ must vanish. This gives $c_4=14$.
\end{proof}

For $A_5$ we had the same first $3$ moments, with the difference already visible at degree $4$. Here we do not know whether the group in Proposition~\ref{four-moments} is proper. More generally it would be interesting to find a proper infinite nonclassical group coming from a Hadamard matrix of type~\textup{III} with $c_2=2$ and $c_3=5$. The difficulty with combining the examples above is that in removing the invariant on triples we may also lose the relations that would distinguish the group at higher degrees.

\section{Real Hadamard matrices over small matrix algebras}\label{small-matrices}

The Hadamard conjecture asks for a scalar real Hadamard matrix at each order divisible by $4$. For type~\textup{III} we still need $4\mid N$ when $N>2$, by the parity argument of Section~\ref{sign-rows}. Our question is whether
\[
 4\mid N\qquad\Longrightarrow\qquad
 \mathcal R_N(A)\ne\emptyset\quad\text{for some }C^*\text{-algebra }A .
\]
We first look for constructions in which $A$ is a matrix algebra of small size.

Fix $A=M_3(\mathbb C)$ and write $I$ for its identity. Given the integer $N$, we would like to write down the entries of $H$ and see in the formula why two rows are orthogonal. We begin with two different cancellations at $N=8$ and $N=12$.

\begin{prop}
At order $8$ there is a real Hadamard matrix of type~\textup{III} generating $M_3(\mathbb C)$.
\end{prop}
\begin{proof}
For symmetries $X,Y$ put
\[
 K(X,Y)=\begin{pmatrix}
 X&-X&I&I\\-X&X&I&I\\I&I&Y&-Y\\I&I&-Y&Y
 \end{pmatrix}.
\]
Each row and each column involves at most one of $X,Y$. Within the first or the last pair of rows the inner product is $-I-I+I+I=0$, up to reordering. Between pairs the $X$ terms cancel each other, as do the $Y$ terms. Thus $K(X,Y)K(X,Y)^t=4I_4\otimes I$.

Let $X'$ be a symmetry commuting with $X$. Set $K=K(X,Y)$ and $L=K(X',Y)$. Then
\[
 H=\begin{pmatrix} K&L\\ K&-L\end{pmatrix}
\]
has orthogonal block rows because $KK^t=LL^t$. Each column uses only entries of one column of $K$ or $L$, up to sign. In a row the only additional commutation needed is $XX'=X'X$.

To specify the entries, take $X=I-2E_{11}$, $X'=I-2E_{22}$ and $Y=I-2Q$, where $Q=J_3/3$ projects onto the line through $(1,1,1)$. The entries give $Q$ and all three coordinate projections, since $E_{33}=I-E_{11}-E_{22}$. The formula $3E_{ii}QE_{jj}=E_{ij}$ gives all matrix units.
\end{proof}

For the construction at order $12$ we also want the first row and column to be constant. In this situation there is a useful counting form of the equations at every order $4m$.

\begin{lem}\label{projection-counts}
Put $v=4m-1$. Let $(P_{ij})_{1\leq i,j\leq v}$ be projections in $M_3(\mathbb C)$ commuting along each row and column. Border the array $(2P_{ij}-I)$ with a first row and column of identities. The resulting matrix is a real Hadamard matrix of type~\textup{III} if and only if
\[
 \sum_{j=1}^v P_{ij}=(2m-1)I,\qquad
 \sum_{j=1}^v P_{ij}P_{kj}=(m-1)I\quad(i\ne k).
\]
Every real Hadamard matrix of type~\textup{III} over $M_3(\mathbb C)$ with this border arises in this way.
\end{lem}
\begin{proof}
Orthogonality to the first row gives $I+2\sum_j P_{ij}-vI=0$. Using this equality, the inner product of distinct remaining rows is
\[
 I+\sum_j(2P_{ij}-I)(2P_{kj}-I)=4\sum_j P_{ij}P_{kj}-4(m-1)I.
\]
Each row has squared norm $4mI$. Row orthogonality also gives column orthogonality, since the normalized square matrix acts on a finite-dimensional space. Conversely a self-adjoint unitary $h$ gives the projection $(I+h)/2$.
\end{proof}

At $m=3$ each row must sum to $5I$ and the products for two distinct rows must sum to $2I$. We use the four directions of the affine plane with nine points. The underlying scalar incidence construction is the order-$12$ case of Scarpis's method \cite{scarpis}. Here one direction carries three coordinate projections, while two other directions carry a projection onto a different line.

\begin{thm}\label{twelve-plane}
At order $12$ there is a dephased real Hadamard matrix of type~\textup{III} whose entries generate $M_3(\mathbb C)$. Its $11\times11$ array of projections satisfies the two counts $5I$ and $2I$ from Lemma~\ref{projection-counts}.
\end{thm}
\begin{proof}
Index the coordinate projections $p_0,p_1,p_2$ by $\mathbb Z_3$, set $Q=J_3/3$ and put $S=I-2Q$. For $t\in\mathbb Z_3$ define two triples whose coordinates are indexed by $j\in\mathbb Z_3$.
\[
 L_t(j)=(1-2\delta_{jt})I,\qquad D_t(j)=I-2p_{j-t}.
\]
Each triple sums to $I$. If $T$ denotes either $L$ or $D$, then
\[
 \sum_j T_t(j)T_s(j)=(4\delta_{ts}-1)I.
\]
For $D$ this follows by expanding the product and using $\sum_jp_{j-t}p_{j-s}=\delta_{ts}I$. For $L$ the same calculation uses Kronecker symbols.

Use four groups of three columns. Nine rows are indexed by the points $(a,b)\in\mathbb Z_3^2$ and are given by
\[
 R_{ab}=(L_a,\ L_b,\ L_{a+b},\ D_{a-b}).
\]
Two distinct points agree in exactly one of the four labels $a,b,a+b,a-b$. Indeed the kernels of these four linear forms are the four distinct lines through zero. Thus one triple contributes $3I$ and the other three contribute $-I$ each. The two rows are orthogonal.

Complete the array with three further rows. In the display each entry stands for three consecutive copies of that entry.
\[
 \begin{pmatrix}
 I&-I&-I&I\\ I&S&-S&-I\\ I&-S&S&-I
 \end{pmatrix}.
\]
Each displayed row sums to zero, so it is orthogonal to every $R_{ab}$ because each of its four triples sums to $I$. Their pairwise inner products vanish by $S^2=I$, and all twelve rows have squared norm $12I$. The point rows contain only coordinate projections and scalar signs. The columns containing $S$ have scalar entries in the point rows, and the columns containing the $p_j$ have scalar entries in the three added rows. This proves all required commutations.

Use the first of the three added rows and a column of the first group as the first row and column. Every entry in these two lines is a scalar sign times $I$. Multiplying columns and then rows by scalar signs makes both lines constant and preserves the generated algebra. From the remaining entries we recover $S$ and $I-2p_j$ up to known signs. In particular $Q=(I-S)/2$ and $3p_iQp_j$ are the matrix units. Lemma~\ref{projection-counts} now gives the claimed array explicitly by taking $(I+h)/2$ at each interior entry $h$.
\end{proof}

Here is the projection array itself. Put $1=I$, $\bar Q=I-Q$, $\bar p_j=I-p_j$, and order the point rows lexicographically starting at $(0,0)$. Choosing the column $j=0$ of the first group in the proof gives
\[
\left(\begin{array}{cc|ccc|ccc|ccc}
1&1&Q&Q&Q&\bar Q&\bar Q&\bar Q&0&0&0\\
1&1&\bar Q&\bar Q&\bar Q&Q&Q&Q&0&0&0\\ \hline
0&0&0&1&1&0&1&1&p_0&p_1&p_2\\
0&0&1&0&1&1&0&1&p_1&p_2&p_0\\
0&0&1&1&0&1&1&0&p_2&p_0&p_1\\ \hline
0&1&1&0&0&0&1&0&\bar p_2&\bar p_0&\bar p_1\\
0&1&0&1&0&0&0&1&\bar p_0&\bar p_1&\bar p_2\\
0&1&0&0&1&1&0&0&\bar p_1&\bar p_2&\bar p_0\\ \hline
1&0&1&0&0&0&0&1&\bar p_1&\bar p_2&\bar p_0\\
1&0&0&1&0&1&0&0&\bar p_2&\bar p_0&\bar p_1\\
1&0&0&0&1&0&1&0&\bar p_0&\bar p_1&\bar p_2
\end{array}\right).
\]
For instance, the third row sums to $4I+p_0+p_1+p_2=5I$. Its overlap with the first row is $2Q+2\bar Q=2I$. Its overlap with the fourth row is $2I+p_0p_1+p_1p_2+p_2p_0=2I$.

The equality $3-1-1-1=0$ explains both the construction and one limitation. In any length $m$, scalar words with one minus sign have inner product $m$ at equal labels and $m-4$ at different labels. The triples $D_t$ give the same rule with $m$ orthogonal projections summing to the identity. Keeping four labels and one agreement would therefore give
\[
 m+3(m-4)=4(m-3).
\]
At $m=5$ this is $8$. The order-$20$ problem for this approach is to realize the counts $9I$ and $4I$ by a different cancellation. At order $68$ the corresponding counts are $33I$ and $16I$.

Let us now pass from $M_3(\mathbb C)$ to $M_4(\mathbb C)$. We can again write each symmetry as $I-2P$. In dimension $3$, up to a change of sign, every nonscalar symmetry has $P$ of rank $1$. In dimension $4$ there is a second possibility, with $P$ of rank $2$.

We now fix $A=M_4(\mathbb C)$, with identity $I$. At order $4$ we give a second quaternion example and a bound when every negative eigenspace is a line. At order $12$ we will use planes. In both constructions the entries generate $A$.

\begin{prop}
There is a real $4\times4$ Hadamard matrix of type~\textup{III} generating $M_4(\mathbb C)$ with entries $I-2P$ for rank $1$ projections $P$. For type~\textup{III} over $M_4(\mathbb C)$ this rank condition forces $N\leq4$.
\end{prop}
\begin{proof}
Identify $\mathbb R^4$ with the quaternions, with orthonormal basis $(e_0,e_1,e_2,e_3)=(1,i,j,k)$. Take $x=(1+i+j)/\sqrt3$, and let $P_{ab}$ be the complex orthogonal projection onto the line through $e_a x e_b$. This is the quaternion construction in the proof of Theorem~\ref{perm-all}. Left and right multiplication by unit quaternions preserve lengths. Thus the four projections in every row or column are orthogonal and sum to $I$. Set $H_{ab}=I-2P_{ab}$. For $a\ne c$ we have
\[
 \sum_b H_{ab}H_{cb}=4I-2I-2I+4\sum_b P_{ab}P_{cb}=0.
\]
The same calculation applies to columns. To see the generated algebra, use the first row as an orthonormal basis. In that basis the change to the second row has entries
\[
 \big(\langle ixe_d,xe_b\rangle\big)_{d,b}
 =\frac13\begin{pmatrix}0&1&2&2\\-1&0&2&-2\\-2&-2&0&1\\-2&2&-1&0\end{pmatrix}.
\]
For $b\ne c$ take $d$ different from both. The product $P_{0b}P_{1d}P_{0c}$ is a nonzero multiple of the corresponding matrix unit.

For the converse, compress $H$ to the constant vectors in its $N$ coordinates. The compression is $N^{-1}\sum_{a,b}H_{ab}$ and has norm at most $\sqrt N$. Each entry has normalized trace $1/2$. Taking normalized trace after compression gives $N/2\leq\sqrt N$, as claimed.
\end{proof}

If $H$ has order $n$, the array with block rows $(H,H)$ and $(H,-H)$ has order $2n$ over the same algebra. Across the two block rows the products cancel in pairs. This already gives orders $4,8,16,\ldots$. To reach $12$ we use four groups of three positions.

Index the coordinate vectors of $\mathbb C^4$ by $v\in\{0,1\}^2$. Write $d_1=(1,0)$ and $d_2=(0,1)$. For $s=1,2$ let
\[
 Z_s e_v=(-1)^{v_s}e_v,\qquad X_s e_v=e_{v+d_s},
\]
where addition of the subscripts is modulo $2$. Then $Z_sX_s=-X_sZ_s$, and operators belonging to different values of $s$ commute. The two $Z_s$ give the four coordinate projections. The two $X_s$ move any coordinate to any other, so these four symmetries generate $M_4(\mathbb C)$.

With these four symmetries we already have a second order-$4$ example, this time with two-dimensional negative eigenspaces throughout. It is
\[
 \begin{pmatrix}
 Z_1&Z_1& Z_2& Z_2\\
 Z_1&Z_1&-Z_2&-Z_2\\
 X_2&-X_2& X_1&-X_1\\
 X_2&-X_2&-X_1& X_1
 \end{pmatrix}.
\]
Each row or column uses commuting operators. Between the top and bottom rows the first two products cancel, as do the last two. Within each pair of rows the inner product is $2I-2I=0$. All four generators occur. The same operators will now act on triples of positions.

\begin{thm}\label{four-twelve}
At order $12$ there is a real Hadamard matrix of type~\textup{III} generating $M_4(\mathbb C)$ whose entries include, up to signs, $2$ independent pairs of anticommuting symmetries.
\end{thm}
\begin{proof}
Let $L$ be the cyclic shift on three slots, and $J$ the three by three matrix with every entry equal to $I$. For a symmetry $D$ write
\[
 T(D)=I_3\otimes\frac{I+D}{2}+L\otimes\frac{I-D}{2}.
\]
This unitary fixes the sum of the three slots. Put $R_s=T(Z_s)$ and $S_s=T(X_s)$ for $s=1,2$, and take $R_3,R_4,S_3,S_4$ to be the identity. Use the signs
\[
 (c_{ij})=\begin{pmatrix}0&1&1&1\\-1&0&1&-1\\-1&-1&0&1\\-1&1&-1&0\end{pmatrix}.
\]
Thus $c_{ik}=-c_{ki}$, and for $i\ne k$ the two products $c_{ij}c_{kj}$ with $j\ne i,k$ have opposite signs. Define the blocks by
\[
 H_{ii}=J,\qquad H_{ij}=c_{ij}(J-2R_iS_j)\quad(i\ne j).
\]
For $i\ne j$ the two controls in $R_iS_j$ commute. On their joint eigenspaces the product is a shift of the three slots by $0,1$ or $2$. Its entries are therefore projections. In block row $i$ the controls are $Z_i$ when present and the $X_j$ with $j\ne i$ when present. These commute. In block column $j$ the controls are $X_j$ and the $Z_i$ with $i\ne j$, which also commute.

For $B_{ij}=J-2R_iS_j$ we have $JB_{ij}^*=B_{ij}J=J$. For $j\ne i,k$ we also have
\[
 B_{ij}B_{kj}^*=4R_iR_k^*-J.
\]
Indeed $J^2=3J$ and each shift fixes $J$ on both sides. A block row has squared norm $3J+3(4I_{12}-J)=12I_{12}$. Between distinct block rows the terms from columns $i,k$ cancel by skew symmetry. The other two terms cancel because their signs are opposite and the displayed product is independent of $j$. This gives $HH^t=12I_{48}$ and hence $H^tH=12I_{48}$. In blocks $(s,3)$ and $(3,s)$ the shifted positions give $Z_s$ and $X_s$ up to sign. This proves the generation assertion.
\end{proof}

With all controls equal to $I$ we obtain the scalar Williamson array \cite{williamson} with diagonal blocks $J$ and off-diagonal blocks $c_{ij}(J-2I_3)$. Controlling two diagonal corners at once makes both pairs visible, including products of controls from different pairs in the same block. The four-dimensional feature is the simultaneous presence of the two anticommuting pairs. Indeed the four joint eigenspaces of $Z_1,Z_2$ have equal dimensions, since $X_1,X_2$ exchange their signs independently. Thus the relations of these controls require dimension divisible by $4$. Doubling the example gives orders $12\cdot2^a$ for all $a\geq0$.

At order $16$ we can also impose relations on commuting entries that admit no consistent assignment of signs. For the construction it is convenient to have two sets of binary indices. Let $i,b\in\mathbb F_2^p$ and $j,a\in\mathbb F_2^q$. Given a $2^p\times2^q$ array $U$ of symmetries commuting in each row and column, set
\[
 H_{(i,a),(j,b)}=(-1)^{\langle a,j\rangle+\langle i,b\rangle}U_{ij}.
\]
This has order $2^{p+q}$. For $i\ne k$ the sum over $b$ of the inner product of rows $(i,a),(k,c)$ vanishes. For $i=k$ we have $U_{ij}^2=I$, and the sum over $j$ vanishes unless $a=c$. The column calculation interchanges the two sets of indices. The entries at $a=b=0$ recover $U$.

\begin{prop}\label{four-contexts}
At order $16$ there is a real Hadamard matrix of type~\textup{III} over $M_4(\mathbb C)$ containing nine entries whose products along their three rows and three columns admit no simultaneous scalar sign assignment. At order $32$ there is an example in which every choice of one nonzero joint spectral projection per row contains two orthogonal projections.
\end{prop}
\begin{proof}
With the preceding coordinate operators, write the Peres--Mermin square \cite{mermin,peres} as
\[
 M=\begin{pmatrix}
 X_1&X_2&X_1X_2\\
 Z_2&Z_1&Z_1Z_2\\
 X_1Z_2&Z_1X_2&(X_1Z_2)(Z_1X_2)
 \end{pmatrix}.
\]
The entries commute along its rows and columns. Its row products are $I,I,I$, and its column products are $I,I,-I$. For scalar signs the product of the three row products equals the product of the three column products. This gives a contradiction. Append an identity row and column to obtain $U$ of size $4\times4$, and use $p=q=2$ in the preceding formula.

For order $32$ take $p=3$, $q=2$. In rows $i=1,2,3$ of an $8\times4$ array place $M_{i1},M_{i2}$ in columns $3,4$. In rows $3+j$ for $j=1,2,3$ place $M_{1j},M_{2j}$ in columns $1,2$. Fill the unused positions with identities and identify the row and column indices with binary vectors in any order. Each column consists of commuting entries. The first six rows generate the six commuting algebras of the square, since its third entry on each line is determined up to sign by the first two.

Select a joint spectral projection in each of the six rows $(i,0)$ of $H$ obtained in this way. Suppose all six are pairwise nonorthogonal. At an entry shared by a row and a column of $M$, their two projections must then give the same eigenvalue, since opposite eigenspaces are orthogonal. These nine eigenvalues would obey all six product equations, contradicting the preceding calculation. This proves the assertion for every selection in all $32$ rows.
\end{proof}

For the order-$32$ example one can nevertheless select orthogonal sign words. For each outer row $i$ fix one joint eigenvector of $(U_{ij})_j$, with eigenvalues $u_{ij}$. Use this same choice for every $(i,a)$. The resulting sign rows are orthogonal by the two binary sums above. Thus failure of the projection selection alone gives no new order.

The square also suggests a search at arbitrary $N$. Put each row in one of its three row algebras, and each column in one of its three column algebras. In this setting the Hadamard equations have an unexpected consequence.

\begin{thm}\label{square-signs}
Let $H$ be a real Hadamard matrix of type~\textup{III} over $M_4(\mathbb C)$. Suppose every row belongs entrywise to an algebra generated by a row of $M$, and every column belongs entrywise to an algebra generated by a column of $M$. Assign arbitrary signs $u_{rc}$ to the nine positions of $M$. Replacing each occurrence of $\pm M_{rc}$ in $H$ by $\pm u_{rc}$ gives a scalar real Hadamard matrix of the same order, for every one of the $2^9$ assignments.
\end{thm}
\begin{proof}
The ten matrices $I,M_{11},\ldots,M_{33}$ are mutually orthogonal for the trace inner product, as follows directly from the coordinate formulas for $X_s,Z_s$. Each of the six algebras is spanned by $I$ and the three entries on its line. Thus the intersection of row algebra $r$ and column algebra $c$ is spanned by $I,M_{rc}$. Its symmetries are exactly $\pm I,\pm M_{rc}$, since their two eigenvalues must be signs.

Consider the inner product of two rows of $H$. If both have type $r$, expand the sum and collect the coefficients of $I,M_{r1},M_{r2},M_{r3}$. They all vanish for distinct rows. The same expansion holds under arbitrary sign replacement, since both $M_{rc}^2$ and $u_{rc}^2$ are $1$ in the respective algebras.

If the two rows have different types $r,s$, group the terms by column type $c$. The possible products, apart from signs, are
\[
 I,\qquad M_{rc},\qquad M_{sc},\qquad M_{rc}M_{sc}=\sigma_c M_{tc},
\]
where $t$ is the third row type and $(\sigma_1,\sigma_2,\sigma_3)=(1,1,-1)$. As $c$ runs from $1$ to $3$, the nine nonconstant terms are distinct trace-orthogonal matrices, up to sign. Thus the coefficient of each product vanishes separately, as does the total constant coefficient. The cancellation survives replacing the last product by $u_{rc}u_{sc}$, whatever signs were chosen. The resulting square sign matrix has pairwise orthogonal rows, which proves the theorem.
\end{proof}

The signs in this theorem need only preserve the cancellations in pairs of Hadamard rows. Preserving the six triple products in the square is a stronger requirement and is impossible. In particular a construction restricted to these three row bases and three column bases at every order $4m$ would also prove the scalar Hadamard conjecture.

How large can a constant block be? An $r\times s$ block with all entries equal to the same unitary has norm $\sqrt{rs}$. Compressing $H$ between the corresponding coordinate spaces gives
\[
 \sqrt{rs}\leq\|H\|=\sqrt N .
\]
Thus an $m\times m$ constant block at order $4m$ requires $m\leq4$.

At order $20$ even one constant diagonal block of side $5$ would violate this bound. We can instead put five constant blocks of side $4$ on the diagonal. Keeping the common row and column sums of the three-slot construction then leads to a different obstruction.

\begin{prop}\label{twenty-matching}
Suppose an order-$20$ array is divided into five by five blocks of side $4$, with every entry in each diagonal block equal to $I$. If each off-diagonal block has a common row sum and a common column sum, the array cannot be a real Hadamard matrix of type~\textup{III} over $M_4(\mathbb C)$.
\end{prop}
\begin{proof}
The row and column sums of a block agree by summing all its entries. Hence the block-constant vectors form a reducing subspace. On this subspace the restriction of $H/2$ has the form $K=2I+S$, with $S_{ii}=0$ and $S_{ij}$ half the sum of four commuting symmetries. Assuming the Hadamard equations gives
\[
 KK^*=K^*K=5I,\qquad \sum_j S_{ij}^2=I,\qquad \sum_i S_{ij}^2=I.
\]
The eigenvalues of $S_{ij}$ belong to $\{0,\pm1,\pm2\}$, and the sum of squares excludes $\pm2$. Thus $P_{ij}=S_{ij}^2$ are projections summing to $I$ in each row and column. Within each such line they are pairwise orthogonal. Since $S_{ij}$ is supported on $P_{ij}$, this gives $SS^*=S^*S=I$. Expanding $(2I+S)(2I+S)^*=5I$ gives $S^*=-S$. In particular $P_{ij}=P_{ji}$.

These projections would give a quantum perfect matching of $K_5$. We recall the short obstruction from \cite{matching}. Two edges with a common vertex have orthogonal projections. For two disjoint edges $ab,cd$, let $e$ be the fifth vertex. Inserting the partition at $e$ in the product gives
\[
 P_{ab}P_{cd}=P_{ab}(P_{ea}+P_{eb}+P_{ec}+P_{ed})P_{cd}=0.
\]
Thus all ten edge projections are mutually orthogonal. Fix an edge $ab$ and take a vertex outside it. Multiplication by the partition at this vertex gives $P_{ab}=0$. This contradicts the partition at $a$.
\end{proof}

This leaves a concrete choice for an order-$20$ construction with five groups of four. One can change the diagonal blocks, or allow some off-diagonal block to have unequal line sums. The unrestricted existence question over $M_4(\mathbb C)$ for every multiple of $4$ remains open in our investigation.

\section{Pair cancellations and constant corners}\label{pair-cancellations}\label{constant-corners}

In Section~\ref{small-matrices} the entries of the Peres--Mermin square obeyed six product equations which no scalar signs could obey simultaneously. We now ask whether a similar obstruction can arise in the inner product of two rows.
For rows $i,k$, two columns $j,l$ cancel when
\[
 H_{ij}H_{kj}=-H_{il}H_{kl}.
\]
In a scalar sign array this says that the product of the four corners is $-1$. A perfect matching for rows $i,k$ partitions all $N$ columns into such cancelling pairs. Specifying one matching for every pair of rows suffices for row orthogonality.

\begin{thm}\label{odd-rectangles}
At order $64$ there is a real Hadamard matrix of type~\textup{III} over $M_4(\mathbb C)$ with a perfect matching of the columns for each pair of rows. Already $15$ of the prescribed cancellations are impossible to realize simultaneously in a scalar sign matrix.
\end{thm}
\begin{proof}
Index four coordinate vectors by $t\in\mathbb F_2^2$, identified with the integers $0,1,2,3$ in binary. Write $P_v e_t=(-1)^{\langle z,t\rangle}e_{t+x}$ where $v=x+4z$ in integer notation and $t+x$ denotes binary addition. In the following array an integer $v$ denotes $P_v$, so a zero denotes the identity. Number the rows and columns from $0$.
\[
 V=\begin{pmatrix}
0&2&0&0&0&3&0&0\\
0&0&0&15&0&3&0&0\\
15&0&0&0&9&0&0&0\\
6&2&0&0&0&0&0&0\\
0&0&8&0&1&1&0&0\\
0&4&4&12&0&0&0&0\\
0&0&0&0&0&0&0&0\\
0&0&0&0&0&0&0&0
\end{pmatrix}.
\]
The nine nonidentity labels are the two-qubit observables of the Peres--Mermin square, up to signs \cite{mermin,peres}. Form $U$ by multiplying the entries at $(0,4),(1,3),(2,7),(4,1),(4,2),(5,1),(5,4)$ by $-1$. All entries are symmetries and commute along each row and column. Indeed $P_{x+4z}P_{y+4w}=(-1)^{\langle z,y\rangle}P_{(x+y)+4(z+w)}$, with binary sums inside the subscripts on the right. Use the binary construction of Section~\ref{small-matrices} with $p=q=3$. For $i,a,j,b\in\mathbb F_2^3$ it gives
\[
 H_{(i,a),(j,b)}=(-1)^{\langle a,j\rangle+\langle i,b\rangle}U_{ij}.
\]
For $i\ne k$, translating $b$ by any $d$ with $\langle i+k,d\rangle=1$ pairs opposite terms in the inner product of rows $(i,a),(k,c)$. For $i=k$ and $a\ne c$, the products $U_{ij}^2$ equal $I$ and a translation of $j$ pairs opposite signs. The column argument interchanges the index sets. We shall reserve some other pairs in the same row inner products.

In the slice $a=b=0$, prescribe the following rectangles. Each quadruple means $(i,k,j,l)$. The multiplication rule above gives $U_{ij}U_{kj}=-U_{il}U_{kl}$ in each case.
\[
\begin{array}{ccc}
(0,1,4,5)&(0,3,1,4)&(0,4,1,5)\\
(1,2,0,3)&(1,5,0,4)&(1,5,3,5)\\
(2,3,0,4)&(2,4,2,4)&(2,4,3,7)\\
(2,5,1,2)&(2,6,1,7)&(3,5,0,1)\\
(4,5,2,3)&(4,5,4,5)&(4,6,1,7)
\end{array}
\]
For example, the rectangle $(2,3,0,4)$ works because $P_{15}P_6=-P_9$ and $P_9P_0=P_9$. For a repeated row pair, the indicated column pairs are disjoint. After reserving these pairs the remaining products are still balanced separately for every unsigned Pauli label, so the matchings can be completed. The $15$ rectangles use $30$ cells, each twice. The product of their scalar four-corner equations would give $1=(-1)^{15}$. This proves the theorem.
\end{proof}
The same obstruction survives doubling the order by taking the two block rows $(H,H)$ and $(H,-H)$. The original $15$ rectangles remain in the upper left block. Rows from different halves can be paired across the two column halves, where their products are opposite.

Each cancellation gives a binary constraint, as in the operator assignments of Atserias, Kolaitis and Severini \cite{aks} and the games of Cleve and Mittal \cite{cleve}. Indeed, write $a,b$ for the entries in the first column of the rectangle and $c,d$ for those in the second, in the same row order. From $ab=-cd$ we get
\[
 d=-cab,\qquad c=-abd .
\]
Since $a$ commutes with $b,c$ and $b$ commutes with $a,d$, these formulas give $[a,d]=[b,c]=0$. Thus all 4 entries commute and their product is $-1$. We must also impose commutation along each entire row and column.

We next fix the matchings and ask whether increasing the matrix dimension can realize them. For Pauli matrices this is a finite question at each $N$.
Let a signed Hermitian Pauli string mean a signed tensor product of the identity and the three Pauli matrices. In this class every Hadamard matrix of type~\textup{III} admits column matchings for its row pairs. Indeed the products in a fixed column are Hermitian strings, and distinct unsigned strings are orthogonal for the trace inner product. Thus each unsigned product occurs equally often with either sign in the inner product of two distinct rows.

\begin{thm}\label{pauli-test}
Given a matching of the columns for each pair of distinct rows, linear equations over $\mathbb F_2$ decide whether a real Hadamard matrix of type~\textup{III} with signed Hermitian Pauli entries on some finite number of qubits realizes all the matchings. A positive answer produces real signed permutation entries in dimension $2^d$, with $d\leq N(N+1)/2$.
\end{thm}
\begin{proof}
Take one formal binary vector per cell, and quotient their span by the relation $v_{ij}+v_{kj}+v_{il}+v_{kl}=0$ at every matched rectangle. Choose a basis from the cell labels and call the dimension $d$. The $N/2$ relations for the first row versus each other row are independent as a collection, since the two cells in that other row appear in just one of these relations. This gives the bound on $d$.

Seek a strictly lower triangular bilinear form $c$ on $\mathbb F_2^d$ and one sign bit $s_e$ per cell. Put $T(v)e_x=(-1)^{c(v,x)}e_{x+v}$ on the space with basis indexed by $\mathbb F_2^d$. For a cell $e$ take $h_e=(-1)^{s_e}T(v_e)$. Write $(a,b,u,w)=((i,j),(k,j),(i,l),(k,l))$ for a matched rectangle. Since $T(v)T(v')=(-1)^{c(v,v')}T(v+v')$, the required equations are
\begin{align*}
 c(v_e,v_e)&=0 &&\text{for each cell},\\
 c(v_e,v_f)+c(v_f,v_e)&=0 &&\text{for cells on the same line},\\
 s_a+s_b+s_u+s_w+c(v_a,v_b)+c(v_u,v_w)&=1 &&\text{for each matched rectangle}.
\end{align*}
The $v_e$ are already fixed, so all these equations are linear in the unknowns. A solution makes each signed translation an involution, makes entries on a line commute, and cancels all distinct row inner products. Since the resulting matrix is square and finite-dimensional, $HH^t=NI$ gives $H^tH=NI$. Each translation changes the binary coordinates by fixed flips and multiplies them by a binary character. Hence it is a tensor product of Pauli matrices up to phase, with the symmetry condition fixing a real sign relative to the Hermitian Pauli string.

Conversely, in any Pauli realization the labels commute up to sign. Each face relation allows one cell to be expressed, up to sign, as the product of the other three. Binary elimination of these relations therefore expresses each cell as a signed ordered product of the chosen basis cells. Their commutation signs supply the lower triangular coefficients of $c$, since reversing two factors introduces the corresponding sign. Their squares are identities. The actual signs consequently solve the displayed system. Finally $d\leq N^2-(N-1)N/2=N(N+1)/2$ by the independent relations above.
\end{proof}

For instance, index the rows and columns by $\{\infty\}\cup\mathbb Z_{N-1}$. For $t\in\mathbb Z_{N-1}$ put
\[
 M_t=\big\{\{\infty,t\}\big\}\cup
 \big\{\{t+j,t-j\}:1\leq j<N/2\big\}.
\]
These are the round-robin matchings. Each pair $i,k$ of distinct finite indices occurs just once, at $2t=i+k$. For rows paired in $M_t$ we use $M_t$ on the columns as well.

At $N=4$ we can see the cancellations directly. Label the $4$ indices by $\mathbb F_2^2$. Each of the $3$ matchings pairs $x$ with $x+v$ for some fixed $v\ne0$. Put
\[
 T=\begin{pmatrix}1&1\\0&1\end{pmatrix},
 \qquad H_{xy}=(-1)^{x^tTy}.
\]
For $v\ne0$ we have $v^tTv=v_1^2+v_1v_2+v_2^2=1$ in $\mathbb F_2$. Thus
\[
 H_{xy}H_{x+v,y}H_{x,y+v}H_{x+v,y+v}=(-1)^{v^tTv}=-1,
\]
as required on all $3$ rounds.

Binary row reduction in Theorem~\ref{pauli-test} gives an inconsistent system at $N=8,12,16,20,28$. This rules out the round-robin matchings for Pauli entries on any number of qubits. The test must be repeated if we change the matchings. The calculations for all $6$ orders and the $15$ rectangles in Theorem~\ref{odd-rectangles} can be checked with the accompanying file \texttt{cancellations.py}.

Craigen constructs circulant signed-group Hadamard matrices of every even order in \cite{signed-groups}. For a real Hadamard matrix over $M_K(\mathbb C)$, all entries of a circulant occur in its first column and are commuting symmetries. On a common eigenvector the entries give scalar signs with the same circulant orthogonality equations, as in the proof of Theorem~\ref{circulant}. Thus the commutation on a single column accounts for the difference between the two circulant problems.

Allowing the coefficient dimension to grow also permits a change from commutation to anticommutation. We record the effect of this change on the simplest Clifford construction.
\begin{prop}
At each order $N$, existence of a real Hadamard matrix of type~\textup{III} over some finite matrix algebra is equivalent to existence of an order $N$ array of symmetries over some finite matrix algebra satisfying the same two Gram identities and anticommuting along each row and column. If the entries of the anticommuting array are Clifford vectors of degree one in a faithful Euclidean Clifford model, there exists a scalar real Hadamard matrix of order $N$.
\end{prop}
\begin{proof}
Take pairwise anticommuting Clifford symmetries $\gamma_1,\ldots,\gamma_N$ on a finite-dimensional space. Given the array $(u_{ij})$, set
\[
 h_{ij}=\gamma_i\otimes u_{ij}\otimes\gamma_j.
\]
In a fixed row only the last Clifford factor changes, and in a fixed column only the first one changes. Thus both commutation signs are reversed. For the Gram matrices we have
\[
 \begin{aligned}
 \sum_j h_{ij}h_{kj}
 &=\gamma_i\gamma_k\otimes\Big(\sum_j u_{ij}u_{kj}\Big)\otimes I,\\
 \sum_i h_{ij}h_{il}
 &=I\otimes\Big(\sum_i u_{ij}u_{il}\Big)\otimes\gamma_j\gamma_l .
 \end{aligned}
\]
In either sum the extra factors are independent of the summation index and reduce to identities on the diagonal. The same construction therefore works in both directions.

Suppose $u_{ij}=\gamma(v_{ij})$ are degree-one vectors in a faithful real Euclidean Clifford model, with $v_{ij}$ in an ambient space of any dimension. Let $V_i$ have columns $v_{ij}$. Row anticommutation makes $V_i$ an isometry. The degree-two part of row orthogonality gives $\sum_j v_{ij}\wedge v_{kj}=0$, so $V_iV_k^t$ is symmetric. Its range equals that of $V_i$, and its transpose has the range of $V_k$. All these ranges therefore coincide. In coordinates on the common range take $V_1=I$. Then every $V_i$ is symmetric, and symmetry of $V_iV_k^t$ implies that the $V_i$ commute. The scalar part of row orthogonality gives $Tr(V_iV_k^t)=0$ for $i\ne k$. In a joint eigenbasis the diagonals of the $V_i$ are $N$ orthogonal sign rows of length $N$.
\end{proof}

For the construction by paired Pauli products, the remaining existence question is whether every order divisible by $4$ admits matchings for which the binary equations in Theorem~\ref{pauli-test} are consistent.

The preceding tests seek one pattern at a time. We now use a rectangle on which the entries are constant to vary the coefficient algebra without changing the order.

Let us set all the controls equal to $I$ in the construction of Theorem~\ref{four-twelve} and write out the resulting scalar matrix of order $12$. Write $J$ for the all-ones matrix of order $3$ and put $B=J-2I_3$. The choice of these two blocks comes from looking at row inner products. Two distinct rows of $J$ have inner product $3$, while two distinct rows of $B$ have inner product $-1$. Thus one copy of $J$ and $3$ copies of $B$ give orthogonal rows. Place the blocks in the scalar array of Williamson \cite{williamson} in the following form.
\[
 F=\begin{pmatrix}
 J&B&B&B\\
 -B&J&B&-B\\
 -B&-B&J&B\\
 -B&B&-B&J
 \end{pmatrix}.
\]
Since $JB=BJ$, the off-diagonal blocks of $FF^t$ vanish in pairs. Each diagonal block is $J^2+3B^2=3J+3(4I_3-J)=12I_3$. This already gives a real Hadamard matrix of order $12$ over $\mathbb C$.

The constant corner $J$ allows us to change the first block row and the first block column independently. For a partition of unity $p=(p_0,p_1,p_2)$ into orthogonal projections in $A$, put
\[
 U_p=(p_{s-r})_{r,s\in\mathbb Z_3},\qquad B_p=J-2U_p.
\]
Here scalar matrices over $A$ are obtained by multiplying each entry by $1_A$. The matrix $U_p$ is unitary and $U_pJ=JU_p=J$, since every row and column of $U_p$ contains each projection once.

\begin{prop}
For any $2$ such partitions $p,q$ in a $C^*$-algebra $A$, the matrix
\[
 H=\begin{pmatrix}
 J&B_p&B_p&B_p\\
 -B_q&J&B&-B\\
 -B_q&-B&J&B\\
 -B_q&B&-B&J
 \end{pmatrix}
\]
is a real Hadamard matrix of type~\textup{III} in $M_{12}(A)$ with $A_H=C^*(p_0,p_1,p_2,q_0,q_1,q_2)$. In particular its entries can generate $M_3(\mathbb C)$.
\end{prop}
\begin{proof}
Set $D_p=diag(U_p,I_3,I_3,I_3)$, and define $D_q$ in the same way. Multiplication gives $H=D_p F D_q$, since $U_pJU_q=J$, $U_pB=B_p$ and $BU_q=B_q$. Hence $H/\sqrt{12}$ is unitary. Each entry is either a scalar sign or a signed symmetry $1-2p_a$ or $1-2q_b$. The blocks involving $p$ lie in the first block row outside the corner, and those involving $q$ lie in the first block column outside the corner. No row or column meets both kinds of blocks. This proves the required commutations. Each projection can be recovered from an entry of $H$, giving the formula for $A_H$.

In $M_3(\mathbb C)$ take $p_r=E_{rr}$ for $r\in\mathbb Z_3$ and let $q_0$ project onto the span of $(1,1,1)$. Complete $q_0$ to a partition with the projections onto $(1,-1,0)$ and $(1,1,-2)$. Then
\[
 p_r q_0 p_s=\frac13 E_{rs}
\]
for every $r,s$, so the entries of $H$ generate the full matrix algebra.
\end{proof}

A rectangular corner can attain the bound $rs\leq N$ of Section~\ref{small-matrices} at every scalar real Hadamard order $N=2d$. Multiply the columns by signs to make the first row constant, then arrange the plus signs of the second row in its first $d$ columns. The resulting $2\times d$ rectangle gives us two independent families of coefficients.

\begin{thm}\label{corner}
Let $F$ be a scalar real Hadamard matrix of order $N=2d$. Given a projection $q$ and a partition of unity $p_0,\ldots,p_{d-1}$ by orthogonal projections in a $C^*$-algebra $A$, there is a real Hadamard matrix $H\in M_N(A)$ of type~\textup{III} such that
\[
 A_H=C^*(1,q,p_0,\ldots,p_{d-1}).
\]
The projection $q$ is recovered from one entry in the first row, and all the $p_r$ are recovered from the first column.
\end{thm}
\begin{proof}
Normalize $F$ as above and number its rows and columns from $0$. Let $S$ exchange the first $2$ coordinate vectors in $\mathbb C^N$ and fix the others. On $\mathbb C^d$ let $T e_j=e_{j+1}$, with indices in $\mathbb Z_d$. Put
\[
 L=I_N\otimes(1-q)+S\otimes q,\qquad
 V=\sum_{r=0}^{d-1}(T^r\oplus I_d)\otimes p_r,\qquad H=L(F\otimes1)V .
\]
Both $L$ and $V$ are unitary, so $H/\sqrt N$ is unitary. In the first $d$ columns, $V$ replaces $F_{ij}$ by $\sum_r F_{i,j+r}p_r$, with $j+r$ computed modulo $d$. For $i=0,1$ this sum is $1$, so $L$ fixes the upper left rectangle. The upper right rectangle has first row $1-2q$ and second row $2q-1$. The lower right rectangle retains its scalar signs. Thus every entry is a symmetry, and no row or column meets both the entries involving $q$ and those involving the $p_r$. This gives the required commutations and $H^*=H^t$.

We have $q=(1-H_{0d})/2$. In the first column, scalar orthogonality yields
\[
 H_{i0}=\sum_{s=0}^{d-1}F_{is}p_s,\qquad
 \frac1N\sum_{i=0}^{N-1}F_{ir}H_{i0}
 =\sum_{s=0}^{d-1}\delta_{rs}p_s=p_r .
\]
Conversely every entry belongs to the algebra generated by these projections, proving the equality.
\end{proof}

For fixed $F$, this construction has universal coefficient algebra $C^*(\mathbb Z_2*\mathbb Z_d)$. Indeed $1-2q$ is an arbitrary symmetry, and the $p_r$ are the spectral projections of an arbitrary unitary $v$ with $v^d=1$, allowing zero projections at missing roots. Every such pair occurs and is recovered from $H$.

For the Sylvester matrix $F=F_2^{\otimes k}$, $k\geq2$, take the partition $p,1-p,0,\ldots,0$. We recover a real Hadamard matrix of order $2^k$ generating $C^*(1,p,q)$ for any pair of projections $p,q$. For a full matrix algebra, use instead $p_r=E_{rr}$ and $q=J_d/d$, where $J_d$ is the all-ones matrix. We obtain
\[
 d\,p_rqp_s=E_{rs}\qquad(0\leq r,s<d),
\]
so $A_H=M_d(\mathbb C)$.

A partition with $3$ terms suffices for every matrix size.

\begin{lem}
For every $r\geq2$, the algebra $M_r(\mathbb C)$ is generated by a projection $q$ and an orthogonal partition of unity with at most three terms.
\end{lem}
\begin{proof}
Put $m=\lfloor r/2\rfloor$, $n=r-m$, and take an orthonormal basis $e_1,\ldots,e_m,f_1,\ldots,f_n$. Let $p$ project onto the span of the $e_i$, and let $h$ project onto the line through $f_1+\ldots+f_n$. Take distinct numbers $0<c_i<1$, put $s_i=\sqrt{1-c_i^2}$, and let $q$ project onto the span of the orthonormal vectors $c_i e_i+s_i f_i$, $1\leq i\leq m$. Use the partition $p,h,1-p-h$.

The nonzero eigenvalues of $pqp$ are the distinct $c_i^2$, so its spectral projections give the coordinate projections $E_{e_i e_i}$. Now
\[
 (1-p)qE_{e_i e_i}=s_i c_i E_{f_i e_i}.
\]
Thus we have $E_{f_i f_i}$ for $i\leq m$, and the last one by subtraction from $1-p$ if $n=m+1$. The role of $h$ is to connect the different coordinates. Indeed, we have
\[
 nE_{f_i f_i}hE_{f_j f_j}=E_{f_i f_j}\qquad(1\leq i,j\leq n).
\]
Multiplying on the left by $E_{e_i f_i}$ for $i\leq m$, or on the right by $E_{f_j e_j}$ for $j\leq m$, or both, gives all the remaining matrix units.
\end{proof}

We can now prove Theorem~H from the Introduction. The same construction also gives a family of group $C^*$-algebras.

\begin{thm}\label{all-factors}
Let $N\geq8$. With $\mathcal R_N(A)$ denoting the real Hadamard matrices of type~\textup{III} over $A$, the following are equivalent.
\begin{enumerate}
\item There is a scalar real Hadamard matrix of order $N$.
\item Some $H\in\mathcal R_N(M_2(\mathbb C))$ generates $M_2(\mathbb C)$.
\item For every $r\geq2$, some $H\in\mathcal R_N(M_r(\mathbb C))$ generates $M_r(\mathbb C)$.
\end{enumerate}
In this case $N$ is even and every quotient of $C^*(\mathbb Z_2*\mathbb Z_{N/2})$ by a proper ideal occurs as $A_H$.
\end{thm}
\begin{proof}
For a scalar example put $d=N/2$. Apply Theorem~\ref{corner} to the canonical symmetry and the spectral partition of the canonical unitary of order $d$, taking $q$ to be the negative spectral projection of the symmetry. Their images generate each quotient. For $M_r(\mathbb C)$ use the preceding lemma and extend its partition to $d$ terms with zeros. The third assertion implies the second, and Theorem~\ref{two-by-two} gives the first from the second.

For $C^*(\mathbb Z_2*\mathbb Z_3)$, take the negative spectral projection of the generator of order two and the three spectral projections of the generator of order three. Pad the latter partition with zeros again. Both generators are recovered from their spectral projections, and the regular representation gives the reduced group algebra. This construction works for every $d\geq3$, including those relatively prime to $3$.
\end{proof}

\section{Williamson sequences and complementary pairs}

Here are the first orders in which the odd part varies. We give the scalar signs explicitly to see what carries over from the order $12$ example.

\begin{prop}
At each order $N=12,20,28,36,44$ there is a real Hadamard matrix of type~\textup{III} whose entries generate $M_{N/2}(\mathbb C)$. The same conclusion holds for every multiple of $4$ through $48$.
\end{prop}
\begin{proof}
First write $N=4m$ with $m=3,5,7,9$. Let $v_r$ be the vector in $\{-1,1\}^4$ whose only minus sign is at position $r$, for $1\leq r\leq4$. The $v_r$ are pairwise orthogonal. On $\mathbb Z_m$ put
\[
 a(0)=(-1,-1,-1,-1),\qquad a(\pm r)=v_r
 \qquad\left(1\leq r\leq\frac{m-1}{2}\right).
\]
For $t\ne0$, the terms in $\sum_x\langle a(x),a(x+t)\rangle$ at $x=0,-t$ are both $-2$. Of the remaining terms, only the one with $x+t=-x$ survives. Since $m$ is odd, this gives a single term equal to $4$. The sum therefore vanishes.

Take the $4$ coordinate sequences of $a$ as the first rows of circulants $A,B,C,D$. They are symmetric since $a(x)=a(-x)$, and the correlation calculation gives $A^2+B^2+C^2+D^2=4mI_m$. Thus the Williamson array \cite{williamson}
\[
 \begin{pmatrix}
 A&B&C&D\\ -B&A&D&-C\\ -C&-D&A&B\\ -D&C&-B&A
 \end{pmatrix}
\]
is a real Hadamard matrix, since the four circulants commute.

At $m=11$ take the negative positions of the four first rows to be
\[
 \{0,\pm2,\pm3\},\qquad \{0,\pm1\},\qquad
 \{\pm2,\pm5\},\qquad \{\pm2,\pm4\}.
\]
Their sizes sum to $16$. Counting ordered differences inside each set and adding, we get $5$ occurrences of each of $1,2,3,4,5$ and of their negatives. Hence the sum of the four correlations at every nonzero shift is $44-4\cdot16+4\cdot5=0$. The same array works at order $44$. The Sylvester matrices and doubling by $F_2$ supply the other multiples of $4$ through $48$. Applying Theorem~\ref{corner} with $p_r=E_{rr}$ and $q=J_{N/2}/(N/2)$ proves the assertion.
\end{proof}

A Williamson quadruple consists of four symmetric sign circulants $A_i$ of a common order $w$ satisfying $\sum_i A_i^2=4wI_w$. We have them for $w=1,3,5,7,9,11$, using $A_i=(1)$ at $w=1$.

For symmetric signs $f$ on a finite abelian group $G$ write $C_f(t)=\sum_x f(x)f(x+t)$. The corresponding matrices $(f(y-x))_{x,y\in G}$ are symmetric and commute. The Williamson identity says exactly that the $4$ correlations sum to zero off $0$. The following reduction combines Williamson's product identity \cite{williamson} with the order-three multiplier used in difference families of spin type \cite{djokovic}.

\begin{prop}\label{multiplier}
Let $G$ have odd order $w$, let $u$ be an automorphism with $u^3=1$, and let $b$ be a symmetric sign function with $b(0)=1$. Set
\[
 a(0)=1,\qquad a(x)=-b(x)b(ux)b(u^2x)\quad(x\ne0).
\]
Then $(a,b,b\circ u,b\circ u^2)$ gives a Williamson identity if and only if
\[
 C_a(t)+C_b(t)+C_b(ut)+C_b(u^2t)=0
\]
at one representative of each nonzero orbit under $u$ and negation. Conversely, if a symmetric first function normalized at zero completes the last three functions to a Williamson quadruple, it must equal this $a$. If $s=\sum_x a(x)$ and $h=\sum_x b(x)$, then $s^2+3h^2=4w$ is necessary. When this equality holds, any one orbit can be omitted from the test.
\end{prop}
\begin{proof}
Normalize four symmetric signs $f_j$ by $f_j(0)=1$. For $x\ne0$ consider shift $2x$, and pair the terms in $C_{f_j}(2x)$ by $y\leftrightarrow-2x-y$. The unique fixed point is $-x$ and contributes $1$. Write $K$ for the number of negative pairs over all four functions. We obtain
\[
 \sum_{j=1}^4 C_{f_j}(2x)=4w-4K.
\]
If this vanishes then $K=w$ is odd. The product of one term from each pair for $f_j$ is $\prod_{y\ne-x}f_j(y)=f_j(x)$, since the functions are symmetric and normalized. Thus $\prod_j f_j(x)=-1$. In the stated quadruple this determines $a(x)$.

The resulting $a$ is invariant under $u$. Also $C_{b\circ u}(t)=C_b(ut)$, and each correlation is even. This proves the orbit test in both directions. Finally $\sum_t C_f(t)=(\sum_x f(x))^2$. The zero shift contributes $4w$. Under the row-sum identity the remaining correlations have total zero, counted with their orbit sizes. If a single orbit remains unchecked, its size times its common correlation must therefore vanish.
\end{proof}

\begin{prop}\label{spin-examples}
We obtain Williamson quadruples by the multiplier construction for
\[
 w\in\{7,9,19,21,37,39\}.
\]
We also have explicit quadruples for $w=13,23,29$.
\end{prop}
\begin{proof}
In the table $B$ gives the positive representatives of the negative positions of $b$, so the full negative set is $\pm B\subset\mathbb Z_w$. The numbers $s,h$ are the two row sums above. For verification let $S_1,\ldots,S_4$ be the four negative sets and write $d_S(t)=|S\cap(S+t)|$. The last column gives the common value of $\sum_i d_{S_i}(t)$ for the shifts in column five.
\[
\begin{array}{c|c|l|r@{,\,}r|l|c}
w&u&B&\multicolumn{2}{c|}{s,h}&t&\sum_i d_{S_i}(t)\\ \hline
7&2&1,2&-5&-1&1&11\\
9&4&1,2,3&-3&-3&1,3&15\\
19&7&1,2,6,8&7&3&1,2,4&11\\
21&4&1,3,6,7&-3&5&1,2,3,7&15\\
37&10&1,2,4,6,8,11,12,13,15,16&-11&-3&1,2,3,5,6,9&47\\
39&16&1,4,5,6,7,8,9,12,13,15,17&-9&-5&1,2,3,4,6,8,13&51
\end{array}
\]
Each row can be checked by forming $S_2=\pm B$, $S_3=uS_2$, $S_4=u^2S_2$. Off zero, $S_1$ consists of points belonging to an even number of $S_2,S_3,S_4$. For example, at $w=19$ this gives $S_1=\{\pm1,\pm7,\pm8\}$. The four counts at shifts $1,2,4$ are $(2,2,2,5)$, $(1,3,3,4)$ and $(2,3,2,4)$. In each row the common total is $\sum_i|S_i|-w$. Since $C_f(t)=w-4|S|+4d_S(t)$ for a negative set $S$, the orbit test applies.

For $w=13$ use the four negative sets
\[
 \{\pm4,\pm6\},\qquad \{0,\pm4,\pm6\},\qquad
 \{0,\pm1,\pm5\},\qquad \{0,\pm1,\pm5\}.
\]
Each nonzero difference occurs $6$ times in total, and the sizes sum to $19$. For $w=23$ take $S_i=\pm B_i$ with
\[
\begin{aligned}
 B_1&=\{1,2,3,11\},& B_2&=\{1,2,5,6,7,9,11\},\\
 B_3&=\{1,7,8,9,11\},& B_4&=\{2,4,7,9,10\}.
\end{aligned}
\]
Here the sizes sum to $42$. Counting $x\in S_i$ with $x+t\in S_i$ gives $19$ in total at each $t=1,\ldots,11$. Symmetry gives the negative shifts. These are the required identities in both cases.

The length $29$ is classical, going back to Baumert \cite{baumert}. For completeness we give the signs, since this length is useful in the multiplication formula below. With $S_i=\pm B_i\subset\mathbb Z_{29}$ take
\[
 \begin{aligned}
 B_1&=\{1,5,9,10,12\},& B_2&=\{2,3,6,8,13,14\},\\
 B_3&=\{1,2,5,6,7,8,10\},& B_4&=\{1,2,4,5,6,8,10,11\}.
 \end{aligned}
\]
The sizes of the $S_i$ sum to $52$. For $t=1,\ldots,14$ the $4$ rows of counts $d_{S_i}(t)$ are
\[
 \left(\begin{array}{*{14}{c}}
 2&3&2&4&3&2&4&4&3&5&5&2&2&4\\
 5&4&3&3&6&5&4&6&4&6&6&5&5&4\\
 8&7&8&7&6&6&6&6&7&3&6&7&7&7\\
 8&9&10&9&8&10&9&7&9&9&6&9&9&8
 \end{array}\right).
\]
Each column sums to $23=52-29$. Thus the $4$ correlations add to zero at each nonzero shift, giving the Williamson identity, also checked in \texttt{hadamard-checks.py}.
\end{proof}

The same odd lengths $13$ and $19$ also occur together in Turyn's infinite family \cite{turyn}. We give the construction over a finite field, as it explains the repetition of a circulant in the example of length $13$.

\begin{prop}\label{field}
Let $q$ be an odd prime power. If $q=1(4)$, there is a Williamson quadruple of length $(q+1)/2$. If $q=3(4)$, there is a scalar real Hadamard matrix of order $q+1$.
\end{prop}
\begin{proof}
Let $K=\mathbb F_q$, and extend its quadratic character $\chi$ by $\chi(0)=0$. In the plane $K^2$ choose one vector on each of the $q+1$ lines through zero, always taking a nonzero vector. Form the matrix $C_{xy}=\chi(\det(x,y))$ on these representatives, as in Paley's construction \cite{paley}. Its diagonal is zero and each row has squared norm $q$. For distinct representative vectors $x,y$, rescaling a column representative $v$ multiplies $C_{xv}C_{yv}$ by $1$. Off the line of $x$ we can therefore choose $\det(x,v)=1$. On this affine line $\det(y,v)$ runs once through $K$, so the inner product of the rows is $\sum_{z\in K}\chi(z)=0$. We have proved
\[
 CC^t=qI,\qquad C^t=\chi(-1)C.
\]
For $q=3(4)$ this gives $(I+C)(I+C)^t=(q+1)I$, as required.

Now let $q=1(4)$, put $w=(q+1)/2$, and write the plane as $K(\theta)$ with $\theta^2$ a nonsquare in $K$. Use the basis $(1,\theta)$ for determinants. The norm-one group is cyclic of order $q+1$. Choose $h$ in it of odd order $w$. Representatives for the lines are
\[
 h^i,\quad h^i\theta,\qquad i\in\mathbb Z_w.
\]
Indeed $\langle h\rangle\cap K^*=\{1\}$, since a scalar of norm one is $\pm1$. The norms of the first list are squares, whereas $N(\theta)=-\theta^2$ is a nonsquare, even after multiplication by a scalar square. Thus the lists give $2w$ different lines.

Multiplication by $h$ preserves determinants. Multiplication by $\theta$ multiplies them by its nonsquare norm. Write $h^j=a_j+b_j\theta$. Conjugation gives $a_{-j}=a_j$ and $b_{-j}=-b_j$. In the chosen order the matrix has the form
\[
 C=\begin{pmatrix}X&Y\\Y&-X\end{pmatrix},\qquad
 X_{ij}=\chi(b_{j-i}),\qquad Y_{ij}=\chi(a_{j-i}).
\]
The circulants $X,Y$ are symmetric because $\chi(-1)=1$. Only the diagonal of $X$ contains zeros, and $X^2+Y^2=qI_w$. Consequently $X+I,X-I,Y,Y$ are symmetric sign circulants. Their squares sum to $2(q+1)I_w=4wI_w$, proving the first assertion.
\end{proof}

A binary Golay pair of length $g$ consists of two polynomials $P,Q$ with sign coefficients in degrees $0,\ldots,g-1$ satisfying
\[
 |P(z)|^2+|Q(z)|^2=2g\qquad (|z|=1).
\]
We will use the following classical family of lengths. We include the construction to specify the signs used in our products.

\begin{lem}\label{golay-lengths}
There is a binary Golay pair of every length $2^a10^b26^c$, where $a,b,c\geq0$ are integers.
\end{lem}
\begin{proof}
For length one use $(1,1)$, and for length two use $(1+z,1-z)$. For lengths $10$ and $26$ the following sets specify the negative coefficients when the indices start at zero.
\[
\begin{array}{c|l|l}
g&P&Q\\ \hline
10&0,3,5,9&0,7,8\\
26&0,1,2,5,6,7,9,15,17,18,21&3,4,8,10,11,13,15,17,18,21
\end{array}
\]
For each row, direct multiplication gives $P(z)P(z^{-1})+Q(z)Q(z^{-1})=2g$. These are classical binary pairs \cite{golay,turynprod}.

For completeness let $(P,Q)$ and $(X,Y)$ have lengths $g$ and $h$. Set $U=(P+Q)/2$, $V=(P-Q)/2$ and $X^*(z)=z^{h-1}X(z^{-1})$, with the same convention for $Y^*$. A pair of length $gh$ is
\[
 U(z)X(z^g)+V(z)Y(z^g),\qquad
 U(z)Y^*(z^g)-V(z)X^*(z^g).
\]
In every residue class modulo $g$ exactly one of $U,V$ supplies a sign, so all coefficients are signs. On the unit circle the two columns $(X,Y^*)^t,(Y,-X^*)^t$ are orthogonal with squared norm $2h$. The total squared modulus of the new pair is $2h(|U|^2+|V|^2)=2gh$. Multiplying the three initial lengths gives the assertion.
\end{proof}

We give the scalar multiplication argument explicitly. It is an instance of the construction of Cooper and Wallis \cite{cw} by substitution in a Baumert--Hall array. Its case $w=1$ is the complementary sequence construction discussed by Craigen \cite{craigen}.

\begin{lem}\label{multiply}
Let $A_1,\ldots,A_4$ be sign matrices of size $w$ with $A_iA_j^t=A_jA_i^t$ and $\sum_i A_iA_i^t=4wI$. Suppose $U,V,W,Z$ have coefficients $0,\pm1$ in degrees $0,\ldots,t-1$, with exactly one nonzero coefficient at each degree among them, and
\[
 |U(z)|^2+|V(z)|^2+|W(z)|^2+|Z(z)|^2=t\qquad(z^t=1).
\]
Then there is a scalar real Hadamard matrix of order $4wt$. The hypotheses hold for a Williamson quadruple when $t=1$ or $t=g+1$ with $g$ the length of a binary Golay pair.
\end{lem}
\begin{proof}
For $t=g+1$, take a binary Golay pair of length $g$ and set
\[
 U=(P+Q)/2,\qquad V=(P-Q)/2,\qquad W=z^g,\qquad Z=0.
\]
The disjointness and squared modulus requirements follow from the Golay identity. For $t=1$ use $(1,0,0,0)$. In particular Lemma~\ref{golay-lengths} gives $t=1+2^a10^b26^c$ for $a,b,c\geq0$.

Given real variables $x_1,\ldots,x_4$, define $D_1,\ldots,D_4$ by
\[
 \begin{pmatrix}D_1\\D_2\\D_3\\D_4\end{pmatrix}=
 \begin{pmatrix}
 x_1&x_2&x_3&x_4\\
 -x_2&x_1&x_4&-x_3\\
 -x_3&-x_4&x_1&x_2\\
 -x_4&x_3&-x_2&x_1
 \end{pmatrix}
 \begin{pmatrix}U\\V\\W\\Z\end{pmatrix}.
\]
Each coefficient of each $D_i$ in degrees $0,\ldots,t-1$ is one of the symbols $\pm x_j$. The four columns in the display are orthogonal with squared norm $\sum_jx_j^2$. Thus $\sum_i |D_i(z)|^2=t\sum_j x_j^2$ for $z^t=1$. For the Golay choice above, at $x_1=\ldots=x_4=1$ the four polynomials are, up to signs and order, $P+z^g,P-z^g,Q+z^g,Q-z^g$.

Let $B_i$ denote the circulant with first row the coefficients of $D_i$. Evaluation at the $t$-th roots of unity gives $\sum_i B_i B_i^t=t(\sum_j x_j^2)I_t$. Let $Re_j=e_{-j}$ on $\mathbb Z_t$. The Goethals--Seidel array \cite{gs} is
\[
 L(x)=\begin{pmatrix}
 B_1&B_2R&B_3R&B_4R\\
 -B_2R&B_1&B_4^tR&-B_3^tR\\
 -B_3R&-B_4^tR&B_1&B_2^tR\\
 -B_4R&B_3^tR&-B_2^tR&B_1
 \end{pmatrix}.
\]
Since the circulants commute and $RB_iR=B_i^t$, the off-diagonal blocks of $L(x)L(x)^t$ cancel in pairs. The diagonal blocks give the polynomial identity
\[
 L(x)L(x)^t=t(x_1^2+x_2^2+x_3^2+x_4^2)I_{4t}.
\]
Write $L(x)=\sum_j x_j L_j$. Comparing coefficients gives $L_iL_i^t=tI$ and $L_iL_j^t+L_jL_i^t=0$ for $i\ne j$. Each entry of $L(x)$ is a single signed variable, so $F=\sum_j L_j\otimes A_j$ has sign entries. In $FF^t$ the terms indexed by $(i,j)$ and $(j,i)$ cancel because $A_iA_j^t=A_jA_i^t$. The diagonal terms sum to $tI\otimes\sum_j A_jA_j^t=4wtI$. This proves the assertion.
\end{proof}

At $t=1$ the scalar order is $4w$. For $w=3,5,9$ this also has the form $4(2^k+1)$, whereas $w=7$ gives $28$. To obtain $28$ with $w=1$ by the choice $t=g+1$ would require a binary Golay pair of length $6$. Evaluating at $z=1$ would give $P(1)^2+Q(1)^2=12$, which is impossible for integers. The corner construction applies in exactly the same way to all these orders and to the products $4wt$.

We can now prove Theorem~I from the Introduction.

\begin{thm}\label{infinite-family}
Let $N\geq8$ be a product of integers of the forms
\[
 2,\qquad q+1\quad(q=3(4)),\qquad 4w,\qquad 4w(g+1),
\]
where $q$ is a prime power, $w$ is the order of a Williamson quadruple and $g$ is the length of a binary Golay pair. Every quotient $A$ of $C^*(\mathbb Z_2*\mathbb Z_{N/2})$ by a proper ideal occurs as $A_H$ for some $H\in\mathcal R_N(A)$. In particular the entries can generate $M_r(\mathbb C)$ for any $r\geq2$, or the full or reduced group algebra of $\mathbb Z_2*\mathbb Z_3$.
\end{thm}
\begin{proof}
We first construct scalar real Hadamard matrices at the indicated orders. Use $F_2$ for $2$ and Proposition~\ref{field} for $q+1$. The $4$ circulants of a Williamson quadruple are symmetric and commute, so they satisfy $A_i A_j^t=A_j A_i^t$. Lemma~\ref{multiply} with $t=1$ and $t=g+1$ therefore gives the last $2$ orders.

Taking tensor products gives a scalar real Hadamard matrix of order $N$. At this final order we apply Theorem~\ref{all-factors}, which gives all the stated coefficient algebras.
\end{proof}

In particular we can use $4wt$ with
\[
 \begin{aligned}
 w&\in\{1,11,23,29,39\}\cup\{(q+1)/2:q\text{ a prime power},\ q=1(4)\},\\
 t&\in\{1\}\cup\{1+2^a10^b26^c:a,b,c\geq0\}.
 \end{aligned}
\]
Indeed $w=1$ uses scalar signs, and $w=11$ is given by the $4$ negative sets above. Proposition~\ref{spin-examples} supplies $23,29,39$, and Proposition~\ref{field} gives the remaining values of $w$. The choices of $t$ follow from Lemma~\ref{golay-lengths}, with $a,b,c$ integers.

For the first few orders, write $N=4m$ and remove powers of two from $m$ by doubling. The odd $m\leq27$ are
\[
 1,3,5,7,9,11,13,15,17,19,21,23,25,27.
\]
Here $15=3\cdot5$ uses $w=3$, $t=5$, and $17=1+2^4$ uses $w=1$. The values $3,5,7,9,13,19,21,25,27$ follow from $2m-1=5,9,13,17,25,37,41,49,53$, respectively. This leaves $1,11,23$, all among the explicit lengths. Hence every multiple of $4$ through $112$ has a construction in the paper. At $N=4$ the two-projection construction gives $M_2(\mathbb C)$.

More generally, Lemma~\ref{multiply} permits any of its four-matrix systems and any disjoint complementary system, and Theorem~\ref{all-factors} applies at any scalar real Hadamard order $N\geq8$. The role of the arithmetic family is to give orders for which all the signs have been constructed here. For instance $116=4\cdot29$ needs an additional input in this argument. The number $29$ is prime, $57$ and $115$ are not prime powers and $28$ has a prime factor $7$. The extra quadruple of length $29$ fills this gap. In fact the formula now covers every multiple of $4$ through $168$. After doubling, the remaining odd values of $N/4$ are
\[
 29,\ 31,\ 33,\ 35,\ 37,\ 39,\ 41 .
\]
Here $31,37,41$ use $q=61,73,81$ respectively, $4\cdot33=131+1$, $35=7\cdot5$ uses $w=7,t=5$, and $39$ occurs in the table.

It is worth separating the construction of coefficients from the existence problem. The corner in Theorem~\ref{corner} allows considerable freedom in the algebra generated by the entries, but the scalar signs were already there. For an order without scalar signs even the choice of the coefficient algebra would be constrained. It could have no unital representation of dimension $1$ or $2$ by Theorem~\ref{two-by-two}, and there would have to be at least one row and one column with $3$ or more joint spectral projections by Lemma~\ref{select}.

We do not know whether every multiple of $4$ is the order of a real Hadamard matrix of type~\textup{III} over some $C^*$-algebra. Even if this holds, there remains the question of taking a finite matrix algebra, of a size allowed to depend on $N$. The distinction can be expressed directly in terms of signs.

\begin{prop}\label{two-partitions}
Let $A$ be a $C^*$-algebra. A real Hadamard matrix of type~\textup{III} in $M_N(A)$ exists if and only if there are partitions of unity into projections $P_i(x)$ and $Q_a(y)$ in $A$, one for each row and column, indexed by sign vectors $x,y\in\{-1,1\}^N$, satisfying
\[
 \begin{aligned}
 P_i(x)P_j(x')&=0 &&(i\ne j,\ \langle x,x'\rangle\ne0),\\
 Q_a(y)Q_b(y')&=0 &&(a\ne b,\ \langle y,y'\rangle\ne0),\\
 P_i(x)Q_a(y)&=0 &&(x_a\ne y_i).
 \end{aligned}
\]
The same coefficient algebra works in both directions.
\end{prop}
\begin{proof}
Take the joint spectral partitions of the lines. The first $2$ relations follow from Lemma~\ref{spectral}. For the third, the projections belong to opposite eigenspaces of the entry at $(i,a)$ whenever the signs differ. Conversely insert the other partition on the right or the left to obtain
\[
 \sum_x x_aP_i(x)=\sum_{x,y}x_aP_i(x)Q_a(y)
 =\sum_{x,y}y_iP_i(x)Q_a(y)=\sum_y y_iQ_a(y).
\]
Use this common value for $H_{ia}$. The first formula gives commuting symmetries in the rows, the last one in the columns. The other relations give the $2$ Gram identities by the spectral lemma.
\end{proof}

Thus the universal algebra for a fixed order is given by finitely many partitions and forbidden pairs. Asking whether it is nonzero and asking whether it has a nonzero finite-dimensional representation are distinct questions. The third relation is what makes the choice of a row and the choice of a column describe the same entry. Removing the row partitions altogether leads to the last part of the paper.

\section{Symmetry breaking and quantum colorings}\label{last}

In all $3$ types we have imposed the same conditions on $H$ and $H^t$. We now keep only the column commutation from type~\textup{III}. The matrices considered in this section satisfy
\[
 H_{ia}=H_{ia}^*=H_{ia}^{-1},\qquad HH^t=H^tH=NI_N,\qquad
 [H_{ia},H_{ja}]=0 .
\]
There is no assumption on the commutators in a row. We have $P(H)=Q(H)$ magic, but the corresponding assertion for $H^t$ can fail.

\begin{prop}
There is an order $4$ matrix of symmetries over $M_2(\mathbb C)$ satisfying the above conditions for which the transpose fails the magic condition. Conversely a real Hadamard matrix of type~\textup{II} can have noncommuting entries in a column.
\end{prop}
\begin{proof}
Take two noncommuting symmetries $s,t$ in $M_2(\mathbb C)$, for instance the diagonal matrix with entries $1,-1$ and the flip. Put
\[
 B=\begin{pmatrix}
 1&s&1&s\\1&-s&1&-s\\1&t&-1&-t\\t&-1&-t&1
 \end{pmatrix}.
\]
The rows of $B$ commute internally, and $BB^t=B^tB=4I_4$ by cancellation in pairs. Thus $H=B^t$ has the required commuting columns. For its transpose $B$ we have
\[
 \left(\sum_iP_{i1}(B)\right)_{12}
 =\frac14(1-1+st-ts)\ne0 .
\]
Thus the transpose fails the magic condition. In the other direction take the circulant matrix of order $2$ from Section~\ref{sign-rows} with first row $(s,t)$ and $st=-ts$.
\end{proof}

Consider now the orthogonality graph $\Omega_N$ on the sign vectors $\{-1,1\}^N$. The columns of a scalar real Hadamard matrix of order $N$ give a clique of size $N$ in $\Omega_N$, and conversely. No larger clique can exist since the vectors are orthogonal in $\mathbb R^N$. We will use the quantum version of this observation.

Following Man\v cinska and Roberson \cite{mr}, a quantum clique of size $m$ in $\Omega_N$ is a quantum homomorphism $K_m\to\Omega_N$. For each $a=1,\ldots,m$ we have a partition of the identity into projections $E_a(x)$, indexed by $x\in\Omega_N$, on a common nonzero finite-dimensional complex Hilbert space. The condition between different partitions is
\[
 E_a(x)E_b(y)=0\qquad\text{if }a\ne b,\quad \langle x,y\rangle\ne0 .
\]
This includes $x=y$. We denote the largest such $m$ by $\omega_q(\Omega_N)$.

\begin{prop}\label{clique}
Quantum cliques of size $m$ in $\Omega_N$ on $\mathbb C^d$ correspond bijectively to $N\times m$ matrices $H$ of symmetries in $M_d(\mathbb C)$ with commuting entries in each column and $H^tH=NI_m$. In particular $m\leq N$, and for $m=N$ we have both Gram identities.
\end{prop}
\begin{proof}
The correspondence and its inverse are
\[
 H_{ia}=\sum_{x\in\Omega_N}x_i E_a(x),\qquad
 E_a(x)=\prod_{i=1}^N\frac{1+x_iH_{ia}}2 .
\]
These formulas are inverse by joint spectral decomposition in a single column. For $a\ne b$ we have
\[
 \sum_i H_{ia}H_{ib}=\sum_{x,y\in\Omega_N}\langle x,y\rangle E_a(x)E_b(y).
\]
The clique relations make this zero. Conversely, multiplying on the left by $E_a(x)$ and on the right by $E_b(y)$ gives each relation separately. Finally $H/\sqrt N$ is an isometry from $\mathbb C^{md}$ to $\mathbb C^{Nd}$, which is unitary when $m=N$.
\end{proof}

The graph is finite but has $2^N$ vertices. We next replace all its projections by a single projection and $N-1$ commuting symmetries. We use indices $0,\ldots,N-1$ for the matrix. The next result also works over arbitrary $C^*$-algebras.

\begin{thm}\label{projection-criterion}
The existence of an order $N$ matrix of symmetries with both Gram identities and commuting entries in each column over some $C^*$-algebra is equivalent to the existence, in such an algebra, of a projection $p$ and commuting symmetries $U_0=1,U_1,\ldots,U_{N-1}$ satisfying
\[
 \sum_{i=0}^{N-1} U_i p U_i=1 .
\]
The equivalence also holds when both existence problems are restricted to finite matrix algebras, allowing different matrix sizes.
\end{thm}
\begin{proof}
Let $H$ be such a matrix over $A$. In $M_N(A)$ put
\[
 D_i=\mathrm{diag}_a(H_{ia}),\qquad U_i=D_iD_0,\qquad p=\frac1N J_N\otimes 1 .
\]
The $D_i$ are commuting symmetries by column commutation. The $(a,b)$ entry of $\sum_iD_i p D_i$ is $\sum_iH_{ia}H_{ib}/N=\delta_{ab}1$. Conjugation by $D_0$ gives the required identity.

Conversely the projections $p_j=U_j p U_j$ form a partition of unity. In particular $p U_iU_k p=\delta_{ik}p$ by multiplying $p_i p_k=\delta_{ik}p_i$ on the two sides by $U_i,U_k$. With $w=e^{2\pi i/N}$ put
\[
 Z=\sum_j w^j p_j,\qquad H_{ia}=Z^a U_i Z^{-a}.
\]
The element $Z$ is unitary with $Z^N=1$. For each $a$ we have a column of commuting symmetries. By Fourier orthogonality and the commutation of the $U_i$ we have
\[
 \sum_a H_{ia}H_{ka}=N\sum_j p_j U_iU_k p_j
 =N\delta_{ik}\sum_j p_j=N\delta_{ik}1.
\]
For the columns we use $\sum_i U_i p_j U_i=U_j(\sum_i U_i p U_i)U_j=1$. Hence
\[
 \sum_i H_{ia}H_{ib}
 =Z^a\left(\sum_i U_i Z^{b-a}U_i\right)Z^{-b}
 =Z^a\left(\sum_j w^{(b-a)j}1\right)Z^{-b}
 =N\delta_{ab}1.
\]
This gives both Gram identities. The first construction uses a matrix amplification and the second stays in the algebra of the given projections and symmetries.
\end{proof}

We now compare quantum colorings of $\Omega_N$ and of the whole sphere $S^{N-1}\subset\mathbb R^N$, with orthogonality as adjacency in both cases. A quantum coloring with $m$ colors assigns to every vertex $x$ a partition of the identity into projections $P_{x,0},\ldots,P_{x,m-1}$ on a common nonzero finite-dimensional space, satisfying
\[
 P_{x,b}P_{y,b}=0\qquad (x\perp y,\ 0\leq b<m).
\]
For the sign vectors we always have a quantum $N$-coloring, as in the protocol of Avis, Hasegawa, Kikuchi and Sasaki \cite{avis} and its formulation by Cameron, Montanaro, Newman, Severini and Winter \cite{cameron}. Take a scalar complex Hadamard matrix $H$ of order $N$, for instance $H=F_N$, and put
\[
 \xi_{x,b}=\frac1{\sqrt N}(x_jH_{jb})_{j=0}^{N-1},\qquad
 P_{x,b}=Proj(\xi_{x,b}),\qquad 0\leq b<N .
\]
Indeed for fixed $b$ we have $\langle\xi_{x,b},\xi_{y,b}\rangle=\langle x,y\rangle/N$, and for fixed $x$ the vectors form an orthonormal basis, since
\[
 \sum_b \xi_{x,b}\xi_{x,b}^*=\mathrm{diag}(|x_0|^2,\ldots,|x_{N-1}|^2)=I_N .
\]
The last equality uses the sign condition. For $N>1$ the construction fails on the sphere already at a coordinate vector, where all $N$ lines coincide.

Write $\chi_q(S^{N-1})$ for the least number of colors on the sphere. On an orthonormal basis the projections for a fixed color are mutually orthogonal, so their sum is at most the identity. Summing over the colors gives $NI\leq mI$. Thus $m\geq N$. In the equality case each color uses the whole space. Indeed, for any orthonormal basis $x_1,\ldots,x_N$ the projections
\[
 I-\sum_{i=1}^N P_{x_i,b}\qquad(0\leq b<N)
\]
add to zero and hence vanish individually. Thus on every orthonormal basis an optimal coloring with $N$ colors gives a magic unitary.

Lalonde \cite{lalonde} shows that for $N\geq3$ a scalar real Hadamard matrix of order $N$ gives a quantum $N$-coloring of the sphere, and that such a coloring requires $4\mid N$. He characterizes the colorings of fixed rank by maximal code spaces for Clifford generators. This characterization allows us to pass from the sphere back to the sign vectors.

We can now prove Theorem~J from the Introduction.

\begin{thm}\label{sphere}
For $N\geq3$ the following conditions are equivalent.
\begin{enumerate}
\item The sign graph $\Omega_N$ has $\omega_q(\Omega_N)=N$.
\item There is a matrix $H\in M_N(M_d(\mathbb C))$ of self-adjoint unitaries, for some $d\geq1$, satisfying
\[
 HH^t=H^tH=NI_N,\qquad H_{ia}H_{ja}=H_{ja}H_{ia}
\]
for all $i,j,a$.
\item The orthogonality graph of the real sphere has $\chi_q(S^{N-1})=N$.
\end{enumerate}
The finite dimensions in the clique and coloring problems are allowed to differ.
\end{thm}
\begin{proof}
The first 2 conditions are equivalent by Proposition~\ref{clique}. Given a coloring with $N$ colors, we can arrange that all its projections have the same rank. Indeed, take the direct sum over all permutations of the colors. At each point the new rank of every color is $(N-1)!$ times the original dimension.

By Lalonde's characterization \cite{lalonde}, the coloring exists if and only if, for some $r\geq1$, there are $N-1$ pairwise anticommuting symmetries $W_1,\ldots,W_{N-1}$ on $\mathbb C^{Nr}$ and a rank $r$ projection $p$ such that, with $W_0=1$,
\[
 pW_iW_jp=\delta_{ij}p.
\]
Indeed these are the orthogonality conditions on the $N$ translates of the code space. By the dimension count they say precisely that $\sum_iW_i p W_i=1$.

Take pairwise anticommuting Clifford symmetries $\gamma_1,\ldots,\gamma_{N-1}$ on a finite-dimensional space and put $\gamma_0=1$. Replace each $W_i$ by $W_i\otimes\gamma_i$ and $p$ by $p\otimes1$. The new symmetries commute and the sum condition is unchanged. Conversely the same operation on commuting symmetries produces the required anticommutation for indices different from $0$. Equal rank of the translates and the sum condition give the required dimension in either direction. We conclude by Theorem~\ref{projection-criterion}.
\end{proof}

We give the direct passage from matrices to colors as well. It exhibits the projections for every point of the sphere without first constructing a code space.

\begin{prop}
Let $H$ be as in the second condition of Theorem~\ref{sphere}. Then one can choose a quantum $N$-coloring of $S^{N-1}$ whose projections are quadratic functions of the coordinates of the point.
\end{prop}
\begin{proof}
Write $H=(h_{ij})$ and take $N$ pairwise anticommuting Clifford symmetries $\gamma_j$. For a real unit vector $x$, put $D_i(x)=\sum_j x_j h_{ji}\otimes\gamma_j$. It is a symmetry, since column commutation cancels the mixed terms in its square. Write $w=e^{2\pi i/N}$ and define
\[
 V_{x,b}\xi=N^{-1/2}\big(w^{ib}D_i(x)\xi\big)_{i=0}^{N-1},
 \qquad 0\leq b<N.
\]
For fixed $x$, Fourier orthogonality gives $V_{x,b}^*V_{x,c}=\delta_{bc}I$. The $N$ isometries have ranges of equal dimension in the direct sum of $N$ copies of their domain, so their range projections sum to the identity. For the same color at two different vectors, row orthogonality gives
\[
 V_{x,b}^*V_{y,b}
 =\frac1N\sum_{j,l}x_jy_l\Big(\sum_i h_{ji}h_{li}\Big)\otimes\gamma_j\gamma_l
 =\langle x,y\rangle I.
\]
Thus $P_{x,b}=V_{x,b}V_{x,b}^*$ gives the required projections.
\end{proof}

We can now apply the test of Theorem~\ref{pauli-test}. Suppose $4\mid N$ and the binary equations admit a solution for some choice of matchings. The resulting Pauli matrices give a real Hadamard matrix with commuting columns, hence a quantum $N$-coloring of $S^{N-1}$ by Theorem~\ref{sphere}.

To compare the classical and quantum questions, we can remove the labels of the $N$ columns altogether. Let
\[
 X=\{x\in\Omega_N:x_0=1\}.
\]
We use the notion of a projective packing, as in Cui, Man\v cinska, Nezhadi and Roberson \cite{matching}, for the complement of the orthogonality graph on $X$. Thus we take projections $Q_x\in M_r(\mathbb C)$ with $Q_xQ_y=0$ for distinct nonorthogonal $x,y$. Its value is $\sum_x Tr(Q_x)/r$.

\begin{thm}\label{packing}
The value of a projective packing as above is at most $N$. A packing attaining $N$ in some finite dimension exists if and only if $\omega_q(\Omega_N)=N$. More precisely, a quantum clique of size $N$ in dimension $r$ gives a packing of value $N$ in dimension $r$, and such a packing gives a quantum clique of size $N$ in dimension $Nr$. The packing condition at equality is equivalent to
\[
 \sum_{x\in X}xx^t\otimes Q_x=NI_N\otimes I_r .
\]
Here $x$ is written as a column and the $Q_x$ are projections in $M_r(\mathbb C)$.
\end{thm}
\begin{proof}
Put $R_x=xx^t/N\otimes Q_x$. Since $\langle x,x\rangle=N$, this is a projection of rank $Tr(Q_x)$. For $x\ne y$ we have
\[
 R_xR_y=\frac{\langle x,y\rangle}{N^2}\,xy^t\otimes Q_xQ_y .
\]
Thus the packing relations say precisely that the $R_x$ are pairwise orthogonal. Taking the trace on $\mathbb C^N\otimes\mathbb C^r$ gives
\[
 \sum_x Tr(Q_x)=Tr\Big(\sum_x R_x\Big)\leq Nr,
\]
with equality exactly when the ranges fill the space. Conversely, if $\sum_x R_x=I$, compression by $R_y$ gives $\sum_{x\ne y}(R_xR_y)^*(R_xR_y)=0$. Hence the projections are pairwise orthogonal and we recover the packing relations.

Given a quantum clique of size $N$, combine the outcomes $x,-x$ in each partition and put $Q_x=\sum_a(E_a(x)+E_a(-x))$. This sum is a projection since equal or opposite vectors cannot occur in distinct columns with nonzero product. The same test gives the packing relations and $\sum_x Q_x=NI_r$.

Conversely, suppose we have the displayed equation. On $\mathcal H=\bigoplus_x Q_x\mathbb C^r$ let $U_i$ act by $x_i$ on the summand $x$, so $U_0=1$. The map
\[
 V\colon\mathbb C^r\to\mathcal H,\qquad
 V\xi=N^{-1/2}(Q_x\xi)_x
\]
is an isometry by a diagonal entry of the equation. Indeed the $(i,j)$ block of the equation gives
\[
 (U_iV)^*(U_jV)=\frac1N\sum_{x\in X}x_ix_jQ_x=\delta_{ij}I_r.
\]
Thus the $N$ isometries $U_iV$ have orthogonal ranges. Each range has dimension $r$ and $\dim\mathcal H=\sum_x Tr(Q_x)=Nr$, so these ranges fill $\mathcal H$. In particular $p=VV^*$ satisfies Theorem~\ref{projection-criterion}.

The construction in that theorem gives a matrix with commuting columns on $\mathcal H$. Proposition~\ref{clique} now gives the required clique in dimension $Nr$.
\end{proof}

The dimension $r$ in the packing problem has a direct meaning. It is the rank of the projection $p$ in this construction. In the opposite direction the same dimension can be recovered from any finite-dimensional solution of $\sum_i U_i p U_i=1$. Indeed, let $F_x$ be the joint spectral projections of the $U_i$. Compression between $F_x,F_y$ gives
\[
 \langle x,y\rangle F_xpF_y=\delta_{xy}F_x .
\]
Thus $Q_x=NpF_xp$ on $p\mathcal H$ are projections satisfying the packing relations, and their sum is $Np$. In particular their packing value is $N$.

\begin{prop}\label{small-packing}
A projective packing as in Theorem~\ref{packing} of value $N$ in dimension $1$ or $2$ implies $\omega(\Omega_N)=N$. More generally this holds whenever the algebra generated by the $Q_x$ admits a unital representation of dimension $1$ or $2$.
\end{prop}
\begin{proof}
Apply the representation to the identity of Theorem~\ref{packing}, which preserves equality in the bound. In dimension $1$ take the $N$ nonzero projections. In dimension $2$ keep all the identity projections and group the rank $1$ projections into pairs of lines $L,L^\perp$, allowing multiplicities and a missing partner. From each pair keep all occurrences of the more frequent line. This retains at least
\[
 \#\{x:Q_x=I\}+\frac12\#\{x:rank(Q_x)=1\}=N
\]
labels. Any $2$ retained projections have nonzero product, so the corresponding sign vectors are orthogonal. This proves the assertion.
\end{proof}

There are now several ways of reading the existence problem. For an ordinary clique of size $N$ the projections in Theorem~\ref{packing} are just the characteristic function of a set of $N$ sign vectors. In the quantum problem one can forget which column a sign vector came from. The price of recovering the columns by the proof above is a possible increase of dimension. The issue is whether this extra freedom can change the set of orders.

In particular we do not know whether a packing of value $N$ exists in finite dimension for every multiple of $4$, or whether its existence always implies an ordinary clique of size $N$. By Theorem~\ref{sphere} these are the $2$ questions of Lalonde \cite{lalonde} about the sphere. The distinction between attaining the bound and approaching it in increasing dimensions matters here. All our constructions use an actual partition of the identity.

There is an intermediate problem. We would like to know if $\chi_q(S^{N-1})=N$ implies the existence of a real Hadamard matrix of type~\textup{III} over some finite matrix algebra. The implication in the other direction follows by forgetting row commutation. For the particular matrix $H_{ia}=Z^aU_iZ^{-a}$ of Theorem~\ref{projection-criterion} the extra conditions are precisely
\[
 [U_i,Z^aU_i Z^{-a}]=0\qquad (0\leq i,a<N).
\]
Indeed simultaneous conjugation by $Z^{-b}$ reduces the commutation of the entries at $a,b$ in row $i$ to the displayed condition at $a-b$. Since $U_0=1$, the first row of this matrix is constant. Thus even requiring type~\textup{II} would force type~\textup{III}, by Proposition~\ref{constant-commutators}. What matters for existence is whether we can choose the realization so that these commutations hold, or obtain a different matrix of the same order. The example at the beginning of this section explains why they cannot simply be assumed for a given realization.

\end{document}